\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,hypertexnames=false,
  pdftitle={Dyson's (1956) Free-Energy Correction Holds for Quantum Heisenberg Ferromagnets},
  pdfauthor={Dave Goel}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Dyson's Free-Energy Correction for Heisenberg Ferromagnets]{Dyson's (1956) Free-Energy Correction Holds for Quantum Heisenberg Ferromagnets}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\small \href{https://doi.org/10.5281/zenodo.25316905}{December 17, 2026, 06:14 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/MMRAR.USSOC}{mathpreprints.org/MMRAR.USSOC}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
At zero field and low temperature $T$, the free energy of a three-dimensional quantum Heisenberg ferromagnet is expected to follow a series in powers of $T$. The first term, of order $T^{5/2}$, comes from Bloch's theory of independent spin waves (1930) and was proved for nearest neighbors by Correggi, Giuliani, and Seiringer (2015). In 1956 Dyson computed the next term, of order $T^{7/2}$, which arises because the spin waves live on a lattice. We prove that Dyson's term is correct. The proof covers every dimension $d \ge 3$, every spin, and every symmetric, translation-invariant ferromagnetic coupling of finite range that connects the whole lattice, and it is uniform in the magnetic field. We also prove the two-term expansion of the magnetization. At zero field and at each sufficiently low temperature, we show that the magnetization per site of a large torus of even side has, in the limit, a fixed length and a uniformly distributed direction. Both results on the magnetization were known at zero field for nearest neighbors in dimension three. The proof expresses the magnetization through the return probability of a random walk among obstacles, which is almost that of a free walk.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_heisenberg-ferromagnet-dyson/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 06:14 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25316905}{doi:10.5281/zenodo.25316905} (latest \href{https://doi.org/10.5281/zenodo.25316904}{25316904}) $\cdot$ \href{https://hexagonmath.org/2612.03284}{Hexagon 2612.03284}
\item \textbf{2026-12-22, 20:47 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25542514}{doi:10.5281/zenodo.25542514} $\cdot$ \href{https://github.com/david44hello/paper_heisenberg-ferromagnet-dyson/tree/v2}{GitHub v2}
\item \textbf{2026-12-24, 03:54 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25579796}{doi:10.5281/zenodo.25579796} $\cdot$ \href{https://github.com/david44hello/paper_heisenberg-ferromagnet-dyson/tree/v3}{GitHub v3}
\item \textbf{2026-12-24, 17:15 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25607609}{doi:10.5281/zenodo.25607609} $\cdot$ \href{https://github.com/david44hello/paper_heisenberg-ferromagnet-dyson/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 Lean~4 source: \url{https://github.com/david44hello/paper_heisenberg-ferromagnet-dyson/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:1}

At low temperature a ferromagnet is almost completely magnetized. Its simplest excitations are spin waves: one unit of spin is turned down, and this defect moves over the lattice like a quantum particle. In 1930 Bloch \cite{Blo30} treated the spin waves as independent bosons, now called magnons. He found that in three dimensions the magnetization lies below its largest value by an amount of order $T^{3/2}$, where $T$ is the temperature. In the same approximation the free energy per site differs from the ground-state energy $e_0$ by a term of order $T^{5/2}$.

\suppressfloats[t]
\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_terms_known_and_proved.pdf}
\caption{The first two terms of the low-temperature expansions at zero field. Each bar belongs to one dimension $d$. It is green as far as the expansion is proved and gray where it is open. Filled circles mark proved terms, and hatching marks results for nearest neighbors only. (a)~Correggi, Giuliani, and Seiringer \cite{CGS15} proved the first term of the free energy for $d = 3$ and noted that their proof extends to larger~$d$. (b)~We prove both terms in all dimensions $d \ge 3$ for every finite-range coupling that connects the whole lattice, and also in every magnetic field. The diamonds mark the orders at which, according to Dyson, the interaction of the magnons first enters for $d = 3$. Further terms of the free magnon gas, such as $T^{9/2}$ in the free energy, lie before them and are not drawn.}
\label{fig:landscape}
\end{figure}

These powers of $T$ come from the approximation that a magnon of small momentum $k$ has an energy proportional to $|k|^2$. On a lattice the energy also contains terms of fourth and higher order in $k$. In 1956 Dyson \cite{Dys56a, Dys56b} computed their effect. For the cubic lattice with nearest-neighbor coupling $1$ and spin $S$, his expansion of the free energy per site at zero field begins, in our units, with
\[
f = e_0 - \frac{\zeta(5/2)}{8\pi^{3/2} S^{3/2}}\,T^{5/2} - \frac{3\zeta(7/2)}{128\pi^{3/2} S^{5/2}}\,T^{7/2} - \cdots.
\]
Magnons are not independent. In the exact description by Holstein and Primakoff \cite{HP40} they are bosons that attract each other, and at most $2S$ of them fit on one site. But Dyson found that this interaction enters the free energy only at order $T^5$ and the magnetization only at order $T^4$. The first two terms should therefore be those of a gas of free magnons on the lattice.

A proof took much longer. Long-range order in quantum antiferromagnets was proved by reflection positivity \cite{DLS78}. This method is not available for the quantum ferromagnet: for spin $1/2$, Speer \cite{Spe85} showed that reflection positivity fails at high temperature in every dimension, and in dimension one also at low temperature. For $S = 1/2$, Conlon and Solovej \cite{CS91} and T\'oth \cite{Tot93} proved upper bounds on the free energy that have the right order $T^{5/2}$ but not the right constant. In 2012 Correggi and Giuliani \cite{CG12} proved, in dimension three, that the free energy is that of free spin waves in the limit $S \to \infty$ with $\beta S$ fixed. About Dyson's expansion of the magnetization they wrote that the mathematical methods were ``still far from allowing us to prove the existence of a spontaneous magnetization in the quantum Heisenberg ferromagnet and to possibly confirm the exactness of Dyson's computation''. Three years later Correggi, Giuliani, and Seiringer \cite[Theorem~2.1]{CGS15} proved that the term of order $T^{5/2}$ is correct for every spin. Their error bound is larger than $T^{7/2}$, so it does not reach Dyson's correction. For the magnetization in three dimensions, the term of order $T^{3/2}$ was proved in \cite{Ope26b} and, for nearest neighbors, the term of order $T^{5/2}$ in \cite{Ope26c}.

In this paper we prove Dyson's correction to the free energy. We work in every dimension $d \ge 3$, with every spin $S$ and every symmetric ferromagnetic coupling of finite range whose support generates $\mathbb{Z}^d$, and our estimates are uniform in the magnetic field $h \ge 0$. The first two terms of the free energy then have the orders $T^{(d+2)/2}$ and $T^{(d+4)/2}$ (Theorem~\ref{thm:1.1}), and those of the magnetization have the orders $T^{d/2}$ and $T^{(d+2)/2}$ (Theorem~\ref{thm:1.3}). Figure~\ref{fig:landscape} compares this with what was known.

Our method also gives information that a comparison of free energies alone does not contain. For positive fields that are not too small we obtain the first two terms of the longitudinal susceptibility, which is the derivative of the magnetization with respect to $h$. As the field decreases, its leading term grows like $h^{-1/2}$ in dimension three and like $\log(1/h)$ in dimension four. At zero field we study large tori at a fixed low temperature. There the magnetization per site has a fixed length and a uniformly distributed direction (Theorem~\ref{thm:1.4}). In particular, all these ferromagnets have long-range order at low temperature, in the sense that the mean of the two-point function over large cubes has a positive limit. For nearest neighbors, \cite{Ope26a} implies this for a suitable equilibrium state in every dimension $d \ge 3$, and \cite{Ope26d} implies it for all translation-invariant equilibrium states if $d = 3$. Simon asked in 1984 \cite[Problem~5D]{Sim84} for a proof that the two-point function itself has a nonzero limit at large distance. If this limit exists, it is the square of the spontaneous magnetization. Our result also shows how the magnetization changes sign when $h$ passes through zero on the scale of the inverse volume, and where the first Lee--Yang zeros lie, that is, the zeros of the partition function at complex $h$ (Corollary~\ref{cor:1.5}).

The proof uses a picture with random loops, in which each spin $S$ consists of $2S$ spins $1/2$. The probability that one of them is turned down determines the magnetization. We show that it has the form $r/(1 + r)$, where $r$ is the mean probability that a random walk among fixed random obstacles returns to its starting point. In a magnetic field $h$ the walk survives each period of time $\beta$ with probability $e^{-\beta h}$. At low temperature the obstacles are rare, and the errors that a single obstacle causes nearly cancel. So the walk returns almost as often as a free walk, and the return probabilities of the free walk give Dyson's expansion. This is the approach of \cite{Ope26c}, where it gives the magnetization at zero field. The free energy is an integral of the magnetization over the field, so we need the comparison for all fields at once. Section~\ref{sec:1.3} tells more about this.

\subsection{The model and ideal-magnon observables}\label{sec:1.1}

Fix a spatial dimension $d \ge 3$, a spin quantum number $S \in \{\tfrac{1}{2}, 1, \tfrac{3}{2}, \dots\}$ with $\ell := 2S \in \mathbb{N}$ (later we build each spin $S$ from $\ell$ spins $1/2$, called slots), and a finite-range ferromagnetic coupling $J : \mathbb{Z}^d \to [0, \infty)$ satisfying
\begin{equation}\tag{1.1}\label{eq:1.1}
\begin{aligned}
J(0) &= 0, \qquad J(-v) = J(v) \quad (v \in \mathbb{Z}^d), \\
A &:= \{v \in \mathbb{Z}^d : J(v) > 0\} \text{ finite}, \qquad
\langle A \rangle_{\mathbb{Z}} = \mathbb{Z}^d.
\end{aligned}
\end{equation}
We set $r_A := \max_{v \in A} |v|_\infty \ge 1$, $c_{\min} := \frac{1}{2}\min_{v \in A} J(v) > 0$, and $w_{\mathrm{site}} := \sum_{v \in A} J(v) > 0$. No isotropy, nearest-neighbor structure, or reflection symmetry beyond inversion invariance $J(-v) = J(v)$ is assumed.

For an integer $N \ge 1$, consider the cube $\Lambda_N := \{-N, \dots, N\}^d \subset \mathbb{Z}^d$. On the Hilbert space $\mathcal{H}_{\Lambda_N} := \bigotimes_{x \in \Lambda_N} \mathbb{C}^{2S+1}$, let $\mathbf{S}_x = (S_x^1, S_x^2, S_x^3)$ denote the spin-$S$ operators at site $x$, obeying $[S_x^a, S_y^b] = i \delta_{xy} \sum_{c=1}^3 \varepsilon_{abc} S_x^c$ and $\mathbf{S}_x \cdot \mathbf{S}_x = S(S+1)I$. The free-boundary Hamiltonian and total spin vector on $\Lambda_N$ are
\begin{equation}\tag{1.2}\label{eq:1.2}
H_{S,N}^J := -\frac{1}{2}\sum_{x, y \in \Lambda_N} J(y - x)\,\mathbf{S}_x \cdot \mathbf{S}_y, \qquad
\mathbf{M}_N = (M_N^1, M_N^2, M_N^3) := \sum_{x \in \Lambda_N} \mathbf{S}_x.
\end{equation}
Each unordered bond $\{x, y\} \subset \Lambda_N$ with $y - x \in A$ enters $H_{S,N}^J$ with weight $-J(y - x)$. The thermodynamic ground-state energy per site is
\begin{equation}\tag{1.3}\label{eq:1.3}
e_0(S, J) := -\frac{1}{2} S^2 \sum_{v \in A} J(v) = -\frac{1}{2} S^2 w_{\mathrm{site}}.
\end{equation}
For inverse temperature $\beta = 1/T > 0$ and magnetic field $h \in \mathbb{R}$, define the finite-volume partition function, thermodynamic pressure, and free energy density by
\begin{equation}\tag{1.4}\label{eq:1.4}
\begin{aligned}
Z_{\Lambda_N}(\beta, h) &:= \operatorname{Tr}_{\mathcal{H}_{\Lambda_N}} e^{-\beta(H_{S,N}^J - h M_N^3)}, \\
p_{S,J}(\beta, h) &:= \lim_{N \to \infty} \frac{1}{\beta |\Lambda_N|} \log Z_{\Lambda_N}(\beta, h), \qquad
f_{S,J}(\beta, h) := -p_{S,J}(\beta, h).
\end{aligned}
\end{equation}
Existence of the thermodynamic limit in \eqref{eq:1.4} follows from the standard tile-deletion argument (see \cite[Section~7.1]{Ope26b}), along with convexity and $S$-Lipschitz continuity of $h \mapsto p_{S,J}(\beta, h)$. This function is even, as one sees by a rotation of all spins by $\pi$ about the first axis.

By convexity, the one-sided derivatives $\partial_h^\pm p_{S,J}(\beta, h)$ exist at every $h \in \mathbb{R}$. We define the spontaneous magnetization as the zero-field right derivative
\begin{equation}\tag{1.5}\label{eq:1.5}
m_{S,J}(\beta) := \partial_h^+ p_{S,J}(\beta, 0),
\end{equation}
and for $h > 0$ we write $m_{S,J}(\beta, h) := \partial_h p_{S,J}(\beta, h)$ once differentiability on $(0, \infty)$ is proved in Theorem~\ref{thm:1.3}; we also set $m_{S,J}(\beta, 0) := m_{S,J}(\beta)$. Because $p_{S,J}(\beta, -h) = p_{S,J}(\beta, h)$, at zero field we have $\partial_h^- p_{S,J}(\beta, 0) = -m_{S,J}(\beta)$, so only the right derivative agrees with $m_{S,J}(\beta)$ when $m_{S,J}(\beta) > 0$. For the spontaneous magnetization, the volume limit $N \to \infty$ is taken first, the field limit $h \downarrow 0$ second, and the low-temperature limit $\beta \to \infty$ last; in our uniform-in-field bounds, the volume limit is taken first at each fixed $\beta$ and $h \ge 0$, after which $h$ may vary arbitrarily with $\beta$.

We next introduce the ideal-magnon quantities. The one-magnon lattice dispersion, quadratic spin-stiffness matrix, and quartic lattice dispersion constant are
\begin{equation}\tag{1.6}\label{eq:1.6}
\varepsilon_{S,J}(k) := S \sum_{v \in A} J(v)\big(1 - \cos(k \cdot v)\big) \qquad (k \in [-\pi, \pi]^d),
\end{equation}
\begin{equation}\tag{1.7}\label{eq:1.7}
D_{S,J} := \frac{S}{2}\sum_{v \in A} J(v)\,v v^T \succ 0, \qquad
\gamma_{S,J} := \frac{S}{32}\sum_{v \in A} J(v)\big(v^T D_{S,J}^{-1} v\big)^2 > 0.
\end{equation}
Positive definiteness of $D_{S,J}$ follows directly from $\langle A \rangle_{\mathbb{Z}} = \mathbb{Z}^d$, since $u^T D_{S,J} u = \frac{S}{2}\sum_{v \in A} J(v)(u \cdot v)^2 = 0$ forces $u \cdot v = 0$ for all $v \in A$ and therefore $u = 0$. The constant $\gamma_{S,J}$ comes from the terms of fourth order in $k$, and Dyson's correction is proportional to it.

The full ideal-magnon lattice density and free energy at inverse temperature $\beta > 0$ and field $h \ge 0$ are given by
\begin{equation}\tag{1.8}\label{eq:1.8}
n_{S,J}^{\mathrm{sw}}(\beta, h) := \int_{[-\pi, \pi]^d} \frac{d^d k}{(2\pi)^d} \frac{1}{e^{\beta(\varepsilon_{S,J}(k) + h)} - 1},
\end{equation}
\begin{equation}\tag{1.9}\label{eq:1.9}
f_{S,J}^{\mathrm{sw}}(\beta, h) := e_0(S, J) - S h + \frac{1}{\beta} \int_{[-\pi, \pi]^d} \frac{d^d k}{(2\pi)^d} \log\!\left(1 - e^{-\beta(\varepsilon_{S,J}(k) + h)}\right).
\end{equation}
Both integrals converge at $h = 0$ because $d \ge 3$ and $\varepsilon_{S,J}(k) \asymp |k|^2$ near the origin. Throughout the paper we write $z := e^{-\beta h} \in (0, 1]$ for the fugacity at a field $h \ge 0$ (with $z = 0$ formally at $h = +\infty$), $\operatorname{Li}_s(z) := \sum_{n=1}^\infty z^n n^{-s}$ for the polylogarithm (convergent for $|z| < 1$, and also at $z = 1$ with $\operatorname{Li}_s(1) = \zeta(s)$ when $s > 1$), and
\begin{equation}\tag{1.10}\label{eq:1.10}
\kappa_{S,J} := \frac{1}{(4\pi)^{d/2}\sqrt{\det D_{S,J}}}.
\end{equation}
We also fix two small exponents
\begin{equation}\tag{1.11}\label{eq:1.11}
\delta := \frac{1}{100 d}, \qquad \sigma := \frac{\delta}{8} = \frac{1}{800 d}.
\end{equation}
The number $\sigma$ measures the gain in our error bounds, and $\delta$ serves in the proof. We did not try to make them large.

\subsection{Main theorems}\label{sec:1.2}

Our first theorem compares the free energy with that of the free magnon gas and expands it to two terms.

\needspace{4\baselineskip}
\begin{theorem}[Low-temperature free-energy dispersion expansion and uniform weak-field equation of state]\label{thm:1.1}
Fix $d \ge 3$, $S \in \{\tfrac{1}{2}, 1, \tfrac{3}{2}, \dots\}$, and a coupling $J$ satisfying \eqref{eq:1.1}. For every $0 < \sigma' < \sigma$ there exist constants $\beta_0 = \beta_0(d, S, J) < \infty$ and $C = C(d, S, J, \sigma') < \infty$ such that for all $\beta \ge \beta_0$ and all $h \ge 0$ (with $z = e^{-\beta h}$):
\begin{enumerate}
\item (Full-lattice spin-wave comparison with quadratic fugacity decay)
\begin{equation}\tag{1.12}\label{eq:1.12}
\left|f_{S,J}(\beta, h) - f_{S,J}^{\mathrm{sw}}(\beta, h)\right| \le C\, z^2\,\beta^{-(d+4)/2 - \sigma'}.
\end{equation}
\item (Explicit two-term polylogarithmic free-energy expansion)
\begin{equation}\tag{1.13}\label{eq:1.13}
\begin{aligned}
f_{S,J}(\beta, h) &= e_0(S, J) - S h - \kappa_{S,J}\!\left[\operatorname{Li}_{\frac{d+2}{2}}(z)\,\beta^{-(d+2)/2} + \gamma_{S,J}\operatorname{Li}_{\frac{d+4}{2}}(z)\,\beta^{-(d+4)/2}\right] \\
&\quad + O\!\left(z\,\beta^{-(d+4)/2 - \sigma'}\right),
\end{aligned}
\end{equation}
uniformly in $h \ge 0$. At zero field ($h = 0$, $z = 1$),
\begin{equation}\tag{1.14}\label{eq:1.14}
\begin{aligned}
f_{S,J}(\beta, 0) &= e_0(S, J) - \kappa_{S,J}\!\left[\zeta\!\left(\frac{d+2}{2}\right)\beta^{-(d+2)/2} + \gamma_{S,J}\,\zeta\!\left(\frac{d+4}{2}\right)\beta^{-(d+4)/2}\right] \\
&\quad + O\!\left(\beta^{-(d+4)/2 - \sigma'}\right).
\end{aligned}
\end{equation}
\end{enumerate}
\end{theorem}

For the three-dimensional nearest-neighbor ferromagnet ($d = 3$, $J(\pm e_j) = 1$, $e_0 = -3S^2$, $D_{S,J} = S I_3$, $\kappa_{S,J} = (4\pi S)^{-3/2} = (8\pi^{3/2} S^{3/2})^{-1}$, $\gamma_{S,J} = \frac{3}{16S}$), identity \eqref{eq:1.14} specializes to
\[
f_S(\beta, 0) = -3S^2 - \frac{\zeta(5/2)}{8\pi^{3/2} S^{3/2}}\,\beta^{-5/2} - \frac{3\zeta(7/2)}{128\pi^{3/2} S^{5/2}}\,\beta^{-7/2} + O\!\left(\beta^{-7/2 - \sigma'}\right).
\]
These are the first two terms of Dyson's expansion \cite{Dys56b}, now with a proof for every fixed spin $S$. Our constants depend on $S$. For the first term, the result of \cite{CGS15} is uniform in $S$ as $\beta S \to \infty$, as long as $\beta S \ge S^\alpha$ for some $\alpha > 0$. For $h = u/\beta$ with $u \ge 0$, \eqref{eq:1.13} gives the expansion in weak fields. In a basis of the lattice, the nearest-neighbor models on the body-centered and on the face-centered cubic lattice also satisfy \eqref{eq:1.1}. For all three cubic lattices, our two terms are those that Hofmann \cite[(3.14)--(3.17)]{Hof17} obtained from effective field theory.

The two-term expansions \eqref{eq:1.13} and \eqref{eq:1.17} also hold with the exponent $\sigma$ itself in place of $\sigma'$, by Proposition~\ref{prop:7.2} and Lemma~\ref{lem:7.3}. We need $\sigma' < \sigma$ only for the factor $z^2$ in \eqref{eq:1.12} and \eqref{eq:1.16}.

Since $\beta \mapsto -\beta f_{S,J}(\beta, 0)$ is convex, an estimate for the free energy also controls its derivative in $\beta$, with some loss. This gives the first term of the internal energy.

\needspace{4\baselineskip}
\begin{corollary}[Thermal internal energy density]\label{cor:1.2}
Under the hypotheses of Theorem~\ref{thm:1.1}, both one-sided zero-field internal energy densities $u_{S,J}^\pm(\beta) := \partial_\beta^\pm(\beta f_{S,J}(\beta, 0))$ satisfy
\begin{equation}\tag{1.15}\label{eq:1.15}
u_{S,J}^\pm(\beta) - e_0(S, J) = \frac{d}{2}\,\kappa_{S,J}\,\zeta\!\left(\frac{d+2}{2}\right)\beta^{-(d+2)/2} + O\!\left(\beta^{-(d+3)/2 - \sigma/2}\right) \qquad (\beta \to \infty).
\end{equation}
\end{corollary}

For $d = 3$ and nearest-neighbor coupling, Correggi, Giuliani, and Seiringer already obtained this term in the same way, with a larger error \cite[(2.8)]{CGS15}. The second term of the internal energy remains open (Open Question~8.2).

Our second theorem concerns the magnetization and the susceptibility. Part (1) is a known consequence of the Lee--Yang circle theorem \cite{Asa70, SF71, FR12}; we include it because parts (2) and (3) rest on it. Part (2) contains Bloch's law and Dyson's correction to it.

\needspace{4\baselineskip}
\begin{theorem}[Finite-range Bloch and Dyson magnetization laws for $d \ge 3$, analyticity, and two-term longitudinal susceptibility]\label{thm:1.3}
Fix $d \ge 3$, $S \in \{\tfrac{1}{2}, 1, \tfrac{3}{2}, \dots\}$, and a coupling $J$ satisfying \eqref{eq:1.1}. Then:
\begin{enumerate}
\item (Analyticity in positive field) For every $\beta > 0$, the pressure $h \mapsto p_{S,J}(\beta, h)$ is real-analytic on $(0, \infty)$, and $z \mapsto \partial_h p_{S,J}(\beta, h)$ extends holomorphically to the open unit disk $\{z \in \mathbb{C} : |z| < 1\}$.
\item (Uniform-in-field magnetization to first lattice order) For every $0 < \sigma' < \sigma$ there exist $\beta_0 = \beta_0(d, S, J)$ and $C = C(d, S, J, \sigma')$ such that for all $\beta \ge \beta_0$ and all $h \ge 0$ (where $m_{S,J}(\beta, 0) = \partial_h^+ p_{S,J}(\beta, 0)$ is the right derivative at zero),
\begin{equation}\tag{1.16}\label{eq:1.16}
\left|S - m_{S,J}(\beta, h) - n_{S,J}^{\mathrm{sw}}(\beta, h)\right| \le C\, z^2\,\beta^{-(d+2)/2 - \sigma'},
\end{equation}
so that, uniformly in $h \ge 0$,
\begin{equation}\tag{1.17}\label{eq:1.17}
\begin{aligned}
S - m_{S,J}(\beta, h) &= \kappa_{S,J}\!\left[\operatorname{Li}_{\frac{d}{2}}(z)\,\beta^{-d/2} + \gamma_{S,J}\operatorname{Li}_{\frac{d+2}{2}}(z)\,\beta^{-(d+2)/2}\right] \\
&\quad + O\!\left(z\,\beta^{-(d+2)/2 - \sigma'}\right).
\end{aligned}
\end{equation}
At $h = 0$, this specializes to
\begin{equation}\tag{1.18}\label{eq:1.18}
\begin{aligned}
S - m_{S,J}(\beta) &= \kappa_{S,J}\!\left[\zeta\!\left(\frac{d}{2}\right)\beta^{-d/2} + \gamma_{S,J}\,\zeta\!\left(\frac{d+2}{2}\right)\beta^{-(d+2)/2}\right] \\
&\quad + O\!\left(\beta^{-(d+2)/2 - \sigma'}\right).
\end{aligned}
\end{equation}
\item (Two-term longitudinal susceptibility) For all $\beta \ge \beta_0$ and all $h > 0$, the longitudinal susceptibility $\chi_{S,J}(\beta, h) := \partial_h^2 p_{S,J}(\beta, h)$ obeys
\begin{equation}\tag{1.19}\label{eq:1.19}
\begin{aligned}
\chi_{S,J}(\beta, h) &= \kappa_{S,J}\,\beta^{1 - d/2}\!\left[\operatorname{Li}_{\frac{d-2}{2}}(z) + \gamma_{S,J}\,\beta^{-1}\operatorname{Li}_{\frac{d}{2}}(z)\right] \\
&\quad + O\!\left(z\,\beta^{-d/2 - 1} + \frac{z^2\,\beta^{-d/2 - \sigma}}{1 - z}\!\left[1 + \log\frac{\beta}{1 - z}\right]^3\right).
\end{aligned}
\end{equation}
For any fixed $0 < a < \sigma$, both displayed terms in \eqref{eq:1.19} are isolated with remainder $o(z\,\beta^{-d/2})$ uniformly over all $h > 0$ satisfying $1 - e^{-\beta h} \ge \beta^{-a}$.
\end{enumerate}
\end{theorem}

For $d = 3$ and $h = u/\beta$ with $\beta^{-a} \le u \le 1$, the remainder in \eqref{eq:1.19} is $o(\beta^{-3/2})$. Hence the formula determines the leading term $\kappa_{S,J}\beta^{-1/2}\operatorname{Li}_{1/2}(e^{-u})$ and also the second term $\kappa_{S,J}\gamma_{S,J}\beta^{-3/2}\operatorname{Li}_{3/2}(e^{-u})$, which comes from the lattice. For the three cubic lattices both terms agree with \cite[(4.10)--(4.11)]{Hof17}.

The leading term alone is determined for much smaller fields. Fix a number $b$ with $0 < b < 2 + 2\sigma$ if $d = 3$, and with $0 < b < 1 + \sigma$ if $d \ge 4$. Then \eqref{eq:1.19} gives, as $\beta \to \infty$,
\[
\chi_{S,J}(\beta, h) = \kappa_{S,J}\,\beta^{1 - d/2} \operatorname{Li}_{\frac{d-2}{2}}(e^{-\beta h})\,\bigl(1 + o(1)\bigr), \qquad \text{uniformly for } 1 - e^{-\beta h} \ge \beta^{-b}.
\]
In dimensions three and four the leading term is much larger than $\beta^{1 - d/2}$ when $\beta h$ is small. If $b < 1 + \sigma$ and $\beta^{-b} \le \beta h \le 1$, we have
\[
\begin{aligned}
\chi_{S,J}(\beta, h) &= \kappa_{S,J}\sqrt{\pi}\,(\beta\sqrt{h})^{-1} + O(\beta^{-1/2}) && (d = 3), \\
\chi_{S,J}(\beta, h) &= \kappa_{S,J}\,\beta^{-1}\log\frac{1}{\beta h} + O(\beta^{-1}) && (d = 4).
\end{aligned}
\]
The short proofs stand at the end of Section~\ref{sec:analyticity}, and Figure~\ref{fig:susceptibility} shows both cases. This growth reflects the Goldstone modes of the broken rotation symmetry. In spin-wave theory with dipole forces, Holstein and Primakoff \cite{HP40} already found a susceptibility proportional to $T h^{-1/2}$ in strong fields.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_susceptibility.pdf}
\caption{The two terms of the susceptibility displayed in \eqref{eq:1.19}, for the nearest-neighbor ferromagnet with spin $1/2$ at $\beta = 50$, in dimensions $d = 3$ and $d = 4$ (solid curves). The dotted curves are the asymptotic forms for small $u$. Here $\kappa = \kappa_{S,J}$ depends on $d$. The remainder in \eqref{eq:1.19} is not shown.}
\label{fig:susceptibility}
\end{figure}

Our third theorem concerns zero field and a fixed low temperature. For an even integer $L > 2 r_A$, let $\Lambda_L^{\mathrm{per}} := (\mathbb{Z}/L\mathbb{Z})^d$ be the torus of volume $V := L^d$, with the periodic Hamiltonian $H_{S,L}^{\mathrm{per},J} := -\frac{1}{2}\sum_{x \in \Lambda_L^{\mathrm{per}}} \sum_{v \in A} J(v)\,\mathbf{S}_x \cdot \mathbf{S}_{x+v}$, the total spin $\mathbf{M}_L := \sum_{x \in \Lambda_L^{\mathrm{per}}} \mathbf{S}_x$, and the Gibbs expectation $\langle \cdot \rangle_{L,\beta}$ at zero field. This expectation is invariant under rotations, so it cannot prefer a direction. The theorem says that, in the limit of large tori, the magnetization per site has a fixed length and a uniformly distributed direction. Rotation invariance alone would also allow a mixture of different lengths. In infinite volume, every ergodic equilibrium state has a magnetization of this same length. Here equilibrium states are defined by the KMS condition, and a translation-invariant state is \emph{ergodic} if it is an extreme point of the set of all translation-invariant states. Ergodic equilibrium states exist for every $\beta > 0$ (Section~\ref{subsec:equilibrium}).

\needspace{4\baselineskip}
\begin{theorem}[Finite-range spherical magnetization law and ergodic radius equality for $d \ge 3$]\label{thm:1.4}
Fix $d \ge 3$, $S \in \{\tfrac{1}{2}, 1, \tfrac{3}{2}, \dots\}$, and a coupling $J$ satisfying \eqref{eq:1.1}. There exists $\beta_0 = \beta_0(d, S, J) < \infty$ such that for every fixed finite $\beta \ge \beta_0$:
\begin{enumerate}
\item (Spherical limit on even periodic tori) For every unit vector $u \in S^2$ and every integer $k \ge 0$, as $L \to \infty$ through even integers,
\begin{equation}\tag{1.20}\label{eq:1.20}
\lim_{\substack{L \to \infty \\ L \text{ even}}} \left\langle \left(V^{-1}\,u \cdot \mathbf{M}_L\right)^k \right\rangle_{L, \beta} = m_{S,J}(\beta)^k \int_{S^2} (u \cdot n)^k\, d\operatorname{Unif}_{S^2}(n),
\end{equation}
where $m_{S,J}(\beta) = \partial_h^+ p_{S,J}(\beta, 0) > 0$.
\item (Equality of magnetization radii across all translation-ergodic KMS states) Each translation-invariant ergodic equilibrium (KMS) state $\omega$ of the infinite-volume quantum Heisenberg ferromagnet at inverse temperature $\beta$ and zero magnetic field satisfies
\begin{equation}\tag{1.21}\label{eq:1.21}
\left\|\omega(\mathbf{S}_0)\right\|_2 = m_{S,J}(\beta).
\end{equation}
\end{enumerate}
\end{theorem}

For $d = 3$ and nearest-neighbor coupling, Theorem~\ref{thm:1.4} was proved in \cite{Ope26d}. For spin $1/2$, Ueltschi \cite{Uel17} derived the spherical distribution earlier from a conjecture on the lengths of macroscopic loops, and Bj\"ornberg, Fr\"ohlich, and Ueltschi \cite{BFU20} proved it for every spin on the complete graph. If we take $k = 2$ in \eqref{eq:1.20} and add the three coordinate directions, we obtain
\[
\lim_{\substack{L \to \infty \\ L \text{ even}}} \frac{1}{V^2} \sum_{x, y \in \Lambda_L^{\mathrm{per}}} \langle \mathbf{S}_x \cdot \mathbf{S}_y \rangle_{L, \beta} = m_{S,J}(\beta)^2 > 0.
\]
This is long-range order in averaged form. For $d = 3$ and nearest neighbors it is \cite[(1.5)]{Ope26d}. In infinite volume, part~(2) gives the same: for every translation-invariant equilibrium state $\omega$ at zero field, the mean of $\omega(\mathbf{S}_0 \cdot \mathbf{S}_x)$ over $x \in \{0, \dots, n-1\}^d$ tends to $m_{S,J}(\beta)^2$ as $n \to \infty$ (Section~\ref{subsec:total-spin}).

The next corollary describes the partition function and the magnetization in a field of order $1/V$, where the sign of the magnetization changes.

\needspace{4\baselineskip}
\begin{corollary}[First scaled Lee--Yang zeros and finite-volume Langevin crossover at scale $1/(\beta V)$]\label{cor:1.5}
Fix $d \ge 3$, $S$, $J$ as in \eqref{eq:1.1}, and a fixed finite $\beta \ge \beta_0(d, S, J)$ from Theorem~\ref{thm:1.4}, and write $m := m_{S,J}(\beta) > 0$. Let $Z_L^{\mathrm{per}}(\beta, h) := \operatorname{Tr} e^{-\beta(H_{S,L}^{\mathrm{per},J} - h M_L^3)}$ on even tori $\Lambda_L^{\mathrm{per}}$ of volume $V = L^d$.
\begin{enumerate}
\item (First scaled Lee--Yang zeros) The scaled partition ratio $\Phi_L(t) := Z_L^{\mathrm{per}}(\beta, t/(\beta V)) / Z_L^{\mathrm{per}}(\beta, 0)$ converges locally uniformly on $\mathbb{C}$ to $\sinh(mt)/(mt)$ as $L \to \infty$ through even integers. For every fixed integer $K \ge 1$, the first $K$ pairs of complex-field zeros of $Z_L^{\mathrm{per}}(\beta, \cdot)$ closest to the origin are simple, lie on the imaginary axis for all sufficiently large even $L$, and satisfy
\begin{equation}\tag{1.22}\label{eq:1.22}
h_{L, \pm j} = \pm \frac{i}{\beta V}\!\left(\frac{\pi j}{m} + o(1)\right) \qquad (1 \le j \le K).
\end{equation}
\item (Exact Langevin crossover and deterministic concentration) For real $\xi = \beta V h$ in compact subsets of $\mathbb{R}$, as $L \to \infty$ through even integers,
\begin{equation}\tag{1.23}\label{eq:1.23}
\begin{aligned}
V^{-1}\langle M_L^3 \rangle_{L, \beta, h} &\longrightarrow m \coth(m\xi) - \frac{1}{\xi}, \\
(\beta V)^{-1}\partial_h \big(V^{-1}\langle M_L^3 \rangle_{L, \beta, h}\big) &\longrightarrow \frac{1}{\xi^2} - \frac{m^2}{\sinh^2(m\xi)},
\end{aligned}
\end{equation}
with removable values $0$ and $m^2/3$ at $\xi = 0$. For every unit vector $u \in S^2$ and integer $k \ge 0$, the tilted moment of $(u \cdot \mathbf{M}_L / V)^k$ converges locally uniformly in $\xi$ to
\[
m^k\,\frac{\int_{S^2} (u \cdot n)^k e^{\xi m n_3}\, d\operatorname{Unif}_{S^2}(n)}{\int_{S^2} e^{\xi m n_3}\, d\operatorname{Unif}_{S^2}(n)}.
\]
For any sequence $h_L \downarrow 0$ satisfying $\beta V h_L \to +\infty$, the rescaled spin vector $V^{-1}\mathbf{M}_L$ concentrates deterministically at $m e_3$ in all directional moments.
\end{enumerate}
\end{corollary}

The limit of $\Phi_L(t)$ for real $t$, in dimension three and for nearest neighbors, is \cite[Theorem~1.1]{Ope26d}, and in this case the other statements follow from the results of that paper by the arguments of Section~\ref{sec:zeros}. The function $\coth x - 1/x$ in \eqref{eq:1.23} is the Langevin function of a classical spin. In the last statement the fields need not decrease. The proof uses only that $h_L > 0$, $h_L \to 0$, and $\beta V h_L \to +\infty$.

\subsection{Earlier work and the idea of the proof}\label{sec:1.3}

In dimensions one and two there is no spontaneous magnetization at positive temperature for couplings of finite range, by Mermin and Wagner \cite{MW66}. In dimensions three and higher, infrared bounds, which rest on reflection positivity, gave long-range order for classical spins \cite{FSS76} and for quantum antiferromagnets with $S \ge 1$ \cite{DLS78}. For the magnetization of the quantum ferromagnet, the proofs so far use random loops. T\'oth \cite{Tot93} represented the ferromagnet of spin $1/2$ by random exchanges of particles, and Nachtergaele \cite{Nac94} extended this representation to higher spins. Four recent preprints by OpenAI \cite{Ope26a, Ope26b, Ope26c, Ope26d} build on it. Our proof uses several of their lemmas, which we cite where we need them. These papers prove spontaneous magnetization at low temperature for nearest neighbors in all dimensions $d \ge 3$ \cite{Ope26a}, and Bloch's law for finite-range generating couplings in $d = 3$ \cite{Ope26b}. For nearest neighbors in $d = 3$ they also prove Dyson's correction to the magnetization \cite{Ope26c} and the spherical law \cite{Ope26d}.

The leading term of the free energy is also known in low dimensions. Napi\'orkowski and Seiringer \cite{NS21} proved it in dimension one. In dimension two they proved the upper bound, and Klippel proved the lower bound for nearest neighbors \cite{Kli26a} and then the leading term for couplings of finite and of long range, uniformly in the field \cite{Kli26b}. Table~\ref{tab:summary} lists the results next to ours.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}p{1.45in}p{2.25in}p{2.45in}@{}}
\toprule
Quantity & Previously known & This paper ($d \ge 3$, all $S$, all $J$ as in \eqref{eq:1.1}) \\
\midrule
\raggedright Free energy and internal energy & \raggedright First term, $T^{5/2}$, in $d=3$ for nearest neighbors at $h=0$, also for the internal energy \cite{CGS15}; the authors note that the proof extends to $d>3$. Limit $S \to \infty$ in $d=3$ \cite{CG12}. First term in $d=1$ \cite{NS21} and $d=2$ \cite{Kli26a, Kli26b} & \raggedright Two terms, $T^{(d+2)/2}$ and $T^{(d+4)/2}$, uniformly in $h \ge 0$ (Theorem~\ref{thm:1.1}); first term of the internal energy (Corollary~\ref{cor:1.2}) \tabularnewline
\addlinespace
\raggedright Magnetization & \raggedright $m>0$ for nearest neighbors in $d \ge 3$ \cite{Ope26a}. In $d=3$, the term $T^{3/2}$ for finite range \cite{Ope26b} and the term $T^{5/2}$ for nearest neighbors \cite{Ope26c} & \raggedright Two terms, $T^{d/2}$ and $T^{(d+2)/2}$, uniformly in $h \ge 0$ (Theorem~\ref{thm:1.3}(2)) \tabularnewline
\addlinespace
\raggedright Longitudinal susceptibility & \raggedright No proof of low-temperature asymptotics known to us; expansion from effective field theory for cubic lattices in $d=3$ \cite{Hof17} & \raggedright Two terms, where $1 - e^{-\beta h} \ge \beta^{-a}$ with $0 < a < \sigma$ (Theorem~\ref{thm:1.3}(3)); the first term also in much weaker fields \tabularnewline
\addlinespace
\raggedright Direction and length of the magnetization at $h=0$ & \raggedright Spherical law on even tori, and one length for all ergodic equilibrium states, in $d=3$ for nearest neighbors \cite{Ope26d} & \raggedright The same for all $d \ge 3$ and all these $J$ (Theorem~\ref{thm:1.4}) \tabularnewline
\addlinespace
\raggedright Fields of order $1/V$ & \raggedright Limit of the scaled partition function for real fields in $d=3$, nearest neighbors \cite{Ope26d} & \raggedright Limit for complex fields, first Lee--Yang zeros, Langevin function (Corollary~\ref{cor:1.5}) \tabularnewline
\bottomrule
\end{tabular}
\vspace{0.6\baselineskip}
\caption{Theorems on the low-temperature behavior of the isotropic quantum Heisenberg ferromagnet. The last two rows hold at each fixed $\beta \ge \beta_0(d, S, J)$. The precise remainders are in \eqref{eq:1.12}--\eqref{eq:1.23}.}
\label{tab:summary}
\end{table}

\emph{Loops.} We build each spin $S$ from $\ell = 2S$ spins $1/2$, which we call slots. In the time interval $[0, \beta)$, slots at sites joined by a bond exchange their contents at random times. At the end of the interval the slots of each site are permuted at random, and time $\beta$ is identified with time $0$. If we follow a slot through all exchanges, we obtain closed loops. Each loop is colored up or down, and a down loop that passes time zero $n$ times has weight $z^n$, where $z = e^{-\beta h}$. The deficit $S - m_{S,J}(\beta, h)$ is then the mean number of down slots per site at time zero. To find it, we need the probability $d_{D_0, z}(i)$ that a given slot $i$ is down, in a large cube whose boundary slots $D_0$ are held up.

\emph{The field.} One can describe the field by random pins, which hold each slot at time zero up with probability $1 - z$ (see \cite[Lemma~7.2]{Ope26b}). A random walk that computes $d_{D_0, z}(i)$ is then killed at these pins. This is the main difficulty for $h > 0$, because the pins may lie anywhere in the cube (in \cite[Proposition~3.1]{Ope26c} they must stay far from $i$), and near them the walk does not resemble a free walk. In Section~\ref{sec:2} we take the average over the pins before we introduce the walk. The relevant weights are determinants, and a pin changes only one row of the matrix. Since a determinant is linear in each row, the average over independent pins is again a determinant, and the field enters it only through the number $z$. In this way we obtain the exact identity of Theorem~\ref{thm:2.1},
\[
d_{D_0, z}(i) = \frac{r_z}{1 + r_z}, \qquad r_z = \int q_z(a)\,d\nu(a).
\]
Here $\nu$ is a probability measure, depending on $z$ and $i$, on configurations $a$ of loops that avoid the boundary, the random pins, and the slot $i$ at time zero. We fix these loops. The walk moves on the remaining slots, so the fixed loops are obstacles for it (Figure~\ref{fig:loops}). It is no longer killed at the random pins. Instead it survives each period with probability $z$, independently of everything else, and $q_z(a)$ is the probability that, started at $i$, it is again at $i$ at the end of some period before it is killed or meets the boundary. The identity also follows quickly from a construction in \cite[Section~3.1]{Ope26d} (see Remark~\ref{rem:2.2}). New here is its use for a comparison that is uniform in the field.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_loops.pdf}
\caption{The random walk behind $q_z(a)$, drawn over two periods for spin $1/2$ in one dimension. The blue loops belong to the configuration $a$. They are fixed and repeat in each period. The walk moves on the free slots. Here it is back at $i$ after two periods, before it meets the boundary, and this path contributes to $q_z(a)$ with the factor $z^2$.}
\label{fig:loops}
\end{figure}

\emph{Comparison with a free walk.} In Section~\ref{sec:compare} we compare $q_z(a)$ with the return probability of a free random walk on $\mathbb{Z}^d$. Here we follow \cite{Ope26c}, where return probabilities are compared through capacities, and we use the lattice estimates of \cite{Ope26a}. Obstacles are rare, and the errors that an isolated obstacle causes nearly cancel in the course of time. For slots deep inside the cube we obtain (Theorem~\ref{thm:6.4})
\[
|d_{D_0, z}(i) - v_z(i)| \le C z \beta^{-(d+2)/2 - \sigma}, \qquad \text{uniformly in } z \in [0, 1],
\]
where $\ell\, v_z(i) = n_{S,J}^{\mathrm{sw}}(\beta, h)$ is the density of the free magnon gas. The error is smaller than Dyson's correction to the magnetization, which has order $\beta^{-(d+2)/2}$. Section~\ref{sec:compare} explains this step, and Appendices~\ref{sec:3} to~\ref{sec:6} contain the proof. For a coupling that is not nearest-neighbor, we choose $d$ linearly independent vectors in $A$, work on the cosets of the sublattice that they span, and join the cosets by short paths around the obstacles.

\emph{Free energy and susceptibility.} In Section~\ref{sec:7} we integrate the magnetization over the field from $h$ to $\infty$. In strong fields the pressure is known up to an error of order $e^{-\beta h}$, so the integral gives the free energy, and an expansion of the integrals \eqref{eq:1.8} and \eqref{eq:1.9} yields the two terms. In Section~\ref{sec:analyticity} we use that the partition function has no zeros for $|z| < 1$. Therefore the magnetization is an analytic function of $z$ in the unit disk. Its linear coefficient at $z = 0$ is a trace over the states with one magnon, and it agrees exactly with that of the free gas. This improves the factor $z$ in the error to $z^2$. A bound for the derivative of an analytic function that is small on an interval then gives the susceptibility.

\emph{Zero field.} In Section~\ref{sec:spherical-main} and Appendix~\ref{sec:spherical-law} we follow the approach of \cite{Ope26d} on the torus. One step there uses that the bonds inside a small cube connect all its sites. For a general coupling of finite range this can fail, because a corner of the cube may have no bond to any other site of the cube (see Figure~\ref{fig:collar}). We enlarge the cube by a collar of fixed thickness, inside which all sites of the cube are connected. This proves Theorem~\ref{thm:1.4}. In Section~\ref{sec:zeros} the same limit at complex fields gives Corollary~\ref{cor:1.5}.

\emph{How to read this paper.} Sections~\ref{sec:2} to~\ref{sec:discussion} contain the main line of the argument. The appendices contain the estimates and two long proofs. Appendix~\ref{sec:field-identity} proves the identity of Section~\ref{sec:2}. Appendices~\ref{sec:3} to~\ref{sec:6} prove Theorem~\ref{thm:6.4} and use only Section~\ref{sec:2} and a counting argument from Section~\ref{subsec:sparse-pins}. The later sections use only the statement of this theorem. Appendix~\ref{sec:spherical-law} proves Theorem~\ref{thm:1.4}. It uses Section~\ref{sec:2}, Section~\ref{sec:analyticity}, and Appendix~\ref{sec:3}.

\section{Random Loops and the Field Identity}\label{sec:2}

\subsection{Slot-exchange representation and boundary pinning}\label{sec:2.1}

Fix a finite cube $\Lambda = \Lambda_N$ with $N > 2 r_A$. Let $V_\Lambda := \Lambda \times \{1, \dots, \ell\}$ be the set of spin-$\tfrac{1}{2}$ slots over $\Lambda$, and let $E_\Lambda$ consist of all unordered slot pairs $e = \{(x, a), (y, b)\}$ with $x, y \in \Lambda$ and $y - x \in A$. Each edge $e \in E_\Lambda$ carries coupling weight $J_e := J(y - x)$ and Poisson exchange rate $c_e := J_e/2$. Write
\[
w_\Lambda := \sum_{e \in E_\Lambda} J_e = \ell^2 \sum_{\{x, y\} \subset \Lambda} J(y - x) = 2S^2 \sum_{x, y \in \Lambda} J(y - x).
\]

Under the base law $\mathbb{P}_b$ on $[0, \beta)$, each edge $e \in E_\Lambda$ carries an independent rate-$c_e$ Poisson process of transposition marks. Independent uniform permutations of the $\ell$ slots at each $x \in \Lambda$, called seam completions, identify time $\beta$ with time $0$. A picture $\omega$ consists of these marks and seam completions. Tracing slot lines on $\mathbb{R}/\beta\mathbb{Z}$ decomposes $V_\Lambda \times (\mathbb{R}/\beta\mathbb{Z})$ into disjoint directed cycles; we read slots right after each exchange and right after the time-$0$ seam completion (\emph{post-seam}).

Let $a_C \ge 1$ be the number of time-zero slots on a cycle $C$, so that $\sum_C a_C = \ell |\Lambda|$. A cycle coloring assigns a spin $\sigma_C \in \{-1, +1\}$ to each cycle $C$. Set $\mathcal{D}_-(\sigma) := \{j \in V_\Lambda : \sigma(j, 0) = -1\}$ and $D_{\mathrm{down}}(\sigma) := |\mathcal{D}_-(\sigma)|$ for the down time-zero slots; the total magnetization is
\[
M(\sigma) := \frac{1}{2}\sum_C a_C \sigma_C = S|\Lambda| - D_{\mathrm{down}}(\sigma).
\]
By the T\'oth--Nachtergaele exchange representation \cite{Tot93, Nac94} in the finite-range form of \cite[Proposition~2.1, (2.1)]{Ope26b}, every $\beta > 0$ and $h \in \mathbb{R}$ satisfy
\begin{equation}\tag{2.1}\label{eq:2.1}
\begin{aligned}
Z_\Lambda(\beta, h) &= e^{\beta w_\Lambda / 4}\,\mathbb{E}_b \sum_\sigma e^{\beta h M(\sigma)} \\
&= e^{\beta w_\Lambda / 4 + \beta h S|\Lambda|}\,\mathbb{E}_b \sum_\sigma z^{D_{\mathrm{down}}(\sigma)}
= e^{\beta w_\Lambda / 4 + \beta h S|\Lambda|}\,\mathbb{E}_b \prod_C \big(1 + z^{a_C}\big),
\end{aligned}
\end{equation}
where $z = e^{-\beta h}$.

Define the inner boundary strip
\[
\partial_A \Lambda := \{x \in \Lambda : \exists\, v \in A \text{ with } x + v \notin \Lambda\}, \qquad \Lambda^\circ := \Lambda \setminus \partial_A \Lambda.
\]
This strip has thickness at most $r_A$, with face-dependent widths so that no bond of $A$ connects $\Lambda^\circ$ directly to $\mathbb{Z}^d \setminus \Lambda$. The continuous all-time boundary pin set is
\begin{equation}\tag{2.2}\label{eq:2.2}
D_0 := \partial_A \Lambda \times \{1, \dots, \ell\} \times (\mathbb{R}/\beta\mathbb{Z}).
\end{equation}
An allowed pin set has the form $D = D_0 \cup F_{\mathrm{det}}$ with $F_{\mathrm{det}}$ finite and deterministic. We admit the additional pins because our bounds must hold for every position of the random pins that describe the field (Corollary~\ref{cor:2.3}); we also work with finite deterministic pin sets $D$ before passing to boundary limits. The finite-pin, exposure, dense-cut, and exterior-power lemmas of \cite[Section~2]{Ope26b} carry over verbatim to every dimension $d$. Their proofs use only the finite slot graph with all slot pairs over bonds, independent Poisson exchange rates, uniform site seam completions, and positive residence on the chosen boundary.

For any finite or allowed pin set $D$, introduce the free-cycle count, free-cycle union, partition weight, and pinned loop measure:
\begin{align*}
n_D(\omega) &:= \#\{C : C \cap D = \emptyset\}, & B_D(\omega) &:= \bigcup_{C : C \cap D = \emptyset} C, \\
Z_D &:= \mathbb{E}_b[2^{n_D}] \in [1, 2^{|V_\Lambda|}], & \mathbf{P}_D(d\omega) &:= Z_D^{-1} 2^{n_D(\omega)}\,\mathbb{P}_b(d\omega).
\end{align*}
Given $h \ge 0$, write $z = e^{-\beta h} \in (0, 1]$. Under the $z$-weighted $D$-pinned color law, every pair $(\omega, \sigma)$ whose cycles meeting $D$ have color $+1$ receives weight $z^{D_{\mathrm{down}}(\sigma)}$ relative to $\mathbb{P}_b$. For $D = D_0$, its partition function is
\begin{equation}\tag{2.3}\label{eq:2.3}
\begin{aligned}
Z_\Lambda^+(\beta, h) &:= e^{\beta w_\Lambda / 4 + \beta h S|\Lambda|}\,\mathbb{E}_b \sum_{\sigma : \sigma|_{D_0} = +1} z^{D_{\mathrm{down}}(\sigma)} \\
&= e^{\beta w_\Lambda / 4 + \beta h S|\Lambda|}\,\mathbb{E}_b \prod_{C : C \cap D_0 = \emptyset} \big(1 + z^{a_C}\big),
\end{aligned}
\end{equation}
with normalized pressure $p_N^+(\beta, h) := (\beta|\Lambda_N|)^{-1}\log Z_{\Lambda_N}^+(\beta, h)$. Let $d_{D, z}(i)$ denote the probability under this $z$-weighted $D$-pinned color law that a post-seam time-zero slot $i \in V_\Lambda$ receives color $-1$. Differentiating \eqref{eq:2.3} in $h$ gives
\begin{equation}\tag{2.4}\label{eq:2.4}
S - \partial_h p_N^+(\beta, h) = \frac{1}{|\Lambda_N|} \sum_{i \in V_{\Lambda_N}} d_{D_0, z}(i) \qquad (h \ge 0).
\end{equation}
Since every cycle $C$ through $i$ contains $a_C \ge 1$ time-zero slots, conditioning on $\omega$ gives the pointwise bound
\begin{equation}\tag{2.5}\label{eq:2.5}
0 \le d_{D, z}(i) \le \frac{z}{1 + z} \le z \qquad \text{for every } i \in V_\Lambda, \; z \in [0, 1], \text{ and every } D.
\end{equation}

\subsection{The exact finite-volume field identity}\label{sec:2.2}

We now establish the main algebraic identity of the paper. Starting from the extra-pin mixture of \cite[Lemma~7.2]{Ope26b}, we take the average over the random pins before we introduce the comparison walk. So the pins may lie anywhere, while in \cite[Proposition~3.1]{Ope26c} they must stay far from $i$. Matrices act in the column-forward convention throughout: a permutation $\pi$ satisfies $\Pi e_j = e_{\pi(j)}$, and a substochastic transition matrix $U$ has entry $U_{xy}$ equal to the probability of moving from $y$ to $x$.

The definitions that follow have one aim. They replace the factor $z^{D_{\mathrm{down}}}$, through which the field enters, by random pins $F$, and prepare the average over $F$.

Fix a finite or allowed deterministic pin set $D$, a post-seam time-zero slot $i \in V_\Lambda$ with $(i, 0) \notin D$, and $z \in [0, 1]$. Let $F \subseteq V_\Lambda \setminus \{i\}$ be a random subset of post-seam time-zero slots under the product law $\mathbb{P}_F^{\mathrm{Bern}}$ that includes each $j \in V_\Lambda \setminus \{i\}$ independently with probability $1 - z$ and excludes it with probability $z$. Define
\begin{equation}\tag{2.6}\label{eq:2.6}
E := D \cup (F \times \{0\}), \qquad P := E \cup \{(i, 0)\},
\end{equation}
and tilt the law of $F$ by the zero-field partition weight $Z_P \ge 1$:
\begin{equation}\tag{2.7}\label{eq:2.7}
w_F := \frac{\mathbb{P}_F^{\mathrm{Bern}}(F)\,Z_P}{W}, \qquad W := \mathbb{E}_F^{\mathrm{Bern}}[Z_P] \ge 1.
\end{equation}
We will see that $W$ is the total weight of the configurations in which the slot $i$ is up (see \eqref{eq:2.13}), and $w_F$ is the share of $F$ in it.

For each $F$, draw the $P$-pinned picture $\omega$ from $\mathbf{P}_P$ and expose the set $A_{\mathrm{exp}} \subseteq V_\Lambda \setminus \{i\}$ of time-zero slots on cycles missing $P$, along with their trajectories on $[0, \beta)$ and endpoint seam mappings, as in \cite[Section~2.4]{Ope26b}. Write $a$ for this exposure and let $\mathbf{P}_P^{\mathrm{exp}}$ be its marginal law under $\mathbf{P}_P$. The convex mixture
\begin{equation}\tag{2.8}\label{eq:2.8}
\nu(da) := \sum_{F \subseteq V_\Lambda \setminus \{i\}} w_F\,\mathbf{P}_P^{\mathrm{exp}}(da)
\end{equation}
defines a probability measure on exposures.

Fix an exposure $a$ avoiding $D \cup \{(i, 0)\}$, and write
\[
H_0 = H_0(a) := V_\Lambda \setminus A_{\mathrm{exp}}
\]
for its time-zero hole set, so $i \in H_0$. We call the exposed slots obstacles, and the path of an exposed slot in time an obstacle strand. The other slots are holes, or available slots. Under \cite[Section~2.4]{Ope26b}, the unconditioned remaining-picture law $Q_a$ on holes combines independent rate-$c_e$ Poisson exchanges on available hole edges, deterministic forced transports at exposed jumps, and independent uniform residual seam completions at each site. Let $U = U(a)$ be the one-period column-forward transition matrix on $H_0$ of the fresh hole walk under $Q_a$ \emph{killed on arrival at $D$ alone}, not at $F$ and not at $i$ (see \eqref{eq:2.9} for a formula).

Decompose $H_0 = \{i\} \sqcup B$ with $B := H_0 \setminus \{i\}$. Let $q_z(a)$ be the first positive return probability to $i$ of the periodic $D$-killed fresh hole walk with an independent survival factor $z$ on every period up to and including the return period:
\begin{equation}\tag{2.9}\label{eq:2.10}
q_z(a) := z U_{ii} + \sum_{m=0}^\infty z^{m+2}\, U_{iB}\, U_{BB}^m\, U_{Bi} = z U_{ii} + z^2 U_{iB}(I - z U_{BB})^{-1} U_{Bi} \qquad (0 < z < 1),
\end{equation}
together with $q_0(a) := 0$ and
\[
q_1(a) := \lim_{z \uparrow 1} q_z(a) = \Pr_{a, i}^{\mathrm{walk}}(\tau_i^+ < \tau_D).
\]

\needspace{4\baselineskip}
\begin{theorem}[Exact finite-volume field identity]\label{thm:2.1}
For every finite cube $\Lambda$, every finite or allowed deterministic pin set $D$, every post-seam time-zero slot $i \in V_\Lambda$ with $(i, 0) \notin D$, and every $z \in [0, 1]$,
\begin{equation}\tag{2.10}\label{eq:2.11}
d_{D, z}(i) = \frac{r_z}{1 + r_z}, \qquad r_z := \int q_z(a)\, d\nu(a).
\end{equation}
\end{theorem}

The proof is given in Appendix~\ref{sec:field-identity}. Its idea is as follows. The number $r_z$ is a ratio $W_{\mathrm{down}}/W_{\mathrm{up}}$. Here $W_{\mathrm{down}}$ is the total weight of the pictures and colorings in which the slot $i$ is down, and $W_{\mathrm{up}}$ is the total weight of those in which it is up. This explains the form $r_z/(1 + r_z)$.

The field enters these weights through the factor $z^{D_{\mathrm{down}}}$, which is itself a probability. If $n$ given slots other than $i$ are down, then the random set $F$ contains none of them with probability $z^n$. So we can drop the factor and hold the slots of $F$ up instead. Only the slot $i$, when it is down, keeps its factor $z$, because $F$ never contains $i$. Now fix $F$ and the exposure $a$. We have to compute the probability, under $Q_a$, that every remaining loop meets a pin. This probability is a determinant. Let $M$ be the random matrix that moves the holes through one period and kills them at $D$, so that $U$ is its mean, and let $R$ be the diagonal matrix that kills them at the pinned slots at time zero. Then $\det(I - RM)$ is $0$ if some loop avoids all pins, and it is $1$ if every loop meets a pin. By a property of random exchanges \cite[Lemma~2.6]{Ope26b}, the mean of $\det(I - RM)$ is $\det(I - RU)$.

A random pin at the slot $b$ changes only the row $b$ of $I - RU$, and a determinant is linear in each row. Hence the average over the independent pins of $F$ multiplies each row of $U$, except the row $i$, by $z$. After this average the random pins are gone, and $z$ has become the probability to survive one period. Two such determinants remain, one with a pin at $i$ and one without. By a Schur complement, $z$ times their difference is the first determinant times the series \eqref{eq:2.10} for $q_z(a)$. The first determinant itself belongs to the weight of $a$ in the measure $\nu$.

\needspace{4\baselineskip}
\begin{remark}[Equivalent ghost-switch derivation]\label{rem:2.2}
Theorem~\ref{thm:2.1} also follows from the stationary-ghost construction of \cite[Section~3.1 and (2.16)]{Ope26d}: attach a pinned stationary ghost (called an auxiliary slot in Section~\ref{subsec:sparse-pins}) to every time-zero slot (including $i$) with post-seam switch probability $1 - z$, and test $i$ immediately after the switch layer. In that enlarged ghost picture, the singleton pin ratio gives
\[
\frac{W_{\mathrm{down}}}{W_{\mathrm{up}}} = \mathbf{P}_P(\text{next pin from } i \text{ is } i).
\]
Under the law with $i$ pinned, the real cycle of $i$ is already pinned, so the switch at $i$ cannot alter the exposure and the exposure marginal coincides with $\nu$. Any fresh walk entering a ghost hits a ghost pin before returning to a real slot, so surviving one switch layer per period multiplies the $D$-only real-hole kernel $U$ by the scalar $z$.
\end{remark}

\needspace{4\baselineskip}
\begin{corollary}[Convex-mixture transfer of uniform obstacle bounds]\label{cor:2.3}
In the setting of Theorem~\ref{thm:2.1} with $D = D_0$, let $\Phi(a) \ge 0$ be any measurable functional of the exposure $a$ satisfying $\mathbb{E}_{P}[\Phi(a)] \le \varepsilon$ uniformly over all deterministic allowed pin sets $P = D_0 \cup F_{\mathrm{det}}$ with $F_{\mathrm{det}}$ finite. Then $\int \Phi(a)\,d\nu(a) \le \varepsilon$ uniformly in $z \in [0, 1]$, while the fresh-hole propagator $U(a)$ entering $q_z(a)$ in \eqref{eq:2.10} has zero killing outside $D_0$.
\end{corollary}

\begin{proof}
Immediate from the convex-mixture formula \eqref{eq:2.8} with $w_F \ge 0$ and $\sum_F w_F = 1$.
\end{proof}

\section{Comparison with a Free Walk}\label{sec:compare}

Theorem~\ref{thm:2.1} expresses the magnetization through the return probabilities $q_z(a)$ of a random walk among obstacles. In this section we compare them with the return probability of a free walk, and we explain why the comparison is precise enough for Dyson's correction. The proof is given in Appendices~\ref{sec:3} to~\ref{sec:6}. It follows the method of \cite{Ope26c}, which compares return probabilities through capacities, and it uses the lattice estimates of \cite{Ope26a, Ope26b}.

\subsection{The free walk}

Let $p_t(y)$ be the probability that a continuous-time random walk on $\mathbb{Z}^d$ with jump rates $S J(v)$, $v \in A$, moves from $0$ to $y$ in time $t$. Suppose for a moment that there are no obstacles and no boundary. In one period the walk on slots then follows this walk for time $\beta$ and ends in a slot chosen uniformly at its site. We write $U_0$ for the transition matrix of this free walk over one period (see \eqref{eq:4.1}). After $n$ periods the walk is again at the slot $i$ with probability $(U_0^n)_{ii} = p_{n\beta}(0)/\ell$. We set
\begin{equation}\tag{3.1}\label{eq:compare-1}
v_z(i) := \frac{1}{\ell} \sum_{n = 1}^\infty z^n p_{n\beta}(0), \qquad c_z := \frac{1}{1 + v_z(i)}.
\end{equation}
Here $v_z(i)$ is the expected number of returns to $i$ of a free walk that survives each period with probability $z$. Its probability to return at least once is therefore $v_z(i)/(1 + v_z(i)) = 1 - c_z$. The sum in \eqref{eq:compare-1} is the density of the ideal magnon gas, that is, $\ell\, v_z(i) = n_{S,J}^{\mathrm{sw}}(\beta, h)$ for $z = e^{-\beta h}$ (see \eqref{eq:7.6}).

For the statement we need a slot so far from the boundary that the boundary plays no role. Let $R_* := \lceil \beta^{5/3} \rceil$, and let $\kappa_B \ge 1$ be the constant of \eqref{eq:3.3}, which depends only on the support $A$ and on the choices made there. We write $B_r(x)$ for the closed ball of radius $r$ about $x$ in the supremum norm.

\begin{theorem}[Uniform finite-range pointwise return and down-probability comparison for $d \ge 3$]\label{thm:6.4}
Fix $d \ge 3$, $S \in \{\tfrac{1}{2}, 1, \tfrac{3}{2}, \dots\}$, and a finite-range symmetric generating interaction $J$. Set $\sigma := \delta/8 = 1/(800d)$. There exist $\beta_0 = \beta_0(d, S, J) < \infty$ and $C = C(d, S, J) < \infty$ such that for every $\beta \ge \beta_0$, every finite cube $\Lambda$, every time-zero post-seam slot $i = (x, a_0)$ with $B_{50 \kappa_B R_*}(x) \subset \Lambda^\circ$, and every fugacity $z = e^{-\beta h} \in [0, 1]$,
\begin{equation}\tag{3.2}\label{eq:6.18}
|r_z - (1 - c_z)| \le C z \beta^{-(d + 2)/2 - \sigma},
\qquad
|d_{D_0, z}(i) - v_z(i)| \le C z \beta^{-(d + 2)/2 - \sigma}.
\end{equation}
\end{theorem}

The first estimate compares $r_z$ with $1 - c_z = v_z(i)/(1 + v_z(i))$, and the second compares $r_z/(1 + r_z)$ with $v_z(i)$. This makes no difference, because $r_z$ and $v_z(i)$ have order at most $z\beta^{-d/2}$, and their squares are smaller than the error. Dyson's correction to the magnetization has order $\beta^{-(d+2)/2}$. So the theorem determines the magnetization in the cube up to an error that is smaller than Dyson's correction by a factor $\beta^{-\sigma}$, for all fields at once.

\subsection{Why obstacles do not matter to this order}

Put $\lambda := \beta^{-d/2}$. Then $\lambda/\beta = \beta^{-(d+2)/2}$ is the order of Dyson's correction, and the errors must be smaller than $\lambda/\beta$. The proof has four steps.

\emph{Obstacles are rare.} At a given time, a given slot is an obstacle with probability $O(\lambda)$, and $m \le 2d$ given slots are all obstacles with probability $O(\lambda^m)$ (Proposition~\ref{prop:3.5}). These bounds hold for every position of the pins. By Corollary~\ref{cor:2.3} they therefore also hold for the measure $\nu$ in Theorem~\ref{thm:2.1}, uniformly in $z$. We first need a weaker bound of this kind, Proposition~\ref{prop:3.4}. It shows that the obstacles leave enough room for the walk to spread, and this in turn gives the bound $O(\lambda^m)$.

\emph{The walk spreads as a free walk does.} Outside a set of configurations of probability $o(\lambda/\beta)$, the walk among the obstacles obeys the usual bound $C(1+u)^{-d/2}$ for its transition probabilities after time $u$. In the time $2\beta$, except with negligible probability, it moves only a distance that is much smaller than $R := \beta^{3/2 + \delta/4}$ (Lemmas~\ref{lem:3.8} and~\ref{lem:3.9}).

\emph{A trial function replaces the walk.} The probability that the walk does not return is a capacity, and one can estimate a capacity with a trial function. We take the potential of the free walk, cut off at distance $R$ from $i$, and call it $h_*$. It is not exactly harmonic for the walk among the obstacles, and we write $\mu_+^{(z)}$ for its defect. Lemma~\ref{lem:4.4} then bounds the error by
\[
|q_z(a) - (1 - c_z)| \le |\langle h_*, \mu_+^{(z)} \rangle| + 2 X_z^2 + 2\varepsilon_z,
\]
where $\varepsilon_z$ is negligible and $X_z$ measures the defects of the walk and of its adjoint in the norm dual to the energy. The first term is linear in the defect and the second is quadratic. The cutoff alone costs an error of order $\beta^{-1} R^{2-d}$. This is smaller than $\lambda/\beta$ in every dimension $d \ge 3$, and only just so in dimension three. The scale $R$ is chosen for this reason.

\emph{A single obstacle cancels its own error.} This is the decisive step. It was found in \cite[Section~6]{Ope26c} for nearest neighbors in dimension three. If we add up the absolute values of the errors that all obstacles cause, then their density $\lambda$ and the size of the trial function give a bound of order
\[
\lambda \cdot \beta^{-1} (1 + \log\beta)
\]
in dimension three (see \eqref{eq:5.2}). This is $\lambda/\beta$ times a logarithm. Such a count therefore just fails to reach Dyson's correction, and one has to use signs. In dimensions $d \ge 4$ the same count would suffice for the linear term. We follow the obstacles during time intervals of length about $L_{\mathrm{blk}} = \beta^\delta$. During such an interval most obstacles are isolated, which means that no other obstacle comes near. The errors of an isolated obstacle form a telescoping sum. Up to a small error from the cutoff, only the difference of the trial function, evolved in time, between the two ends of its path remains (Lemma~\ref{lem:4.2}). In this time an obstacle makes up to order $L_{\mathrm{blk}}$ jumps, but it moves only a distance of order $L_{\mathrm{blk}}^{3/4}$ at most, because its jumps have mean zero. So the signed error is smaller than the sum of the absolute values by a factor $L_{\mathrm{blk}}^{-1/4} = \beta^{-\delta/4}$. In dimension three the same cancellation is needed once more, for the quadratic term. The logarithms cost half of this gain, and what is left is the factor $\beta^{-\delta/8} = \beta^{-\sigma}$ in Theorem~\ref{thm:6.4}.

For nearest neighbors in dimension three and at zero field, these are the steps of \cite{Ope26c}. New here are the factor $z$ together with pins in arbitrary position, the general coupling, and the general dimension. We also state the rate $\beta^{-\sigma}$, where \cite[Proposition~3.1]{Ope26c} has an error $o(\lambda/\beta)$.

The appendices follow these steps. Appendix~\ref{sec:3} contains the first two, and also the geometry of a general coupling. Appendix~\ref{sec:4} constructs the trial function and proves the cancellation, Appendix~\ref{sec:5} bounds the linear term, and Appendix~\ref{sec:6} bounds the quadratic term and completes the proof.

\section{From the Magnetization to the Free Energy}\label{sec:7}

Theorems~\ref{thm:2.1} and~\ref{thm:6.4} give the magnetization in a large cube, uniformly in the field. In this section we pass to infinite volume, integrate over the field to obtain the free energy, and expand the integrals \eqref{eq:1.8} and \eqref{eq:1.9} at low temperature. We also prove Corollary~\ref{cor:1.2}. Section~\ref{sec:analyticity} then improves the factor $z$ in the error to $z^2$ and treats the susceptibility.

\subsection{Boundary conditions, and the pressure in strong fields}\label{subsec:7.1}

\begin{proposition}[Boundary pressure equivalence and high-field intercept]\label{prop:7.1}
Fix $d \ge 3$, $S \in \{\frac{1}{2}, 1, \frac{3}{2}, \dots\}$, and $J$ satisfying \eqref{eq:1.1}. For every fixed $\beta > 0$ and $h \ge 0$:
\begin{enumerate}
\item $\lim_{N \to \infty} p_N^+(\beta, h) = p_{S,J}(\beta, h)$.
\item The thermodynamic pressure obeys the exact high-field sandwich
\begin{equation}\tag{4.1}\label{eq:7.1}
0 \le p_{S,J}(\beta, h) - S h + e_0(S, J) \le \frac{2S}{\beta}\,e^{-\beta h}.
\end{equation}
As a direct consequence, $\lim_{h \to \infty}\big(p_{S,J}(\beta, h) - S h\big) = -e_0(S, J)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(1) follows from the surface-bound argument of \cite[Proposition~7.1, (7.1)--(7.2)]{Ope26b}, which requires no restriction on the spatial dimension. Write $p_N(\beta, h) := (\beta|\Lambda_N|)^{-1}\log Z_{\Lambda_N}(\beta, h)$ and factor out $e^{\beta h S|\Lambda_N|}$; the remaining picture weight is $W_h = \prod_C (1 + e^{-\beta h a_C})$. Denote by $\mathbb{E}_h$ the normalized expectation with density proportional to $W_h$ under $\mathbb{P}_b$. Conditioned on $\omega$, each cycle meeting $D_0$ receives color $+1$ with probability at least $\frac{1}{2}$, so
\[
1 \ge \frac{Z_{\Lambda_N}^+(\beta, h)}{Z_{\Lambda_N}(\beta, h)}
\ge \mathbb{E}_h\!\left[2^{-b_\partial}\right]
\ge \exp\!\big(-(\log 2)\,\mathbb{E}_h[b_\partial]\big).
\]
Here $b_\partial$ is the number of cycles that meet $D_0$. It satisfies $b_\partial \le \ell|\partial_A \Lambda_N| + 2 N_\partial$, where $N_\partial$ counts marks incident to $\partial_A \Lambda_N$. Mark insertion loses a factor of at most $4$ and gives $\mathbb{E}_h[N_\partial] \le C\beta |\partial_A \Lambda_N|$. Dividing the log ratio by $\beta|\Lambda_N|$ yields
\[
0 \le p_N(\beta, h) - p_N^+(\beta, h)
\le \frac{C(1 + \beta)|\partial_A \Lambda_N|}{\beta|\Lambda_N|},
\]
which tends to $0$ as $N \to \infty$.

For part~(2), recall from \eqref{eq:2.1} that
\begin{equation}\tag{4.2}\label{eq:7.2}
p_N(\beta, h)
= \frac{w_{\Lambda_N}}{4|\Lambda_N|} + S h
+ \frac{1}{\beta |\Lambda_N|}\log \mathbb{E}_b \prod_C \big(1 + z^{a_C}\big),
\qquad z = e^{-\beta h} \in (0, 1].
\end{equation}
Since $a_C \ge 1$ and $z \ge 0$, the binomial inequality gives $1 \le 1 + z^{a_C} \le (1 + z)^{a_C}$ for every cycle $C$. Multiplying over all cycles and using $\sum_C a_C = \ell |\Lambda_N| = 2S|\Lambda_N|$ produces
\begin{equation}\tag{4.3}\label{eq:7.3}
1 \le \prod_C \big(1 + z^{a_C}\big) \le (1 + z)^{2S|\Lambda_N|}.
\end{equation}
Take logarithms, divide by $\beta |\Lambda_N|$, and apply $\log(1 + z) \le z = e^{-\beta h}$ to obtain
\begin{equation}\tag{4.4}\label{eq:7.4}
0 \le p_N(\beta, h) - S h - \frac{w_{\Lambda_N}}{4|\Lambda_N|}
\le \frac{2S}{\beta}\,e^{-\beta h}.
\end{equation}
In the ground-state sum $w_{\Lambda_N} = 2S^2 \sum_{x, y \in \Lambda_N} J(y - x)$, boundary terms contribute $O(|\partial_A \Lambda_N|)$, so
\[
\lim_{N \to \infty}\frac{w_{\Lambda_N}}{4|\Lambda_N|}
= \frac{1}{2} S^2 w_{\mathrm{site}}
= -e_0(S, J).
\]
Passing to the limit $N \to \infty$ in \eqref{eq:7.4} establishes \eqref{eq:7.1}.
\end{proof}

\subsection{Uniform-in-field magnetization and free-energy comparison}\label{subsec:7.2}

The return probability of the kernel $p_t$ of Section~\ref{sec:compare} is
\begin{equation}\tag{4.5}\label{eq:7.5}
p_t(0)
= \int_{[-\pi, \pi]^d} \frac{d^d k}{(2\pi)^d}\,e^{-t \varepsilon_{S,J}(k)}
\qquad (t > 0).
\end{equation}
The free walk of Section~\ref{sec:compare} ends each period in a slot chosen uniformly at its site, so its transition matrix $U_0$ satisfies $(U_0^n \delta_i)(i) = \ell^{-1} p_{n\beta}(0)$ for every $n \ge 1$. For the number $v_z(i)$ of \eqref{eq:compare-1} we obtain
\begin{equation}\tag{4.6}\label{eq:7.6}
\begin{aligned}
v_z(i)
&= \sum_{n=1}^\infty z^n (U_0^n \delta_i)(i)
= \frac{1}{\ell} \sum_{n=1}^\infty z^n p_{n\beta}(0) \\
&= \frac{1}{\ell}\, n_{S,J}^{\mathrm{sw}}(\beta, h)
\qquad (h \ge 0, \; z = e^{-\beta h}).
\end{aligned}
\end{equation}
The last equality follows from Tonelli's theorem and the geometric series
\[
\sum_{n=1}^\infty e^{-n\beta(\varepsilon_{S,J}(k) + h)}
= \frac{1}{e^{\beta(\varepsilon_{S,J}(k) + h)} - 1}.
\]

\begin{proposition}[Uniform-in-field linear-fugacity comparison]\label{prop:7.2}
Fix $d \ge 3$, $S$, and $J$ as in \eqref{eq:1.1}, and let $\sigma = \frac{1}{800d}$ as in \eqref{eq:1.11}. There exist $\beta_0 = \beta_0(d, S, J) < \infty$ and $C = C(d, S, J) < \infty$ such that for all $\beta \ge \beta_0$ and all $h \ge 0$ (with $z = e^{-\beta h}$):
\begin{enumerate}
\item For every $h > 0$, both one-sided pressure derivatives satisfy
\begin{equation}\tag{4.7}\label{eq:7.7}
\left|S - \partial_h^\pm p_{S,J}(\beta, h) - n_{S,J}^{\mathrm{sw}}(\beta, h)\right|
\le C\, z\,\beta^{-(d+2)/2 - \sigma},
\end{equation}
and at $h = 0$ the right derivative $m_{S,J}(\beta) = \partial_h^+ p_{S,J}(\beta, 0)$ satisfies
\begin{equation}\tag{4.8}\label{eq:7.8}
\left|S - m_{S,J}(\beta) - n_{S,J}^{\mathrm{sw}}(\beta, 0)\right|
\le C\,\beta^{-(d+2)/2 - \sigma}.
\end{equation}
\item Uniformly over all $h_0 \ge 0$,
\begin{equation}\tag{4.9}\label{eq:7.9}
\left|f_{S,J}(\beta, h_0) - f_{S,J}^{\mathrm{sw}}(\beta, h_0)\right|
\le C\, e^{-\beta h_0}\,\beta^{-(d+4)/2 - \sigma}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Take $\beta \ge \beta_0$ large enough for Theorem~\ref{thm:6.4}. On each sufficiently large cube $\Lambda_N$, let
\[
\Lambda_N^{\mathrm{deep}}
:= \big\{x \in \Lambda_N : B_{50 \kappa_B R_*}(x) \subset \Lambda_N^\circ\big\}
\]
be the deep interior where Theorem~\ref{thm:6.4} applies. By \eqref{eq:7.6}, $v_z(i) = \ell^{-1} n_{S,J}^{\mathrm{sw}}(\beta, h)$ for every $i \in V_{\Lambda_N}$. On every slot $i$ over $\Lambda_N^{\mathrm{deep}}$ and for all $h \ge 0$, Theorem~\ref{thm:6.4} gives
\begin{equation}\tag{4.10}\label{eq:7.10}
\left|d_{D_0, z}(i) - v_z(i)\right|
\le C_1\, z\,\beta^{-(d+2)/2 - \sigma}.
\end{equation}
Over the boundary collar $\Lambda_N \setminus \Lambda_N^{\mathrm{deep}}$, the pointwise estimate \eqref{eq:2.5} and the bound $0 \le v_z(i) \le C_0 z \beta^{-d/2}$ give
\[
\left|d_{D_0, z}(i) - v_z(i)\right| \le C_2\, z.
\]
Summing over $i \in V_{\Lambda_N}$ via \eqref{eq:2.4} and inserting the identity $\sum_{a=1}^\ell v_z(x, a) = n_{S,J}^{\mathrm{sw}}(\beta, h)$ from \eqref{eq:7.6}, we obtain for every $h \ge 0$
\begin{equation}\tag{4.11}\label{eq:7.11}
\left|\big(S - \partial_h p_N^+(\beta, h)\big) - n_{S,J}^{\mathrm{sw}}(\beta, h)\right|
\le \ell C_1\, z\,\beta^{-(d+2)/2 - \sigma}
+ \ell C_2\, z\,\frac{|\Lambda_N \setminus \Lambda_N^{\mathrm{deep}}|}{|\Lambda_N|}.
\end{equation}

Integrate \eqref{eq:7.11} over any compact interval $[h_1, h_2] \subset [0, \infty)$ to get
\begin{equation}\tag{4.12}\label{eq:7.12}
\begin{aligned}
&\left|S(h_2 - h_1) - \big(p_N^+(\beta, h_2) - p_N^+(\beta, h_1)\big) - \int_{h_1}^{h_2} n_{S,J}^{\mathrm{sw}}(\beta, h)\,dh\right| \\
&\qquad \le \left(\ell C_1 \beta^{-(d+2)/2 - \sigma} + \ell C_2 \frac{|\Lambda_N \setminus \Lambda_N^{\mathrm{deep}}|}{|\Lambda_N|}\right)\int_{h_1}^{h_2} e^{-\beta h}\,dh.
\end{aligned}
\end{equation}
Send $N \to \infty$ first at fixed $\beta, h_1, h_2$. Proposition~\ref{prop:7.1}(1) gives $p_N^+(\beta, h_j) \to p_{S,J}(\beta, h_j)$ for $j = 1, 2$, while the boundary fraction satisfies $|\Lambda_N \setminus \Lambda_N^{\mathrm{deep}}| / |\Lambda_N| = O(R_*/N) \to 0$. Putting $C := \ell C_1$, every pair $0 \le h_1 < h_2$ obeys
\begin{equation}\tag{4.13}\label{eq:7.13}
\begin{aligned}
&\left|S(h_2 - h_1) - \big(p_{S,J}(\beta, h_2) - p_{S,J}(\beta, h_1)\big) - \int_{h_1}^{h_2} n_{S,J}^{\mathrm{sw}}(\beta, h)\,dh\right| \\
&\qquad \le C\,\beta^{-(d+2)/2 - \sigma}\int_{h_1}^{h_2} e^{-\beta h}\,dh.
\end{aligned}
\end{equation}

Since $d \ge 3$, the Bose density integrand satisfies the uniform domination
\[
0 \le \frac{1}{e^{\beta(\varepsilon_{S,J}(k) + h)} - 1}
\le \frac{1}{e^{\beta\varepsilon_{S,J}(k)} - 1}
\in L^1\!\left([-\pi, \pi]^d\right)
\qquad (h \ge 0).
\]
Dominated convergence makes $h \mapsto n_{S,J}^{\mathrm{sw}}(\beta, h)$ continuous on $[0, \infty)$ all the way down to $h = 0$. Divide \eqref{eq:7.13} by $h_2 - h_1$ and send $h_2 \downarrow h_1$ for any $h_1 \ge 0$ to obtain
\[
\left|S - \partial_h^+ p_{S,J}(\beta, h_1) - n_{S,J}^{\mathrm{sw}}(\beta, h_1)\right|
\le C\, e^{-\beta h_1}\,\beta^{-(d+2)/2 - \sigma},
\]
which gives \eqref{eq:7.8} at $h_1 = 0$ and the $+$ case of \eqref{eq:7.7} for $h_1 > 0$. Fixing $h_2 > 0$ and sending $h_1 \uparrow h_2$ establishes the $-$ case of \eqref{eq:7.7}.

For part~(2), take $h_1 = h_0 \ge 0$ and let $h_2 \to \infty$ in \eqref{eq:7.13}. By Proposition~\ref{prop:7.1}(2) and $p_{S,J}(\beta, h_0) = -f_{S,J}(\beta, h_0)$,
\[
\begin{aligned}
&\lim_{h_2 \to \infty}\Big[S(h_2 - h_0) - \big(p_{S,J}(\beta, h_2) - p_{S,J}(\beta, h_0)\big)\Big] \\
&\qquad = e_0(S, J) - S h_0 - f_{S,J}(\beta, h_0).
\end{aligned}
\]
On the ideal side, Tonelli's theorem and the antiderivative $\frac{d}{dh}[-\beta^{-1}\log(1 - e^{-\beta(\varepsilon + h)})] = -(e^{\beta(\varepsilon + h)} - 1)^{-1}$ yield
\begin{equation}\tag{4.14}\label{eq:7.14}
\begin{aligned}
\int_{h_0}^\infty n_{S,J}^{\mathrm{sw}}(\beta, h)\,dh
&= -\frac{1}{\beta}\int_{[-\pi, \pi]^d} \frac{d^d k}{(2\pi)^d} \log\!\left(1 - e^{-\beta(\varepsilon_{S,J}(k) + h_0)}\right) \\
&= e_0(S, J) - S h_0 - f_{S,J}^{\mathrm{sw}}(\beta, h_0).
\end{aligned}
\end{equation}
Taking $h_2 \to \infty$ in \eqref{eq:7.13} and using $\int_{h_0}^\infty e^{-\beta h}\,dh = \beta^{-1} e^{-\beta h_0}$ delivers \eqref{eq:7.9}.
\end{proof}

\subsection{Expansion of the lattice integrals, and the internal energy}\label{subsec:7.3}

\begin{lemma}[Uniform Gaussian expansion of ideal spin-wave observables]\label{lem:7.3}
Fix $d \ge 3$, $S$, and $J$ as in \eqref{eq:1.1}. Then:
\begin{enumerate}
\item For all $t \ge 1$,
\begin{equation}\tag{4.15}\label{eq:7.15}
p_t(0)
= \kappa_{S,J}\, t^{-d/2}\!\left(1 + \gamma_{S,J}\, t^{-1}\right)
+ O\!\left(t^{-d/2 - 2}\right).
\end{equation}
\item Uniformly over all $\beta \ge 1$ and all $h \ge 0$ (with $z = e^{-\beta h}$),
\begin{equation}\tag{4.16}\label{eq:7.16}
\begin{aligned}
n_{S,J}^{\mathrm{sw}}(\beta, h)
&= \kappa_{S,J}\!\left[\operatorname{Li}_{\frac{d}{2}}(z)\,\beta^{-d/2}
+ \gamma_{S,J}\operatorname{Li}_{\frac{d+2}{2}}(z)\,\beta^{-(d+2)/2}\right] \\
&\quad + O\!\left(z\,\beta^{-(d+4)/2}\right),
\end{aligned}
\end{equation}
\begin{equation}\tag{4.17}\label{eq:7.17}
\begin{aligned}
f_{S,J}^{\mathrm{sw}}(\beta, h)
&= e_0(S, J) - S h
- \kappa_{S,J}\!\left[\operatorname{Li}_{\frac{d+2}{2}}(z)\,\beta^{-(d+2)/2}
+ \gamma_{S,J}\operatorname{Li}_{\frac{d+4}{2}}(z)\,\beta^{-(d+4)/2}\right] \\
&\quad + O\!\left(z\,\beta^{-(d+6)/2}\right).
\end{aligned}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Because $A$ generates $\mathbb{Z}^d$, the even smooth dispersion $\varepsilon_{S,J}(k) = S\sum_{v \in A} J(v)(1 - \cos(k \cdot v))$ vanishes on $[-\pi, \pi]^d$ only at $k = 0$ and obeys $\varepsilon_{S,J}(k) \ge c_1 |k|^2$ there for some constant $c_1 > 0$. Expanding $\cos(k \cdot v) = 1 - \frac{1}{2}(k \cdot v)^2 + \frac{1}{24}(k \cdot v)^4 + O(|k|^6)$ gives
\begin{equation}\tag{4.18}\label{eq:7.18}
\begin{aligned}
\varepsilon_{S,J}(k) &= k^T D_{S,J} k - Q(k) + R_6(k), \\
Q(k) &:= \frac{S}{24}\sum_{v \in A} J(v)(k \cdot v)^4,
\qquad |R_6(k)| \le C_0 |k|^6.
\end{aligned}
\end{equation}
Choose $t_0 \ge 1$ so that $t^{-2/5} < \pi$ for all $t \ge t_0$, and split \eqref{eq:7.5} across the ball $B_t := \{k \in [-\pi, \pi]^d : |k| \le t^{-2/5}\}$. Outside $B_t$, the bound $t\varepsilon_{S,J}(k) \ge c_1 t^{1/5}$ yields
\[
\int_{[-\pi, \pi]^d \setminus B_t} \frac{d^d k}{(2\pi)^d}\,e^{-t\varepsilon_{S,J}(k)}
\le e^{-c_1 t^{1/5}}
= O\!\left(t^{-d/2 - 2}\right).
\]
Inside $B_t$, we have $t Q(k) \le C t^{-3/5} \le C$ and $t |R_6(k)| \le C t^{-7/5}$. Taylor's theorem therefore gives
\begin{equation}\tag{4.19}\label{eq:7.19}
e^{t Q(k) - t R_6(k)} = 1 + t Q(k) + O\!\left(t^2 |k|^8 + t |k|^6\right)
\qquad (k \in B_t).
\end{equation}

Change variables to $y := \sqrt{2t}\, D_{S,J}^{1/2} k$, so that
\[
t\, k^T D_{S,J} k = \frac{1}{2}|y|^2,
\qquad
d^d k = (2t)^{-d/2}(\det D_{S,J})^{-1/2}\, d^d y.
\]
The image of $B_t$ contains $\{|y| \le c_2 t^{1/10}\}$, so extending the Gaussian integrals from that image to $\mathbb{R}^d$ incurs an error $O(e^{-c_3 t^{1/5}}) = O(t^{-d/2 - 2})$. Put $w_v := (2 D_{S,J})^{-1/2} v$. A standard Gaussian vector $Y \sim \mathcal{N}(0, I_d)$ satisfies
\begin{equation}\tag{4.20}\label{eq:7.20}
\mathbb{E}\!\left[(Y \cdot w_v)^4\right]
= 3 \|w_v\|_2^4
= \frac{3}{4}\big(v^T D_{S,J}^{-1} v\big)^2.
\end{equation}
Because $(2\pi)^{-d} 2^{-d/2} (\det D_{S,J})^{-1/2} (2\pi)^{d/2} = (4\pi)^{-d/2}(\det D_{S,J})^{-1/2} = \kappa_{S,J}$, the Gaussian integral evaluates to
\begin{equation}\tag{4.21}\label{eq:7.21}
\begin{aligned}
p_t(0)
&= \kappa_{S,J}\, t^{-d/2} \!\left[1 + t^{-1}\,\frac{S}{24}\sum_{v \in A} J(v)\,\frac{3}{4}\big(v^T D_{S,J}^{-1} v\big)^2 + O(t^{-2})\right] \\
&= \kappa_{S,J}\, t^{-d/2}(1 + \gamma_{S,J} t^{-1}) + O(t^{-d/2 - 2}).
\end{aligned}
\end{equation}
Boundedness of $p_t(0)$ covers $1 \le t \le t_0$, so \eqref{eq:7.15} holds for every $t \ge 1$.

To deduce \eqref{eq:7.16}, insert \eqref{eq:7.15} at $t = n\beta$ into $n_{S,J}^{\mathrm{sw}}(\beta, h) = \sum_{n=1}^\infty z^n p_{n\beta}(0)$. Across all $z \in [0, 1]$, the remainder sum satisfies
\[
C\beta^{-(d+4)/2}\sum_{n=1}^\infty z^n n^{-d/2 - 2}
\le C \zeta\!\left(\frac{d}{2} + 2\right) z\,\beta^{-(d+4)/2}.
\]
For \eqref{eq:7.17}, expand $-\log(1 - z e^{-\beta\varepsilon_{S,J}(k)}) = \sum_{n=1}^\infty \frac{z^n}{n} e^{-n\beta\varepsilon_{S,J}(k)}$ in \eqref{eq:1.9}:
\[
e_0(S, J) - S h - f_{S,J}^{\mathrm{sw}}(\beta, h)
= \frac{1}{\beta}\sum_{n=1}^\infty \frac{z^n}{n}\,p_{n\beta}(0).
\]
Substituting \eqref{eq:7.15} into this series gives \eqref{eq:7.17}, with error bounded by $C \zeta(d/2 + 3)\, z\,\beta^{-(d+6)/2}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:1.2}]
Set $g(\beta) := -\beta f_{S,J}(\beta, 0)$, the $N \to \infty$ limit of the finite-volume log-partition densities
\[
g_N(\beta) := |\Lambda_N|^{-1}\log \operatorname{Tr} e^{-\beta H_{S,N}^J}.
\]
Because $\partial_\beta^2 \log \operatorname{Tr} e^{-\beta H_{S,N}^J} = \operatorname{Var}_{\beta, N}(H_{S,N}^J) \ge 0$, each $g_N$ is convex in $\beta$. Hence $g$ is convex on $(0, \infty)$, and its one-sided derivatives satisfy $-u_{S,J}^+(\beta) = g'_+(\beta)$ and $-u_{S,J}^-(\beta) = g'_-(\beta)$. Proposition~\ref{prop:7.2}(2) and Lemma~\ref{lem:7.3}(2) at $h = 0$ give
\begin{equation}\tag{4.22}\label{eq:7.22}
g(\beta) = -\beta e_0(S, J) + A_0 \beta^{-d/2} + A_1 \beta^{-(d+2)/2} + E(\beta),
\qquad |E(\beta)| \le C \beta^{-(d+2)/2 - \sigma},
\end{equation}
where $A_0 := \kappa_{S,J}\zeta(\frac{d+2}{2})$ and $A_1 := \kappa_{S,J}\gamma_{S,J}\zeta(\frac{d+4}{2})$.

Choose the step $\Delta := \beta^{1/2 - \sigma/2} = o(\beta)$. Convexity of $g$ implies
\begin{equation}\tag{4.23}\label{eq:7.23}
\frac{g(\beta) - g(\beta - \Delta)}{\Delta}
\le g'_-(\beta)
\le g'_+(\beta)
\le \frac{g(\beta + \Delta) - g(\beta)}{\Delta}.
\end{equation}
Apply Taylor's theorem to the power-law terms across $\beta \pm \Delta$:
\[
\begin{aligned}
\frac{(\beta \pm \Delta)^{-d/2} - \beta^{-d/2}}{\pm \Delta}
&= -\frac{d}{2}\beta^{-(d+2)/2} + O\!\left(\beta^{-d/2 - 2}\Delta\right), \\
\frac{(\beta \pm \Delta)^{-(d+2)/2} - \beta^{-(d+2)/2}}{\pm \Delta}
&= O\!\left(\beta^{-d/2 - 2}\right).
\end{aligned}
\]
Meanwhile, the difference quotient of the error term obeys
\[
\frac{|E(\beta \pm \Delta) - E(\beta)|}{\Delta}
= O\!\left(\frac{\beta^{-(d+2)/2 - \sigma}}{\Delta}\right)
= O\!\left(\beta^{-(d+3)/2 - \sigma/2}\right).
\]
Because $\beta^{-d/2 - 2}\Delta$ also equals $\beta^{-(d+3)/2 - \sigma/2}$, the two remainder terms match and dominate $O(\beta^{-d/2 - 2})$. Substituting into \eqref{eq:7.23} and reversing signs proves \eqref{eq:1.15}.
\end{proof}

\section{Analyticity, the One-Magnon Sector, and Longitudinal Response}\label{sec:analyticity}

In this section we complete the proofs of Theorems~\ref{thm:1.1} and~\ref{thm:1.3}. The magnetization is an analytic function of $z$ in the unit disk. The states with one magnon give its linear coefficient at $z = 0$ exactly, and so the factor $z$ in the error improves to $z^2$. Analyticity also turns an estimate on the real axis into an estimate for the derivative, and this gives the susceptibility.

\subsection{The analytic deficit}\label{subsec:analytic-deficit}

Write $\alpha = d/2$ and $z = e^{-\beta h}$, and suppress the fixed indices $S, J$ on thermodynamic functions throughout this section. On the even torus $\Lambda_L = \Lambda_L^{\mathrm{per}} = (\mathbb{Z}/L\mathbb{Z})^d$ of volume $V = L^d$ with $L > 2r_A$, abbreviate
\[
H_L = H_{S,L}^{\mathrm{per},J},
\qquad
Z_L(h) = Z_L^{\mathrm{per}}(\beta,h),
\qquad
M_L^a = \sum_x S_x^a.
\]
Replacing a free cube by a periodic torus of side $L$ of either parity changes the exponent by an operator of norm $O_\beta(L^{d-1})$. By eigenvalue comparison, the normalized log traces share the same thermodynamic limit independently of side parity. Since $[H_L, M_L^3] = 0$, the normalized partition polynomial is
\begin{equation}\tag{5.1}\label{eq:8.1}
  P_L(z) = \operatorname{Tr}\!\left(e^{-\beta(H_L - e_0 V)} z^{SV - M_L^3}\right),
  \qquad
  Z_L(h) = e^{\beta V(Sh - e_0)} P_L(e^{-\beta h}).
\end{equation}
Both extreme spin levels are one-dimensional with energy $e_0 V$, so $P_L$ has degree $\ell V$ and constant term $1$.

Zero-freeness comes from \cite[Lemma~2.3]{Ope26d} on layered traces. An admissible layer is a nonzero scalar multiple of the expectation of a permutation operator built as a limit of products of independent Bernoulli transpositions and fixed permutations. A cyclic trace of such layers interleaved with tensor products of single-slot matrices cannot vanish when each single-slot matrix obeys
\[
\begin{pmatrix} 1 \\ x \end{pmatrix}
\longmapsto c(x)\begin{pmatrix} 1 \\ \varphi(x) \end{pmatrix},
\qquad
c(x) \ne 0,
\qquad
|\varphi(x)| < 1 \quad (|x| \le 1).
\]
That disk-contraction argument appears in \cite[(2.17)--(2.18)]{Ope26d}; it builds on the finite stability assertion of \cite[Lemmas~3.2--3.4]{Ope26a} within the stable-polynomial framework of \cite{BBL09}. By \cite[Proposition~2.1]{Ope26b}, the Poisson exchanges of rates $J(v)/2$ and the site symmetrizations of Section~\ref{sec:2} form a single admissible permutation layer. Inserting $\operatorname{diag}(1,z)$ on every slot recovers $P_L(z)$ up to a nonzero scalar, so
\begin{equation}\tag{5.2}\label{eq:8.2}
  P_L(z) \ne 0 \quad (|z| < 1),
  \qquad
  P_L(z) = z^{\ell V} P_L(1/z) \quad (z \ne 0).
\end{equation}
Spin reversal gives the second relation. Together, the two identities place all zeros of $P_L$ on the unit circle; this is the Lee--Yang circle theorem for the Heisenberg ferromagnet. It is due to Asano \cite{Asa70}; see also \cite{SF71}, and \cite[Theorem~5]{FR12} for every spin. Here we recover it from \cite[Lemma~2.3]{Ope26d}, whose proof uses the contraction method of Asano and Ruelle \cite{Asa70, Rue71}. Real analyticity of the pressure for $h > 0$ is a standard consequence.

Counting zeros with multiplicity, define
\begin{equation}\tag{5.3}\label{eq:8.3}
  g_L(z) = \frac{P_L'(z)}{V P_L(z)}
         = \frac{1}{V} \sum_{\rho : P_L(\rho) = 0} \frac{1}{z - \rho},
  \qquad
  |g_L(z)| \le \frac{\ell}{1 - |z|} \quad (|z| < 1).
\end{equation}
Every subsequence admits a further subsequence converging locally uniformly on the open unit disk to an analytic function $g$. Integrating from $0$ along the real interval yields
\begin{equation}\tag{5.4}\label{eq:8.4}
  \int_0^z g(u)\,du
  = \lim_{L\to\infty} \frac{\log P_L(z)}{V}
  = \beta\big(p(\beta,h) - Sh + e_0\big),
  \qquad 0 < z < 1.
\end{equation}
Because the right-hand side does not depend on the subsequence, analytic uniqueness identifies every subsequential limit and forces the full sequence to converge. For every $\beta > 0$, the pressure is therefore real analytic on $h > 0$ and satisfies
\begin{equation}\tag{5.5}\label{eq:8.5}
  S - m(\beta,h) = z g(z).
\end{equation}

One can evaluate the linear coefficient in $z$ before passing to the thermodynamic limit. With $\Omega$ the fully polarized vector, the orthonormal basis $|x\rangle = (2S)^{-1/2} S_x^- \Omega$ spans the one-magnon subspace $SV - M_L^3 = 1$. On this subspace, each bond $\{x,y\}$ contributes to $H_L - e_0 V$ the operator
\begin{equation}\tag{5.6}\label{eq:8.6}
  S J(y-x) (|x\rangle - |y\rangle)(\langle x| - \langle y|).
\end{equation}
Here the longitudinal product loses $S$ on either incident deviation, while the two ladder terms transfer the deviation between $x$ and $y$ with amplitude $-S J(y-x)$. The eigenvalues of $H_L - e_0 V$ on this subspace are therefore $\varepsilon_{S,J}(k)$ at the torus momenta. With the return probability $p_t(0)$ of \eqref{eq:7.5} we obtain
\begin{equation}\tag{5.7}\label{eq:8.7}
  g(0) = \lim_{L\to\infty} \frac{P_L'(0)}{V}
       = \lim_{L\to\infty} \frac{1}{V} \sum_{k \in (2\pi/L)\Lambda_L} e^{-\beta \varepsilon_{S,J}(k)}
       = p_\beta(0).
\end{equation}
Fourier inversion and the convergence of Riemann sums over the frequency torus justify the final equality.

\subsection{Differentiating the comparison}\label{subsec:diff-comparison}

Define
\begin{equation}\tag{5.8}\label{eq:8.8}
  n(z) = \sum_{j \ge 1} z^j p_{j\beta}(0),
  \qquad
  \mathcal{E}(z) = z g(z) - n(z),
  \qquad
  \mathcal{F}(z) = g(z) - n(z)/z.
\end{equation}
The quotient $n(z)/z$ continues analytically across $z = 0$, and on the real interval $n(z)$ agrees with $n_{S,J}^{\mathrm{sw}}(\beta,h)$. Equations \eqref{eq:8.3} and \eqref{eq:8.7} give
\begin{equation}\tag{5.9}\label{eq:8.9}
  \mathcal{F}(0) = 0,
  \qquad
  |\mathcal{F}(z)| \le \frac{\ell + 1}{1 - |z|} \quad (|z| < 1).
\end{equation}
Combining the real estimate of Section~\ref{sec:7} with \eqref{eq:8.5} yields, for all sufficiently large $\beta$,
\begin{equation}\tag{5.10}\label{eq:8.10}
  \sup_{0 \le z < 1} |\mathcal{F}(z)| \le C \epsilon_\beta,
  \qquad
  \epsilon_\beta = \beta^{-\alpha - 1 - \sigma}.
\end{equation}
Dividing by $z$ here uses the exact fugacity factor built into the real comparison.

We now bound the derivative of $\mathcal{F}$. On the interval $[0,1)$ this function is very small, and inside the disk, away from the boundary, it has moderate size. So near a given $z$ it is close to a polynomial whose degree is only logarithmic, and a polynomial of low degree that is small on an interval has a small derivative. Take $z \in [0,1)$ and set $r = (1-z)/4$. On the circle of radius $2r$ centered at $z$, the estimate \eqref{eq:8.9} is at most $C/r$. If $Q_N$ denotes the degree-$N$ Taylor polynomial of $\mathcal{F}$ centered at $z$, Cauchy's estimates and the geometric series yield
\begin{equation}\tag{5.11}\label{eq:8.11}
  \sup_{z \le u \le z+r} |\mathcal{F}(u) - Q_N(u)| \le C 2^{-N}/r,
  \qquad
  N = \left\lceil \log_2 \frac{2}{r \epsilon_\beta} \right\rceil.
\end{equation}
By \eqref{eq:8.10} and \eqref{eq:8.11}, the polynomial $Q_N$ has supremum norm at most $C\epsilon_\beta$ on $[z, z+r]$. Rescaling to $x = 2(u-z)/r - 1 \in [-1, 1]$ and expanding in the Chebyshev basis $T_j(\cos\theta) = \cos(j\theta)$ gives
\[
Q_N(u) = \sum_{j=0}^N a_j T_j(x),
\qquad
|a_j| \le 2C\epsilon_\beta,
\qquad
|T_j'(-1)| = j^2,
\]
where cosine orthogonality bounds each $|a_j|$ and differentiating $T_j(\cos\theta) = \cos(j\theta)$ evaluates $|T_j'(-1)|$. Evaluating the derivative at $x = -1$ and using $Q_N'(z) = \mathcal{F}'(z)$ yields
\begin{equation}\tag{5.12}\label{eq:8.12}
  |\mathcal{F}'(z)|
  \le C \epsilon_\beta r^{-1} \sum_{j=1}^N j^2
  \le \frac{C \epsilon_\beta}{1 - z}
      \left(1 + \log \frac{\beta}{1 - z}\right)^3.
\end{equation}
Only the real comparison \eqref{eq:8.10} and the coarse complex estimate \eqref{eq:8.9} enter this derivative bound.

On $0 \le z \le 1/2$, integrate \eqref{eq:8.12} from $0$ with $\mathcal{F}(0) = 0$; on $z \ge 1/2$, apply \eqref{eq:8.10} directly. Because $\mathcal{E} = z \mathcal{F}$, both regions combine to give
\begin{equation}\tag{5.13}\label{eq:8.13}
  \begin{aligned}
    |\mathcal{E}(z)| &\le C z^2 \epsilon_\beta (1 + \log\beta)^3, \\
    |\mathcal{E}'(z)| &\le \frac{C z \epsilon_\beta}{1 - z}
      \left(1 + \log \frac{\beta}{1 - z}\right)^3
      \qquad (0 \le z < 1).
  \end{aligned}
\end{equation}
As $z \uparrow 1$, transience sends the ideal density to $n(1)$, while the positive-field slope of the convex pressure converges to its right derivative at $0$. For every $0 < \sigma' < \sigma$,
\begin{equation}\tag{5.14}\label{eq:8.14}
  |S - m_{S,J}(\beta,h) - n_{S,J}^{\mathrm{sw}}(\beta,h)|
  \le C_{\sigma'} e^{-2\beta h} \beta^{-\alpha - 1 - \sigma'}
  \qquad (h \ge 0),
\end{equation}
where $m_{S,J}(\beta,0)$ stands for $m_{S,J}(\beta)$. Matching the common high-field intercept from Section~\ref{sec:7} and integrating from $h$ to $\infty$ yields
\begin{equation}\tag{5.15}\label{eq:8.15}
  \begin{aligned}
    f_{S,J}(\beta,h) - f_{S,J}^{\mathrm{sw}}(\beta,h)
    &= -\int_h^\infty \mathcal{E}(e^{-\beta u})\,du, \\
    |f_{S,J} - f_{S,J}^{\mathrm{sw}}|
    &\le C_{\sigma'} e^{-2\beta h} \beta^{-\alpha - 2 - \sigma'}.
  \end{aligned}
\end{equation}
The full-lattice assertion of Theorem~\ref{thm:1.1} is now proved. For the factor $z^2$ we need the exact one-magnon trace, because truncating the heat expansion can still leave a remainder linear in $z$.

\subsection{Longitudinal susceptibility}\label{subsec:longitudinal-susceptibility}

Differentiating inside the unit disk for $h > 0$ gives
\begin{equation}\tag{5.16}\label{eq:8.16}
  \chi_{S,J}(\beta,h)
  = \beta \sum_{j \ge 1} j z^j p_{j\beta}(0)
    + \beta z \mathcal{E}'(z).
\end{equation}
Put $c = \kappa_{S,J} = (4\pi)^{-\alpha}(\det D_{S,J})^{-1/2}$. By Section~\ref{sec:7}, the heat expansion holds uniformly in $j \ge 1$:
\begin{equation}\tag{5.17}\label{eq:8.17}
  p_{j\beta}(0)
  = c (j\beta)^{-\alpha}\left(1 + \frac{\gamma_{S,J}}{j\beta}\right)
    + O\big((j\beta)^{-\alpha - 2}\big).
\end{equation}
The $O((j\beta)^{-\alpha - 2})$ remainder in \eqref{eq:8.17} contributes at most
\[
C \beta^{-\alpha - 1} \sum_{j \ge 1} j^{-\alpha - 1} z^j
\le C z \beta^{-\alpha - 1}.
\]
Combining \eqref{eq:8.13} with \eqref{eq:8.16}--\eqref{eq:8.17} produces
\begin{equation}\tag{5.18}\label{eq:8.18}
  \chi_{S,J}(\beta,h)
  = c \beta^{1-\alpha}
    \left(\operatorname{Li}_{\alpha-1}(z)
          + \frac{\gamma_{S,J}}{\beta}\operatorname{Li}_{\alpha}(z)\right)
    + \mathcal{R}_\chi(\beta,z),
\end{equation}
where
\begin{equation}\tag{5.19}\label{eq:8.19}
  |\mathcal{R}_\chi(\beta,z)|
  \le C\left[
    z \beta^{-\alpha - 1}
    + \frac{z^2 \beta^{-\alpha - \sigma}}{1 - z}
      \left(1 + \log \frac{\beta}{1 - z}\right)^3
  \right].
\end{equation}
Divide by $z\beta^{-\alpha}$ to see that for every $0 < a < \sigma$,
\begin{equation}\tag{5.20}\label{eq:8.20}
  \sup_{0 < z \le 1 - \beta^{-a}}
  \frac{|\mathcal{R}_\chi(\beta,z)|}{z \beta^{-\alpha}}
  \le C_a\left[\beta^{-1} + \beta^{a - \sigma}(1 + \log\beta)^3\right]
  \longrightarrow 0.
\end{equation}

Theorem~\ref{thm:1.3} follows directly. On the range in \eqref{eq:8.20}, the leading polylogarithm diverges as $z \uparrow 1$ for $d \in \{3, 4\}$ and stays finite for $d \ge 5$; we draw no conclusion from \eqref{eq:8.20} about differentiating at $h = 0$ at fixed $\beta$. For the $d = 3$ specialization after \eqref{eq:1.19}, set $u = \beta h \in [\beta^{-a}, 1]$, where $1 - e^{-u} \ge u/2$ controls the denominator in \eqref{eq:8.19}. Comparing $x^{-1/2} e^{-ux}$ with its integral over $(0, \infty)$ yields
\[
\operatorname{Li}_{1/2}(e^{-u}) = \sqrt{\frac{\pi}{u}} + O(1),
\qquad
\operatorname{Li}_1(z) = -\log(1 - z),
\]
uniformly on that range in $d = 3$ and identically in $d = 4$. It remains to prove the statements after Theorem~\ref{thm:1.3} on smaller fields. Since $\operatorname{Li}_\alpha(z) \le \operatorname{Li}_{\alpha-1}(z)$ and $z \le \operatorname{Li}_{\alpha-1}(z)$, the second displayed term in \eqref{eq:8.18} and the first term in \eqref{eq:8.19} are smaller than the leading term by factors $O(\beta^{-1})$ and $O(\beta^{-2})$. For $d \ge 4$, the last term in \eqref{eq:8.19}, divided by the leading term, is at most
\[
C\beta^{-1-\sigma}(1-z)^{-1}\left(1 + \log\frac{\beta}{1-z}\right)^3.
\]
For $d = 3$ we have $\operatorname{Li}_{1/2}(z) \ge c z (1-z)^{-1/2}$, so here $(1-z)^{-1}$ can be replaced by $(1-z)^{-1/2}$. Both bounds tend to zero uniformly for $1 - z \ge \beta^{-b}$, if $b < 1 + \sigma$ for $d \ge 4$ and $b < 2 + 2\sigma$ for $d = 3$. Now let $\beta^{-b} \le u = \beta h \le 1$ with $b < 1 + \sigma$. Then $1 - z \ge u/2$, and the remainder \eqref{eq:8.19} is at most $C\beta^{-\alpha-\sigma+b}(1 + \log\beta)^3 = O(\beta^{1-\alpha})$. The second displayed term is $O(\beta^{-\alpha})$, because $\operatorname{Li}_\alpha(z) \le \zeta(\alpha)$. With $\operatorname{Li}_{1/2}(e^{-u}) = \sqrt{\pi/u} + O(1)$ and $-\log(1 - e^{-u}) = \log(1/u) + O(1)$, which hold for all $0 < u \le 1$, we obtain the formulas for $d = 3$ and $d = 4$.

\section{How the Spherical Law Is Proved}\label{sec:spherical-main}

Theorem~\ref{thm:1.4} is proved in Appendix~\ref{sec:spherical-law}. Here we describe the proof. It follows the strategy of \cite{Ope26d} for nearest neighbors in dimension three. We also point out where a general coupling needs a new argument.

\subsection{The length of the total spin}

At zero field the Gibbs state on the torus is invariant under rotations. Let $J_L$ be the random total-spin label in this state. If $J_L = j$ is given, then the component of $\mathbf{M}_L$ along any axis is uniformly distributed on $\{-j, -j+1, \dots, j\}$. For the spherical law \eqref{eq:1.20} it is therefore enough to prove that $J_L/V$ tends to $m = m_{S,J}(\beta)$ in probability.

One half of this is easy. By the definition of $m$ as a right derivative of the pressure, the probability that $J_L/V$ exceeds $m + \varepsilon$ is exponentially small in $V$ (see \eqref{eq:9.34}). It remains to show that $J_L/V$ is not too small on average, that is,
\[
\liminf_{L \to \infty} \frac{1}{V^2} \sum_{a = 1}^3 \langle (M_L^a)^2 \rangle \ge m^2.
\]
Two facts give this bound. First, consider a partition of the torus into boxes of a large fixed side. The squared magnetization per site, averaged over these boxes, exceeds that of the whole torus by at most a small amount (see \eqref{eq:9.18}). Hence the magnetization of large boxes does not cancel over still larger distances. Second, every ergodic equilibrium state has a magnetization of length $m$, which is part~(2) of Theorem~\ref{thm:1.4}. So in every translation-invariant equilibrium state, the mean square of the magnetization per site of a box is at least $m^2$.

\subsection{The length of the magnetization in ergodic states}

The length is at most $m$, because $m$ is the largest magnetization of an equilibrium state along a given axis. Suppose that some ergodic equilibrium state had a smaller length $m' < m$. We add to the Hamiltonian a small multiple of the squared mean magnetization in cubes of side $b_0$, along one axis, and we apply a small field along this axis, whose strength is $x$ in the same unit. (The proof also needs a similar term for the other two axes, in much larger cubes. It does not matter in the limit.) To first order in the perturbation, the change of the pressure is given by a function $s_{b_0}(x)$. It is the maximum, over the equilibrium states of the unperturbed model, of $x$ times the magnetization minus the mean of the squares. If we use the two states with lengths $m$ and $m'$, we find for $x > 0$ the lower bound
\[
\liminf_{b_0 \to \infty} s_{b_0}(x) \ge \max\{x m - m^2,\ x m' - (m')^2\}.
\]
For the opposite direction we write the squares with the help of random fields that act on single spins. For given values of these fields, the partition function, divided by that of the unperturbed model, has no zeros as a function of complex $x$ in the half-plane $\operatorname{Re} x > 0$, so the logarithm of its modulus is harmonic there. By a moment estimate for several copies of the model, one can choose the fields such that these functions, divided by the volume and the size of the perturbation, converge to a harmonic function that agrees with $s_{b_0}(x)$ for $x > 0$. For $x > 2S$ a direct estimate shows that $s_{b_0}(x)$ is at most $xm - m^2$. So the limit $b_0 \to \infty$ is $xm - m^2$ for $x > 2S$, and since harmonic functions are real analytic, it is $xm - m^2$ for all $x > 0$. But $xm' - (m')^2$ is larger than $xm - m^2$ for $0 < x < m + m'$. This contradiction proves \eqref{eq:1.21}.

\subsection{The collar}

To bring in the random fields, the squares must be rewritten as squares of suitable sums of spins, up to a constant and a small change of the bonds, after which all bonds are still ferromagnetic. This is possible if the quadratic form of the bonds near a cube controls the differences between all pairs of its sites. For nearest neighbors the bonds inside the cube suffice, because they connect it \cite[Section~7.1]{Ope26d}. For a general coupling of finite range they need not, even if $A$ generates $\mathbb{Z}^d$. Figure~\ref{fig:collar} shows an example, in which a corner of the cube has no bond to any other site of the cube. We therefore use all bonds inside a slightly larger cube. The collar between the two cubes has a fixed thickness, which depends only on $A$, and with it all sites of the inner cube are connected (Section~\ref{subsec:collar}).

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/fig4_collar.pdf}
\caption{Why a collar is needed. In $d = 3$ take $A = \{\pm(1,-1,0),\allowbreak \pm(1,-2,0),\allowbreak \pm(1,0,-1)\}$, which generates $\mathbb{Z}^3$. The picture shows the plane $x_3 = 0$ of a cube $C$ of side three with one corner at the origin. Each vector of $A$ has a positive and a negative coordinate, so no bond joins the origin to another site of $C$. In the collar $C^+$ the origin is connected to the rest of $C$, for example through the site $(1,-1,0)$.}
\label{fig:collar}
\end{figure}

\section{Scaled Partition Zeros and the Finite-Volume Field Law}\label{sec:zeros}

We prove Corollary~\ref{cor:1.5} at any fixed finite $\beta$ in the range of Theorem~\ref{thm:1.4}. Throughout this section, put $\mathbf{A}_L = \mathbf{M}_L/V$ and write $\langle\cdot\rangle_{L,\beta,h}$ for the periodic Gibbs expectation in a third-axis field $h$, with zero-field value $\langle\cdot\rangle_0$.

\subsection{Complex field}

Because the Hamiltonian commutes with $M_L^3$, the scaled partition ratio defines an entire function
\begin{equation}\tag{7.1}\label{eq:10.1}
\Phi_L(t)
= \frac{Z_L^{\mathrm{per}}(\beta, t/(\beta V))}{Z_L^{\mathrm{per}}(\beta, 0)}
= \langle e^{t A_L^3} \rangle_0,
\qquad
|\Phi_L(t)| \le e^{S|\operatorname{Re} t|}.
\end{equation}
On each disk $|t| \le T$, the exponential series is dominated termwise by that of $e^{ST}$. By \eqref{eq:9.35}, we obtain locally uniform convergence on $\mathbb{C}$ to
\begin{equation}\tag{7.2}\label{eq:10.2}
\Phi_L(t) \longrightarrow \Phi(t)
= \frac{1}{2}\int_{-1}^1 e^{mty}\,dy
= \frac{\sinh(mt)}{mt},
\qquad \Phi(0) = 1.
\end{equation}
Every zero of $\Phi$ is simple, and the zero set consists of
\[
  t = \pm \frac{i\pi j}{m} \qquad (j \ge 1).
\]

Fix an integer $K \ge 1$. Draw a circle around the origin of radius $R_K$ together with pairwise disjoint small circles centered at the $2K$ enclosed zeros, chosen so that distinct absolute indices occupy disjoint radial ranges, and relate the field variables by
\[
  R_K = \frac{(K + 1/2)\pi}{m}, \qquad
  z = e^{-t/V}, \qquad
  h = \frac{t}{\beta V}.
\]
On every one of these circumferences, $|\Phi|$ stays bounded away from zero. By Rouch\'e's theorem, for all sufficiently large even $L$, each small disk encloses exactly one zero of $\Phi_L$ counted with multiplicity, and the outer disk holds $2K$ zeros in total. All zeros lie on the imaginary axis by \eqref{eq:8.2}. Shrinking the small circles and returning to $h = t/(\beta V)$ gives the first $K$ pairs
\begin{equation}\tag{7.3}\label{eq:10.3}
h_{L,\pm j} = \pm \frac{i}{\beta V}
  \left(\frac{\pi j}{m} + o(1)\right),
\qquad 1 \le j \le K.
\end{equation}
This proves the statement on the zeros in part~(1) of Corollary~\ref{cor:1.5}.

\subsection{The inverse-volume window}

Let $\xi = \beta V h$ be real. Differentiating $\log\Phi_L(\xi)$ with respect to $\xi$ produces
\begin{equation}\tag{7.4}\label{eq:10.4}
\begin{aligned}
\frac{\langle M_L^3 \rangle_{L,\beta,h}}{V}
  &= \frac{\Phi_L'(\xi)}{\Phi_L(\xi)},\\
\frac{1}{\beta V}\,\partial_h \frac{\langle M_L^3 \rangle_{L,\beta,h}}{V}
  &= \frac{\Phi_L''(\xi)}{\Phi_L(\xi)}
     - \left(\frac{\Phi_L'(\xi)}{\Phi_L(\xi)}\right)^2.
\end{aligned}
\end{equation}
Since $\Phi$ is strictly positive on every compact real interval, Cauchy's integral formula applied to \eqref{eq:10.2} yields locally uniform convergence of all derivatives there. The two ratios in \eqref{eq:10.4} therefore converge locally uniformly in $\xi \in \mathbb{R}$ to
\begin{equation}\tag{7.5}\label{eq:10.5}
\frac{\Phi'(\xi)}{\Phi(\xi)} = m\coth(m\xi) - \frac{1}{\xi},
\qquad
(\log\Phi)''(\xi) = \frac{1}{\xi^2} - \frac{m^2}{\sinh^2(m\xi)}.
\end{equation}
Expanding around the origin gives
\[
  \Phi(\xi) = 1 + \frac{m^2\xi^2}{6} + O(\xi^4),
\]
so the removable singularities at $\xi = 0$ take the values $0$ and $m^2/3$.

Take a real unit vector $\mathbf{u} \in S^2$ and a real scalar $t$, and set $X = \xi A_L^3$ and $Y = t\,\mathbf{u}\cdot\mathbf{A}_L$. Even though the components of $\mathbf{A}_L$ do not commute, their commutators satisfy
\begin{equation}\tag{7.6}\label{eq:10.6}
[A_L^a, A_L^b] = \frac{i}{V}\sum_c \varepsilon_{abc} A_L^c,
\qquad
\|[X, Y]\| \le \frac{C_S |\xi t|}{V}.
\end{equation}
On $[0, 1]$, differentiating the interpolating product yields
\[
  \frac{d}{ds}\Bigl(e^{(1-s)(X+Y)} e^{sX} e^{sY}\Bigr)
  = e^{(1-s)(X+Y)} [e^{sX}, Y] e^{sY}.
\]
Integrating the commutator of the exponential controls the product error by
\begin{equation}\tag{7.7}\label{eq:10.7}
\|e^X e^Y - e^{X+Y}\|
\le \tfrac{1}{2} e^{\|X\| + \|Y\|} \|[X, Y]\|.
\end{equation}
Combined, \eqref{eq:10.6} and \eqref{eq:10.7} bound the noncommuting product to order $O(V^{-1})$.

By rotation invariance and $\Phi_L(\xi) \ge 1$, the tilted moment generating function satisfies
\begin{equation}\tag{7.8}\label{eq:10.8}
\left\langle e^{t\mathbf{u}\cdot\mathbf{A}_L} \right\rangle_{L,\beta,h}
= \frac{\langle e^X e^Y \rangle_0}{\Phi_L(\xi)}
= \frac{\Phi_L(|\xi e_3 + t\mathbf{u}|)}{\Phi_L(\xi)} + O(V^{-1}),
\end{equation}
uniformly on compact real parameter sets. Write $d\mu$ for the uniform probability measure on $S^2$. The limit of \eqref{eq:10.8} equals
\begin{equation}\tag{7.9}\label{eq:10.9}
\frac{\displaystyle\int_{S^2} e^{tm\mathbf{u}\cdot n} e^{\xi m n_3}\,d\mu(n)}
     {\displaystyle\int_{S^2} e^{\xi m n_3}\,d\mu(n)}.
\end{equation}
The spin direction thus acquires the von Mises--Fisher tilt at radius $m$. For any sequence $\xi_L \to \xi$, the directional spectral laws stay supported in $[-S, S]$, and every subsequential limit has transform \eqref{eq:10.9}, which determines all of its moments uniquely by bounded support. Compactness in $\xi$ and continuity of the limit give locally uniform convergence of every directional moment.

\subsection{Fields larger than the window and tending to zero}

Suppose now that $h_L \downarrow 0$ with $\xi_L = \beta V h_L \to +\infty$, so that $\xi_L = o(V)$. Because the total-spin Casimir commutes with $A_L^3$, the operators $A_L^3$ and $J_L$ share a joint spectral measure. For any $0 < \varepsilon < m$, the limit \eqref{eq:9.35} and compact support yield
\begin{equation}\tag{7.10}\label{eq:10.10}
\lim_{L\to\infty}\Pr_0\{A_L^3 > m - \varepsilon/2\} = \frac{\varepsilon}{4m},
\end{equation}
because the limiting uniform component law has no atom at the threshold. Restricting the tilt denominator to the event $\{A_L^3 > m - \varepsilon/2\}$ gives the lower-tail bound
\begin{equation}\tag{7.11}\label{eq:10.11}
\Pr_{h_L}\{A_L^3 \le m - \varepsilon\}
\le \frac{e^{-\xi_L \varepsilon/2}}{\Pr_0\{A_L^3 > m - \varepsilon/2\}}
\longrightarrow 0.
\end{equation}
On the upper side, \eqref{eq:9.34} together with $\Phi_L(\xi_L) \ge 1$ and $A_L^3 \le S$ yields
\begin{equation}\tag{7.12}\label{eq:10.12}
\Pr_{h_L}\{J_L/V > m + \varepsilon\}
\le C_\varepsilon e^{S\xi_L - c_\varepsilon V}
\longrightarrow 0.
\end{equation}
Since $A_L^3 \le J_L/V$ and both random variables are uniformly bounded, both converge in mean square to $m$.

By the Casimir identity, the transverse components vanish in mean square:
\begin{equation}\tag{7.13}\label{eq:10.13}
\left\langle (A_L^1)^2 + (A_L^2)^2 \right\rangle_{L,\beta,h_L}
= \mathbf{E}_{h_L}\!\left[\frac{J_L(J_L+1)}{V^2} - (A_L^3)^2\right]
\longrightarrow 0.
\end{equation}
The triangle inequality in the state seminorm $\|B'\|_\omega = \omega((B')^* B')^{1/2}$ then gives
\begin{equation}\tag{7.14}\label{eq:10.14}
\left\langle (\mathbf{u}\cdot\mathbf{A}_L - m u_3 I)^2 \right\rangle_{L,\beta,h_L}
\longrightarrow 0
\qquad (|\mathbf{u}| = 1).
\end{equation}
Every fixed power is Lipschitz on the spectral support $[-S, S]$. Cauchy--Schwarz in this single spectral measure shows that
\begin{equation}\tag{7.15}\label{eq:10.15}
\lim_{L\to\infty}\left\langle (\mathbf{u}\cdot\mathbf{A}_L)^k \right\rangle_{L,\beta,h_L}
= (m u_3)^k,
\qquad k = 0, 1, \dots.
\end{equation}
This proves the concentration statement of Corollary~\ref{cor:1.5}.

\section{Discussion}\label{sec:discussion}

We have shown that at low temperature the free energy and the magnetization of the Heisenberg ferromagnet agree with those of a free magnon gas, up to and including the first correction that comes from the lattice. This holds in every dimension $d \ge 3$, for every spin, and for every coupling as in \eqref{eq:1.1}. Two steps made the free energy accessible. We averaged over the field pins before we introduced a random walk, so the comparison with a free walk works uniformly in the field, and we could integrate the magnetization over the field. For the spherical law with a general coupling, a collar around each cube replaced the connectedness of nearest neighbors. The problems below begin where these arguments stop.

\needspace{4\baselineskip}
\par\medskip\noindent\textbf{Open Question 8.1 (Dyson's spin-wave interaction terms).}
\par\nopagebreak\noindent
In three dimensions, Theorems~\ref{thm:1.1} and~\ref{thm:1.3} stop at the first correction from the lattice, and their remainders are smaller than this correction only by a factor $T^{\sigma'}$ with $\sigma' < (800d)^{-1}$. In Dyson's formal expansion \cite{Dys56a,Dys56b} the next terms are again those of the free magnon gas. The scattering of two magnons enters after them, at order $T^4$ in the magnetization and at order $T^5$ in the free energy. In the limit $S \to \infty$ with $\beta S$ fixed, Benedikter \cite{Ben17} proved an upper bound on the free energy that contains the first effect of the interaction. Can one prove the terms of order $T^4$ and $T^5$ at fixed spin? We bound the encounters of different loops through a single return probability. For the interaction terms one would have to compute the correlations between several loops.

\needspace{4\baselineskip}
\par\medskip\noindent\textbf{Open Question 8.2 (Subleading thermal internal energy density).}
\par\nopagebreak\noindent
Corollary~\ref{cor:1.2} gives the first term of the internal energy, of order $T^{(d+2)/2}$. We obtain it from \eqref{eq:1.14} by convexity in $\beta$. This step loses half of the gap between consecutive orders and leaves a remainder $O(\beta^{-(d+3)/2 - \sigma/2})$, which is larger than the expected second term
\[
  \frac{d+2}{2}\kappa_{S,J}\gamma_{S,J}\zeta\bigl((d+4)/2\bigr)\beta^{-(d+4)/2}.
\]
A proof of this term, and of the corresponding expansion of the specific heat, will probably need either a loop representation for the energy of a bond or a quantitative bound on the regularity of the pressure in $\beta$ at zero field.

\needspace{4\baselineskip}
\par\medskip\noindent\textbf{Conjecture 8.3 (Susceptibility in arbitrarily weak fields).}
\par\nopagebreak\noindent
\emph{For every $d \ge 3$, every spin, and every coupling as in \eqref{eq:1.1},}
\[
\chi_{S,J}(\beta, h) = \kappa_{S,J}\,\beta^{1 - d/2} \operatorname{Li}_{\frac{d-2}{2}}(e^{-\beta h})\,\bigl(1 + o(1)\bigr) \qquad (\beta \to \infty), \quad \text{\emph{uniformly for all} } h > 0.
\]
After Theorem~\ref{thm:1.3} we have this for $1 - e^{-\beta h} \ge \beta^{-b}$, where $b < 2 + 2\sigma$ if $d = 3$ and $b < 1 + \sigma$ if $d \ge 4$. The restriction comes from our bound on the derivative, which brings a factor $(1 - z)^{-1}$ into the remainder. In still weaker fields, long spin waves should interact so weakly that only the constants change, and these changes should disappear as $\beta \to \infty$. As $h \downarrow 0$, the conjectured formula becomes
\[
\begin{aligned}
  d &= 3: &\quad &\kappa_{S,J}\sqrt{\pi}\,(\beta\sqrt{h})^{-1}, \\
  d &= 4: &\quad &\kappa_{S,J}\beta^{-1}\log\bigl(1/(\beta h)\bigr), \\
  d &\ge 5: &\quad &\kappa_{S,J}\zeta\bigl((d-2)/2\bigr)\beta^{1-d/2}.
\end{aligned}
\]
These are the leading low-temperature predictions for the small-field behavior. In three dimensions the cubic case agrees to this order with Hofmann \cite{Hof17}. A different question is the exact behavior of $\chi_{S,J}(\beta, h)$ as $h \downarrow 0$ at a fixed low temperature, where the constants need not be the ones above.

\needspace{4\baselineskip}
\par\medskip\noindent\textbf{Open Question 8.4 (Long-range ferromagnetic interactions with power-law decay).}
\par\nopagebreak\noindent
Every part of our argument uses that the range $r_A$ is finite, from the boundary strip $\partial_A\Lambda$ and the paths on sublattices to the collar $C^+$ of fixed thickness in Appendix~\ref{sec:spherical-law}. Couplings with power-law decay raise different issues, depending on the decay exponent. For $J(x)$ comparable to $|x|^{-\alpha}$ and $d < \alpha < d + 2$, the dispersion is comparable to $|k|^{\alpha - d}$ near zero. At $\alpha = d + 2$ it is comparable to $|k|^2 \log(1/|k|)$. For $\alpha > d + 2$, the spin-stiffness matrix stays finite, yet jumps of unbounded length cross every boundary strip and every collar of fixed width. For the leading term of the free energy in two dimensions, see \cite{Kli26b}.

\appendix

\section{Proof of the Field Identity}\label{sec:field-identity}

We prove Theorem~\ref{thm:2.1}. The notation is that of Section~\ref{sec:2.2}. We begin with a formula for the matrix $U$.

When $D$ is finite, list zero and the distinct pin times of $D$ as
\[
0 = t_0 < t_1 < \dots < t_{m-1} < \beta \qquad (m \ge 1),
\]
always keeping $t_0 = 0$ even if $D = \emptyset$. Write $P_r \subseteq H_{t_r}(a)$ for the pin subset at time $t_r$, and let $\Pi_r : H_{t_r} \to H_{t_{r+1}}$ be the random hole bijection across $(t_r, t_{r+1}]$, where $\Pi_{m-1}$ incorporates the seam completion to $H_0$. Let $Q_r$ be the diagonal projection on $H_{t_r}$ zeroing $P_r$, so $Q_0 = I$ if $D$ has no seam pins. Then
\begin{equation}\tag{A.1}\label{eq:2.9}
M_D := Q_0 \Pi_{m-1} Q_{m-1} \cdots Q_1 \Pi_0, \qquad U := \mathbb{E}_{Q_a}[M_D],
\end{equation}
with $M_D = Q_0 \Pi_0$ when $m = 1$. For an allowed pin set $D = D_0 \cup F_{\mathrm{det}}$, take $M_D$ to kill every hole trajectory visiting $D$ in $(0, \beta]$, which is the almost-sure limit of \eqref{eq:2.9} along nested dense finite boundary cuts $T_n$ containing $0$, and set $U := \mathbb{E}_{Q_a}[M_D]$.

\begin{proof}[Proof of Theorem~\ref{thm:2.1}]
Both sides vanish at $z = 0$. Once \eqref{eq:2.11} is proved for $0 < z < 1$, letting $z \uparrow 1$ yields the $z = 1$ case by bounded convergence: $q_z(a) \uparrow q_1(a)$ and the finite mixture weights satisfy $w_F \to \mathbf{1}_{F = \emptyset}$. That limit recovers \cite[Proposition~2.4, (2.7) and Proposition~2.8, (2.18)]{Ope26b} directly from the finite-graph argument. Assume now that $0 < z < 1$.

\emph{Step 1: Bernoulli-pin representation of up and down weights.} Split the unnormalized weight of admissible pairs $(\omega, \sigma)$ with $\sigma|_D = +1$ according to the sign $\sigma_i \in \{+1, -1\}$:
\begin{equation}\tag{A.2}\label{eq:2.12}
\begin{aligned}
W_{\mathrm{up}} &:= \mathbb{E}_b \sum_{\substack{\sigma : \sigma|_D = +1 \\ \sigma_i = +1}} z^{D_{\mathrm{down}}(\sigma)}, \qquad
W_{\mathrm{down}} := \mathbb{E}_b \sum_{\substack{\sigma : \sigma|_D = +1 \\ \sigma_i = -1}} z^{D_{\mathrm{down}}(\sigma)}, \\
d_{D, z}(i) &= \frac{W_{\mathrm{down}}}{W_{\mathrm{up}} + W_{\mathrm{down}}}.
\end{aligned}
\end{equation}
Consider any picture $\omega$ and admissible coloring $\sigma$. When $\sigma_i = +1$, we have $\mathcal{D}_-(\sigma) \subseteq V_\Lambda \setminus \{i\}$ and hence
\[
\mathbb{P}_F^{\mathrm{Bern}}\!\left(F \cap \mathcal{D}_-(\sigma) = \emptyset\right) = z^{D_{\mathrm{down}}(\sigma)}.
\]
Together with $\sigma|_D = +1$ and $\sigma_i = +1$, the event $F \cap \mathcal{D}_-(\sigma) = \emptyset$ holds if and only if $\sigma = +1$ on every cycle meeting $P = D \cup (F \times \{0\}) \cup \{(i, 0)\}$. Summing over $\sigma$ at fixed $(\omega, F)$ produces $2^{n_P(\omega)}$. By Fubini's theorem,
\begin{equation}\tag{A.3}\label{eq:2.13}
W_{\mathrm{up}} = \mathbb{E}_F^{\mathrm{Bern}}\,\mathbb{E}_b[2^{n_P}] = \mathbb{E}_F^{\mathrm{Bern}}[Z_P] = W.
\end{equation}

When $\sigma_i = -1$, the slot $i$ lies in $\mathcal{D}_-(\sigma)$, so $\mathcal{D}_-(\sigma) \setminus \{i\} \subseteq V_\Lambda \setminus \{i\}$ has size $D_{\mathrm{down}}(\sigma) - 1$ and
\[
z\,\mathbb{P}_F^{\mathrm{Bern}}\!\left(F \cap (\mathcal{D}_-(\sigma) \setminus \{i\}) = \emptyset\right) = z^{D_{\mathrm{down}}(\sigma)}.
\]
At fixed $(\omega, F)$, an admissible coloring with $\sigma|_E = +1$ and $\sigma_i = -1$ exists if and only if $i \in B_E(\omega)$, so that the cycle through $i$ misses $E$. In that case the cycle through $i$ is forced to $-1$, while the remaining $n_P(\omega) = n_E(\omega) - 1$ cycles missing $P$ take independent colors in $\{-1, +1\}$; there are $2^{n_P(\omega)}$ such colorings. Hence
\begin{equation}\tag{A.4}\label{eq:2.14}
W_{\mathrm{down}} = z\,\mathbb{E}_F^{\mathrm{Bern}}\,\mathbb{E}_b\!\left[2^{n_P}\,\mathbf{1}_{i \in B_E}\right] = z\,\mathbb{E}_F^{\mathrm{Bern}}\!\left[Z_P\,\mathbf{P}_P(i \in B_E)\right].
\end{equation}
Setting $r_z := W_{\mathrm{down}}/W_{\mathrm{up}}$ gives $d_{D, z}(i) = r_z/(1 + r_z)$.

\emph{Step 2: Exposure disintegration and $F$-independence of $Q_a$.} Take any deterministic subset $F \subseteq V_\Lambda \setminus \{i\}$ and apply \cite[Proposition~2.5, (2.10)--(2.11)]{Ope26b} to $P = D \cup (F \times \{0\}) \cup \{(i, 0)\}$. For a candidate label set $A_{\mathrm{exp}} \subseteq V_\Lambda \setminus \{i\}$, let $\mu_{A_{\mathrm{exp}}}$ be the base law of its trajectories and seam mappings, and let $\mathcal{F}_{A_{\mathrm{exp}}}^{D, i}$ be the event that these trajectories close into $A_{\mathrm{exp}}$ and avoid $D \cup \{(i, 0)\}$.

Since $F$ lies in post-seam time-zero slots, a trajectory closing into $A_{\mathrm{exp}}$ avoids $F \times \{0\}$ if and only if $F \cap A_{\mathrm{exp}} = \emptyset$. Given $a \in \mathcal{F}_{A_{\mathrm{exp}}}^{D, i}$, the unconditioned remaining-picture law $Q_a$ depends only on $a$ and not on $F$.

For any pin set $L$, write $G_L$ for the event under $Q_a$ that every remaining hole cycle meets $L$, and put $g_L(a) := Q_a(G_L)$. On $G_P$, every remaining hole cycle distinct from the cycle through $i$ avoids $i$ and must hit $E = P \setminus \{(i, 0)\}$. Thus the cycle through $i$ misses $E$ on $G_P$ if and only if $G_E$ fails:
\[
G_P \cap \{i \in B_E\} = G_P \setminus G_E, \qquad Q_a(G_P \cap \{i \in B_E\}) = g_P(a) - g_E(a).
\]
Because $G_E \subseteq G_P$, this holds even when $g_P(a) = 0$, where $0 \le g_E \le g_P = 0$. Equation~(2.10) of \cite{Ope26b} therefore gives, for every fixed $F$,
\begin{equation}\tag{A.5}\label{eq:2.15}
Z_P = \sum_{A_{\mathrm{exp}} \subseteq V_\Lambda \setminus \{i\}} \int_{\mathcal{F}_{A_{\mathrm{exp}}}^{D, i}} 2^{c(a)}\,\mathbf{1}_{F \cap A_{\mathrm{exp}} = \emptyset}\,g_P(a)\,\mu_{A_{\mathrm{exp}}}(da),
\end{equation}
\begin{equation}\tag{A.6}\label{eq:2.16}
Z_P\,\mathbf{P}_P(i \in B_E) = \sum_{A_{\mathrm{exp}} \subseteq V_\Lambda \setminus \{i\}} \int_{\mathcal{F}_{A_{\mathrm{exp}}}^{D, i}} 2^{c(a)}\,\mathbf{1}_{F \cap A_{\mathrm{exp}} = \emptyset}\,\big(g_P(a) - g_E(a)\big)\,\mu_{A_{\mathrm{exp}}}(da),
\end{equation}
where $c(a)$ is the number of exposed cycles on $A_{\mathrm{exp}}$.

\emph{Step 3: Determinant formula for $g_{D \cup J}(a)$.} Fix $a \in \mathcal{F}_{A_{\mathrm{exp}}}^{D, i}$ with hole set $H_0 = V_\Lambda \setminus A_{\mathrm{exp}}$, and take any subset $J \subseteq H_0$. Define the diagonal matrix $R_J$ on $H_0$ by $(R_J)_{xx} = 0$ for $x \in J$ and $(R_J)_{xx} = 1$ for $x \in H_0 \setminus J$. We claim that
\begin{equation}\tag{A.7}\label{eq:2.17}
g_{D \cup (J \times \{0\})}(a) = \det(I - R_J U).
\end{equation}

Assume first that $D$ is finite, with cuts $0 = t_0 < t_1 < \dots < t_{m-1} < \beta$ and $M_D$ as in \eqref{eq:2.9}, and inspect $R_J M_D$ on $H_0$ for any realization of $(\Pi_0, \dots, \Pi_{m-1})$. If some hole cycle $C$ avoids $D \cup (J \times \{0\})$, every $x \in C \cap H_0$ survives $Q_1, \dots, Q_{m-1}, Q_0, R_J$. Then $R_J M_D$ permutes $C \cap H_0$ cyclically and fixes its indicator vector, so $\det(I - R_J M_D) = 0$.

Suppose instead that every hole cycle meets $D \cup (J \times \{0\})$. Following any $x \in H_0$ across repeated periods under $R_J M_D$ hits a pin in $P_1 \cup \dots \cup P_{m-1} \cup P_0 \cup J$ on its first full cycle; if $x \in P_0$, its cycle returns to $x$ at the latest and is killed by $Q_0$ on arrival. Hence $R_J M_D$ is nilpotent, so $\det(I - R_J M_D) = 1$. Together these two cases yield the pointwise identity
\[
\det(I - R_J M_D) = \mathbf{1}_{G_{D \cup (J \times \{0\})}}.
\]

By multiplicativity of exterior powers, independence of $\Pi_0, \dots, \Pi_{m-1}$ under $Q_a$, and \cite[Lemma~2.6, (2.12)]{Ope26b} applied to each $\Pi_r$, every $0 \le k \le |H_0|$ satisfies
\begin{equation}\tag{A.8}\label{eq:2.18}
\mathbb{E}_{Q_a}\!\left[\bigwedge^k M_D\right] = \left(\bigwedge^k Q_0\right)\!\left(\bigwedge^k \mathbb{E}_{Q_a}\Pi_{m-1}\right)\cdots\left(\bigwedge^k Q_1\right)\!\left(\bigwedge^k \mathbb{E}_{Q_a}\Pi_0\right) = \bigwedge^k U.
\end{equation}
Expand the determinant as
\[
\det(I - R_J M_D) = \sum_{k=0}^{|H_0|} (-1)^k \operatorname{Tr}\!\left(\left(\bigwedge^k R_J\right)\!\left(\bigwedge^k M_D\right)\right),
\]
and take $\mathbb{E}_{Q_a}$ to obtain \eqref{eq:2.17} for every finite $D$. Note also that replacing $M_D$ by $M_D Q_0$, which zeros outgoing columns at $P_0$ as well, leaves \eqref{eq:2.17} and \eqref{eq:2.10} unchanged: since $Q_0 M_D = M_D$,
\[
\det(I - R_J M_D Q_0) = \det(I - Q_0 R_J M_D) = \det(I - R_J M_D),
\]
and every row of $U$ indexed by $P_0$ vanishes while $i \notin P_0$.

For an allowed pin set $D = D_0 \cup F_{\mathrm{det}}$, approximate $D_0$ by nested finite dense cuts
\[
D_n := F_{\mathrm{det}} \cup (\partial_A \Lambda \times \{1, \dots, \ell\} \times T_n)
\]
with $0 \in T_n$ as in \cite[Lemma~2.2]{Ope26b}. Because the exposed trajectories $a$ avoid $D_0$, all boundary slots stay in $H_t(a)$ at every time. Under $Q_a$, every hole visit to $\partial_A \Lambda$ has positive duration almost surely: Poisson marks avoid deterministic times, seam completions preserve sites, and forced transports cannot enter $\partial_A \Lambda$. Consequently,
\[
M_{D_n} \to M_D \qquad \text{and} \qquad \mathbf{1}_{G_{D_n \cup (J \times \{0\})}} \to \mathbf{1}_{G_{D \cup (J \times \{0\})}}
\]
almost surely under $Q_a$. Bounded convergence yields $U^{(n)} \to U$ entrywise and $g_{D_n \cup (J \times \{0\})}(a) \to g_{D \cup (J \times \{0\})}(a)$, and continuity of finite-dimensional determinants passes \eqref{eq:2.17} to $D$.

\emph{Step 4: Row-multilinearity over $F$ and Schur complement.} Fix $a \in \mathcal{F}_{A_{\mathrm{exp}}}^{D, i}$ and write $H_0 = \{i\} \sqcup B$. Under $\mathbb{P}_F^{\mathrm{Bern}}$, the event $\{F \cap A_{\mathrm{exp}} = \emptyset\}$ has probability $z^{|A_{\mathrm{exp}}|}$ and is independent of $F \cap B$. Conditioned on $F \cap A_{\mathrm{exp}} = \emptyset$, the indicators $\xi_b := \mathbf{1}_{b \notin F}$ for $b \in B$ are i.i.d.\ $\operatorname{Bernoulli}(z)$. Set
\[
J_P := (F \cap B) \cup \{i\}, \qquad J_E := F \cap B.
\]
In both $I - R_{J_P} U$ and $I - R_{J_E} U$, the variable $\xi_b$ appears affinely and only in row $b$, namely $e_b^T - \xi_b U_{b, \cdot}$. Row-multilinearity of the determinant and independence of $(\xi_b)_{b \in B}$ yield
\begin{equation}\tag{A.9}\label{eq:2.19}
\mathbb{E}_F^{\mathrm{Bern}}\!\left[g_P(a) \mid F \cap A_{\mathrm{exp}} = \emptyset\right] = \det(I - \operatorname{diag}(0, z I_B)\,U) = \det(I - z U_{BB}) =: C(a),
\end{equation}
\begin{equation}\tag{A.10}\label{eq:2.20}
\begin{aligned}
\mathbb{E}_F^{\mathrm{Bern}}\!\left[g_E(a) \mid F \cap A_{\mathrm{exp}} = \emptyset\right]
&= \det(I - \operatorname{diag}(1, z I_B)\,U) \\
&= \det\!\begin{pmatrix} 1 - U_{ii} & -U_{iB} \\ -z U_{Bi} & I - z U_{BB} \end{pmatrix}.
\end{aligned}
\end{equation}

The matrix $U$ is doubly substochastic, because its unkilled factor is doubly stochastic and killing projections only lower entries. Thus $U_{BB}$ has spectral radius at most $1$. Since $0 < z < 1$, the matrix $I - z U_{BB}$ is invertible with $C(a) > 0$ and $(I - z U_{BB})^{-1} = \sum_{m=0}^\infty z^m U_{BB}^m$. Taking the Schur complement of $I - z U_{BB}$ in \eqref{eq:2.20} gives
\begin{equation}\tag{A.11}\label{eq:2.21}
\mathbb{E}_F^{\mathrm{Bern}}\!\left[g_E(a) \mid F \cap A_{\mathrm{exp}} = \emptyset\right] = C(a)\!\left[1 - U_{ii} - z U_{iB}(I - z U_{BB})^{-1} U_{Bi}\right].
\end{equation}
Subtracting \eqref{eq:2.21} from \eqref{eq:2.19} and multiplying by $z$ produces
\begin{equation}\tag{A.12}\label{eq:2.22}
z\,\mathbb{E}_F^{\mathrm{Bern}}\!\left[g_P(a) - g_E(a) \mid F \cap A_{\mathrm{exp}} = \emptyset\right] = C(a)\!\left[z U_{ii} + z^2 U_{iB}(I - z U_{BB})^{-1} U_{Bi}\right] = C(a)\,q_z(a).
\end{equation}
Applying $\mathbb{E}_F^{\mathrm{Bern}}$ to \eqref{eq:2.15} and \eqref{eq:2.16} and invoking Fubini's theorem gives
\begin{equation}\tag{A.13}\label{eq:2.23}
W = \sum_{A_{\mathrm{exp}} \subseteq V_\Lambda \setminus \{i\}} \int_{\mathcal{F}_{A_{\mathrm{exp}}}^{D, i}} 2^{c(a)}\,z^{|A_{\mathrm{exp}}|}\,C(a)\,\mu_{A_{\mathrm{exp}}}(da),
\end{equation}
\begin{equation}\tag{A.14}\label{eq:2.24}
W_{\mathrm{down}} = \sum_{A_{\mathrm{exp}} \subseteq V_\Lambda \setminus \{i\}} \int_{\mathcal{F}_{A_{\mathrm{exp}}}^{D, i}} 2^{c(a)}\,z^{|A_{\mathrm{exp}}|}\,C(a)\,q_z(a)\,\mu_{A_{\mathrm{exp}}}(da).
\end{equation}

Finally, by \cite[(2.11)]{Ope26b} and \eqref{eq:2.7}--\eqref{eq:2.8}, the marginal density of $\nu$ on branch $A_{\mathrm{exp}}$ is
\begin{equation}\tag{A.15}\label{eq:2.25}
\begin{aligned}
&\sum_{F \subseteq V_\Lambda \setminus \{i\}} \frac{\mathbb{P}_F^{\mathrm{Bern}}(F)\,Z_P}{W} \cdot Z_P^{-1} \mathbf{1}_{\mathcal{F}_{A_{\mathrm{exp}}}^{D, i}} \mathbf{1}_{F \cap A_{\mathrm{exp}} = \emptyset}\,2^{c(a)}\,g_P(a)\,\mu_{A_{\mathrm{exp}}}(da) \\
&\qquad = \frac{1}{W}\,\mathbf{1}_{\mathcal{F}_{A_{\mathrm{exp}}}^{D, i}}\,2^{c(a)}\,z^{|A_{\mathrm{exp}}|}\,C(a)\,\mu_{A_{\mathrm{exp}}}(da),
\end{aligned}
\end{equation}
since the factors $Z_P$ cancel. Dividing \eqref{eq:2.24} by $W$ yields $r_z = W_{\mathrm{down}}/W = \int q_z(a)\,d\nu(a)$ and finishes the proof.
\end{proof}

As a consistency check, let $z$ decrease to zero at fixed $\Lambda$. Then $F = V_\Lambda \setminus \{i\}$ with probability $1 - O(z)$, no loop is exposed, and $d_{D, z}(i)/z$ tends to $U_{ii}$ for the empty exposure. For $D = D_0$ and $i$ receding from the boundary, this number tends, as $\Lambda$ grows, to $p_\beta(0)/\ell$, where $p_\beta(0)$ is the return probability \eqref{eq:7.5}. The sum over the $\ell$ slots of a site is the one-magnon trace \eqref{eq:8.7}.

\section{Finite-Range Geometry, Sparsity, and Local Propagation for \texorpdfstring{$d \ge 3$}{d >= 3}}
\label{sec:3}

Throughout Appendices~\ref{sec:3} through~\ref{sec:6}, the dimension $d \ge 3$, the spin $S \in \{\tfrac{1}{2}, 1, \tfrac{3}{2}, \dots\}$ with slot multiplicity $\ell = 2S$, and a finite-range symmetric ferromagnetic interaction $J : \mathbb{Z}^d \to [0, \infty)$ remain fixed. Assume $J(0) = 0$, $J(-v) = J(v)$, and $\langle A \rangle_{\mathbb{Z}} = \mathbb{Z}^d$, where $A = \{v \in \mathbb{Z}^d : J(v) > 0\}$. Set
\begin{equation}\tag{B.1}\label{eq:3.1}
r_A := \max_{v \in A} |v|_\infty, \qquad c_{\min} := \frac{1}{2} \min_{v \in A} J(v) > 0, \qquad w_{\mathrm{site}} := \sum_{v \in A} J(v) > 0.
\end{equation}
For a finite cube $\Lambda = \Lambda_N = \{-N, \dots, N\}^d \subset \mathbb{Z}^d$, the $A$-thickened inner boundary and unpinned interior are
\[
\partial_A \Lambda := \{x \in \Lambda : \exists v \in A,\ x + v \notin \Lambda\},
\qquad
\Lambda^\circ := \Lambda \setminus \partial_A \Lambda,
\]
and the all-time boundary pin set is
\[
D_0 := \partial_A \Lambda \times \{1, \dots, \ell\} \times (\mathbb{R}/\beta\mathbb{Z}).
\]
No site of $\Lambda^\circ$ shares an interaction bond with $\mathbb{Z}^d \setminus \Lambda$. Extending any boundary-killed vector by zero on $\partial_A \Lambda$ and outside $\Lambda$ introduces no spurious boundary edges. Generic positive constants $c, C$ may depend on $d, S, J$, and fixed geometric parameters, never on the cube $\Lambda$, the inverse temperature $\beta$, the fugacity $z \in [0, 1]$, or the deterministic pin set. We write $P_E$ for $\mathbf{P}_E$ and $\mathbb{E}_E$ for its expectation, and $B_r(x)$ for the closed ball of radius $r$ about $x$ in the supremum norm. A bar ball is such a ball in the bar coordinates introduced below.

\subsection{Coset sublattices, local Nash inequality, and cross-coset connectivity}
\label{sec:3.1}

At any time slice $t \in \mathbb{R}/\beta\mathbb{Z}$ and fixed exposure, extend the hole configuration by declaring all $\ell$ slots available at every site outside $\Lambda$. Let $H_t$ be the resulting infinite available-slot graph. Its edges join every pair of available slots over sites $x, y \in \mathbb{Z}^d$ with $y - x \in A$, with edge weight $c_e := \tfrac{1}{2} J(y - x)$. For a finitely supported real function $v$ on $H_t$, the full weighted Dirichlet form is
\begin{equation}\tag{B.2}\label{eq:3.2}
D_t(v) := \sum_{e = \{a, b\} \in E(H_t)} c_e \bigl(v(a) - v(b)\bigr)^2,
\end{equation}
where each unoriented edge is counted once. Because $c_e \ge c_{\min}$ on every edge of $H_t$, the continuous-time norm-loss identity
\[
\frac{d}{du} \|v(u)\|_2^2 = -2 D_{t(u)}(v(u))
\]
and the contraction properties of \cite[Section~3.1]{Ope26b} and \cite[Lemma~2.2]{Ope26c} hold without change for every finite-range symmetric $J$ in every dimension $d \ge 3$.

Since $\langle A \rangle_{\mathbb{Z}} = \mathbb{Z}^d$, choose $d$ linearly independent vectors $a_1, \dots, a_d \in A$ and form the nonsingular integer matrix $B = [a_1, \dots, a_d] \in M_d(\mathbb{Z})$. Set $c_{\mathrm{bas}} := \min_{1 \le j \le d} J(a_j) > 0$. The quotient $\mathcal{C} := \mathbb{Z}^d / B\mathbb{Z}^d$ has finite cardinality $|\mathcal{C}| = |\det B|$. Choose a representative $r_\gamma \in \mathbb{Z}^d$ for each coset $\gamma \in \mathcal{C}$, so every site $x \in \gamma$ writes uniquely as
\[
x = r_\gamma + B\bar{x}, \qquad \bar{x} \in \mathbb{Z}^d.
\]
Pick a bi-Lipschitz constant $\kappa_B \ge \max(\|B\|_\infty, \|B^{-1}\|_\infty, 1)$ that depends only on $B$ and the chosen representatives, such that same-coset distances satisfy
\[
\kappa_B^{-1}|x - y|_\infty \le |\bar{x} - \bar{y}|_\infty \le \kappa_B |x - y|_\infty,
\]
and for all $x, y \in \mathbb{Z}^d$,
\begin{equation}\tag{B.3}\label{eq:3.3}
\kappa_B^{-1} |x - y|_\infty - \kappa_B \le |\bar{x} - \bar{y}|_\infty \le \kappa_B |x - y|_\infty + \kappa_B.
\end{equation}

For each coset $\gamma \in \mathcal{C}$, let $H_t^\gamma$ be the subgraph of $H_t$ on slots over $\gamma$ retaining only the nearest-neighbor edges in bar coordinates, namely the steps $\pm a_1, \dots, \pm a_d$. Its unweighted Dirichlet form is
\[
D_t^\gamma(v) := \frac{1}{2} \sum_{\{a,b\} \in E(H_t^\gamma)} \bigl(v(a) - v(b)\bigr)^2.
\]
The vertex sets of $H_t^\gamma$ are pairwise disjoint across $\gamma \in \mathcal{C}$, and every retained edge has weight $c_e \ge c_{\mathrm{bas}}/2$. Summing over cosets gives
\begin{equation}\tag{B.4}\label{eq:3.4}
D_t(v) \ge c_{\mathrm{bas}} \sum_{\gamma \in \mathcal{C}} D_t^\gamma(v).
\end{equation}

In coset $\gamma$, a bar-coordinate site $w \in \mathbb{Z}^d$ is blocked at time $t$ if none of the $\ell$ slots over $r_\gamma + Bw$ is available. Write $O_t^\gamma \subset \mathbb{Z}^d$ for the finite set of blocked bar sites in coset $\gamma$. Join two sites of $O_t^\gamma$ when their supremum distance in bar coordinates is at most $8$, and denote by $C_t^\gamma(w)$ the resulting component of $w \in O_t^\gamma$, with radius
\[
\operatorname{rad}_w C_t^\gamma(w) := \max_{u \in C_t^\gamma(w)} |u - w|_\infty.
\]
Set
\begin{equation}\tag{B.5}\label{eq:3.5}
\begin{aligned}
\nu_0 &:= \frac{1}{100d}, \qquad K_{\mathrm{conn}} := 8(2d - 2) + 12, \\
M_*^{\mathrm{bar}} &:= \max\bigl\{8(2d),\ \rho_{\mathbb{Z}^d}(d, K_{\mathrm{conn}}) + 2\bigr\},
\end{aligned}
\end{equation}
where $\rho_{\mathbb{Z}^d}(d, K)$ is the uniform nearest-neighbor local-connectivity radius of \cite[Lemma~5.5]{Ope26a}. A slice $t$ is called regular for a bar anchor $u_0 \in \mathbb{Z}^d$ at radius $R_0 \ge M_*^{\mathrm{bar}} + K_{\mathrm{conn}} + 3$ if, for every coset $\gamma \in \mathcal{C}$:
\begin{enumerate}
\item every bar ball $B_{M_*^{\mathrm{bar}}}(w)$ with $w \in B_{11 R_0}(u_0)$ satisfies $\#(O_t^\gamma \cap B_{M_*^{\mathrm{bar}}}(w)) < 2d$;
\item every $w \in O_t^\gamma \setminus B_{10 R_0}(u_0)$ satisfies $\operatorname{rad}_w C_t^\gamma(w) \le (1 + |w - u_0|_\infty)^{\nu_0}$.
\end{enumerate}
Condition~(1) is called coset local regularity.

\begin{proposition}[Local Nash inequality for $d \ge 3$]
\label{prop:3.1}
Suppose $R_0 \ge M_*^{\mathrm{bar}} + K_{\mathrm{conn}} + 3$ and slice $t$ satisfies coset local regularity for $u_0$ at radius $R_0$. Every nonnegative function $v$ on $H_t$ supported on slots with bar coordinates in $B_{R_0}(u_0)$ satisfies
\begin{equation}\tag{B.6}\label{eq:3.6}
\|v\|_2^{2 + 4/d} \le C D_t(v) \|v\|_1^{4/d}.
\end{equation}
\end{proposition}

\begin{proof}
For each coset $\gamma \in \mathcal{C}$, let $v_\gamma$ be the restriction of $v$ to $H_t^\gamma$. Fill every blocked site outside $B_{10 R_0}(u_0)$ with holes. Condition~(2) of regularity then holds vacuously while condition~(1) persists, so $t$ becomes fully regular for $u_0$ in coset $\gamma$. Because $v_\gamma$ is supported in $B_{R_0}(u_0)$ and $R_0 \ge M_*^{\mathrm{bar}} + 3$, both $v_\gamma$ and $D_t^\gamma(v_\gamma)$ remain unchanged. Applying \cite[Proposition~5.6]{Ope26a} on $H_t^\gamma$ yields
\[
\|v_\gamma\|_2^{2 + 4/d} \le C' D_t^\gamma(v_\gamma) \|v_\gamma\|_1^{4/d}.
\]
By H\"older's inequality over the finite sum $\gamma \in \mathcal{C}$, the bound $\|v_\gamma\|_1 \le \|v\|_1$, and~\eqref{eq:3.4},
\begin{align*}
\|v\|_2^{2 + 4/d}
&= \left(\sum_{\gamma \in \mathcal{C}} \|v_\gamma\|_2^2\right)^{1 + 2/d}
\le |\mathcal{C}|^{2/d} \sum_{\gamma \in \mathcal{C}} \|v_\gamma\|_2^{2 + 4/d} \\
&\le C' |\mathcal{C}|^{2/d} \|v\|_1^{4/d} \sum_{\gamma \in \mathcal{C}} D_t^\gamma(v_\gamma)
\le \frac{C' |\mathcal{C}|^{2/d}}{c_{\mathrm{bas}}} D_t(v) \|v\|_1^{4/d}. \qedhere
\end{align*}
\end{proof}

\begin{lemma}[Routed unit flows with sharp near-radius decay in all \texorpdfstring{$d \ge 3$}{d >= 3}]
\label{lem:3.2}
There is a threshold $R_{\mathrm{flow}} \ge M_*^{\mathrm{bar}} + K_{\mathrm{conn}} + 3$ such that if $R_0 \ge R_{\mathrm{flow}}$ and slice $t$ is regular for $u_0$ at radius $R_0$, then for every coset $\gamma \in \mathcal{C}$ and every available slot $a$ over a site $y \in \gamma$ with $\bar{y} \in B_{R_0}(u_0)$, there is a unit flow $F_a$ on $H_t^\gamma$ satisfying $\operatorname{div} F_a = 1_{\{a\}}$ and
\begin{equation}\tag{B.7}\label{eq:3.7}
\begin{aligned}
|F_a(e)| &\le C (1 + h)^{-k} \qquad \text{for all } e \in E(H_t^\gamma), \\
|F_a(e)| &\le C (1 + h)^{1 - d} \qquad \text{whenever } h \le R_0,
\end{aligned}
\end{equation}
where $h = \operatorname{dist}_{\mathrm{bar}}(e, \bar{y})$ and $k := d - 1 - d\nu_0 = d - 1 - \tfrac{1}{100}$. Flows from distinct cosets use disjoint edge sets.
\end{lemma}

\begin{proof}
On each coset graph $H_t^\gamma$, the global flow $F_a$ with decay exponent
\[
k = d - 1 - d\nu_0 = d - 1 - \frac{1}{100}
\]
comes directly from \cite[Proposition~6.2]{Ope26a} via the filled-hull routing construction of \cite[Lemma~6.1 and Equations~(6.2)--(6.8)]{Ope26a}. That construction applies to any finite blocked set in $\mathbb{Z}^d$ with between $1$ and $\ell$ available slots at each surviving site.

To verify the sharper decay $(1 + h)^{1 - d}$ for $h \le R_0$, follow \cite[Lemma~3.6]{Ope26b}. Any blocked component $C$ of $O_t^\gamma$ meeting $B_{10 R_0}(u_0)$ has strictly fewer than $2d$ vertices. Otherwise a connected exploration of $2d$ vertices would lie inside a ball of radius $8(2d - 1) \le M_*^{\mathrm{bar}}$ around a point of $B_{10 R_0}(u_0)$, which contradicts condition~(1) of regularity.

Such a component has bar diameter at most $8(2d - 2)$, and its radius-four thickening has diameter at most $8(2d - 2) + 8$. The unit enlargement $\mathrm{Box}_C^+$ of its coordinate bounding box satisfies
\[
\operatorname{diam}_\infty(\mathrm{Box}_C^+) \le 8(2d - 2) + 10.
\]
Consider next a component $C$ disjoint from $B_{10 R_0}(u_0)$, and set $b_C := \min_{w \in C} |w - u_0|_\infty > 10 R_0$. Condition~(2) of regularity at a minimizer gives
\[
\operatorname{diam}_\infty(\mathrm{Box}_C^+) \le 2(1 + b_C)^{\nu_0} + 10 \le \frac{b_C}{10}
\]
once $R_0 \ge R_{\mathrm{flow}}$. Every point of $\mathrm{Box}_C^+$ then lies at bar distance at least $\frac{9}{10} b_C > 9 R_0$ from $u_0$, so
\[
\mathrm{Box}_C^+ \cap B_{9 R_0}(u_0) = \emptyset.
\]

Take any edge $e \in E(H_t^\gamma)$ with $h = \operatorname{dist}_{\mathrm{bar}}(e, \bar{y}) \le R_0$. Since $\bar{y} \in B_{R_0}(u_0)$, both endpoints of $e$ lie in $B_{2 R_0 + 1}(u_0)$. By the route-containment property in \cite[Lemma~6.1 and~(6.2)--(6.3)]{Ope26a}, an original lattice edge $e'$ whose lifted simple route uses $e$ either equals $e$ or has an endpoint in an inclusion-maximal hull whose $\mathrm{Box}_C^+$ contains an endpoint of $e$. No remote hull meets $B_{2 R_0 + 1}(u_0)$, so any such hull obeys
\[
\operatorname{diam}_\infty(\mathrm{Box}_C^+) \le 8(2d - 2) + 10.
\]
Every contributing original edge $e'$ lies within a fixed bounded bar distance of $e$. Only boundedly many original edges can contribute to $e$, each carries at most $C(1 + h)^{1 - d}$ of the base lattice flow \cite[(6.7)]{Ope26a}, and each simple route uses $e$ at most once. Adding the bounded-support source connector yields
\[
|F_a(e)| \le C (1 + h)^{1 - d},
\]
which completes the proof of~\eqref{eq:3.7}.
\end{proof}

In Appendix~\ref{sec:6}, localized obstacle sources from a single strand spread across all cosets, whereas the signed cancellation of Lemma~\ref{lem:4.2} holds only for the total mass summed over all cosets. Short surviving paths across cosets in the full Cayley graph $G_A = (\mathbb{Z}^d, E_A)$ are needed to connect them.

\begin{lemma}[Uniform cross-coset short paths]
\label{lem:3.3}
For every integer $b_0 \ge 1$, there exists an integer $\rho_{\mathrm{full}} = \rho_{\mathrm{full}}(A, b_0) \ge b_0 + 1$ such that if $F \subset \mathbb{Z}^d$ and $u, v \in \mathbb{Z}^d \setminus F$ satisfy $|u - v|_\infty \le b_0$ and $\#(F \cap B_{\rho_{\mathrm{full}}}(u)) < 2d$, then there is a path in $G_A \setminus F$ from $u$ to $v$ staying inside $B_{\rho_{\mathrm{full}}}(u)$ and of length at most $(2\rho_{\mathrm{full}} + 1)^d$. Fix
\begin{equation}\tag{B.8}\label{eq:3.8}
M_{\mathrm{phys}} := \max\bigl\{\lceil \kappa_B (M_*^{\mathrm{bar}} + 2) + \kappa_B \rceil,\ \rho_{\mathrm{full}}(A, 1 + 2r_A) + 2,\ r_A + 2\bigr\}.
\end{equation}
If $O_t^{\mathrm{phys}} \subset \mathbb{Z}^d$ denotes the set of all physically blocked sites at time $t$ and $\#(O_t^{\mathrm{phys}} \cap B_{M_{\mathrm{phys}}}(w)) < 2d$ for every $w \in B_{3 R_0}(x)$ with $R_0 \ge M_{\mathrm{phys}} + 2r_A + 4$, then:
\begin{enumerate}
\item every site $w \in B_{2 R_0 + 1}(x)$ has an unblocked chosen neighbor $\phi(w) \in \{w \pm a_1, \dots, w \pm a_d\}$;
\item any two available slots over sites $u, v \in B_{2 R_0}(x)$ at physical distance $b = |u - v|_\infty$ are joined in $H_t$ by a simple slot path inside $B_{3 R_0}(x)$ of length and maximal physical displacement from $u$ at most $C(1 + b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Start with any finite set $F \subset \mathbb{Z}^d$ obeying $|F| < 2d$. For every coset $\gamma \in \mathcal{C}$, one has $|F \cap \gamma| < 2d$. Because $d \ge 3$, the infinite-lattice argument of \cite[Lemma~5.5]{Ope26a} shows that $\gamma \setminus F$ is connected in its bar nearest-neighbor graph. Let $\bar{G}_A$ be the finite quotient Cayley graph on $\mathcal{C}$ induced by $A$; since $\langle A \rangle_{\mathbb{Z}} = \mathbb{Z}^d$, the graph $\bar{G}_A$ is connected. For each generator $v \in A$ linking distinct cosets $\gamma$ and $\gamma'$, the translates
\[
\bigl\{\{w, w + v\} : w \in \gamma\bigr\}
\]
form infinitely many vertex-disjoint edges of $G_A$ between $\gamma$ and $\gamma'$. At least one of these edges avoids the finite set $F$, so $G_A \setminus F$ is connected.

Argue by contradiction to obtain the uniform confinement radius $\rho_{\mathrm{full}}(A, b_0)$. If no such radius exists, translate each starting point $u_n$ to $0$ to obtain sets $F_n \subset \mathbb{Z}^d$ and vertices $v_n$ satisfying
\[
|F_n| < 2d, \qquad v_n \in B_{b_0}(0) \setminus F_n,
\]
with no path from $0$ to $v_n$ in $G_A \setminus F_n$ inside $B_n(0)$. Pass to a subsequence along which $v_n = v$ is constant and $1_{F_n} \to 1_{F_\infty}$ pointwise on $\mathbb{Z}^d$, so the limit set $F_\infty$ satisfies
\[
|F_\infty| < 2d, \qquad 0 \notin F_\infty, \qquad v \notin F_\infty.
\]
By the previous paragraph, a finite path in $G_A \setminus F_\infty$ joins $0$ to $v$. For all sufficiently large $n$, this path lies in $B_n(0)$ and avoids $F_n$, a contradiction. Applying the global conclusion to $F' = F \cap B_{\rho_{\mathrm{full}}}(u)$ and erasing loops gives the local confinement statement, with length at most $|B_{\rho_{\mathrm{full}}}(u)| = (2\rho_{\mathrm{full}} + 1)^d$.

Under the physical local regularity assumption on $B_{3 R_0}(x)$, every site $w \in B_{2 R_0 + 1}(x)$ has $2d$ distinct chosen neighbors satisfying
\[
\{w \pm a_1, \dots, w \pm a_d\} \subset B_{r_A}(w) \subset B_{M_{\mathrm{phys}}}(w).
\]
At least one neighbor $\phi(w)$ is unblocked, which proves~(1). Any two distinct available slots over the same unblocked site $w$ are joined by a two-edge slot path via any available slot at $\phi(w)$.

For~(2), take two available slots over sites $u, v \in B_{2 R_0}(x)$ with $|u - v|_\infty = b$. Choose a standard $\mathbb{Z}^d$ coordinate path $u = w_0, w_1, \dots, w_m = v$ inside $B_{2 R_0}(x)$ with $m \le db$ and $|w_k - w_{k-1}|_1 = 1$. Set $\tilde{w}_k = w_k$ when $w_k$ is unblocked and $\tilde{w}_k = \phi(w_k)$ otherwise, so that
\[
|\tilde{w}_k - \tilde{w}_{k-1}|_\infty \le 1 + 2 r_A
\qquad \text{for every } 1 \le k \le m.
\]
Since $M_{\mathrm{phys}} \ge \rho_{\mathrm{full}}(A, 1 + 2 r_A) + 2$, the confinement bound joins $\tilde{w}_{k-1}$ to $\tilde{w}_k$ by a surviving path in $G_A$ inside $B_{\rho_{\mathrm{full}}}(\tilde{w}_{k-1})$ of bounded length. Lift each step to available slots, concatenate with two-edge slot switches where needed, and erase loops. Because $R_0 \ge M_{\mathrm{phys}} + 2r_A + 4$, the resulting simple slot path stays inside $B_{3 R_0}(x)$ and has length and maximal physical displacement from $u$ at most $C(1 + b)$.
\end{proof}

\subsection{Two sparsity scales}
\label{sec:3.2}

Two uniform obstacle-sparsity bounds are needed in all dimensions $d \ge 3$. First comes the coarse bound $\beta^{-9|T|/10}$ on sparse sets, which adapts \cite[Theorem~4.8]{Ope26b}. Second comes the sharp diffusive snapshot bound $C\lambda^{|T|}$, with $\lambda := \beta^{-d/2}$, for up to $2d$ arbitrary distinct slots, which adapts \cite[Proposition~4.2]{Ope26c}.

Set the coarse sparsity parameters
\begin{equation}\tag{B.9}\label{eq:3.9}
\alpha := \frac{1}{100}, \qquad M_{\mathrm{sp}} := \max\bigl\{2d,\ \ell |\mathcal{C}|\bigr\}, \qquad p := \beta^{-9/10}.
\end{equation}
A finite collection $T$ of slot points at one time is called sparse if, with multiplicities counted across cosets and slots,
\[
\#\{j \in T : \bar{x}_j \in B_h(w)\} \le M_{\mathrm{sp}}(1 + h)^\alpha
\qquad \text{for every } w \in \mathbb{Z}^d \text{ and } h \ge 0.
\]

\begin{proposition}[Coarse uniform sparse-pin estimate in all \texorpdfstring{$d \ge 3$}{d >= 3}]
\label{prop:3.4}
There exists $\beta_1 < \infty$, independent of the finite cube $\Lambda$ and the pin set, such that for every $\beta \ge \beta_1$, every allowed pin set $E = D_0 \cup F$ with $F$ an arbitrary deterministic finite set of slot-time pins, and every nonempty sparse set $T$ of slot points at one deterministic time disjoint from $E$,
\begin{equation}\tag{B.10}\label{eq:3.10}
P_E(T \subseteq B_E) \le p^{|T|} = \beta^{-9|T|/10}.
\end{equation}
As a consequence, for every allowed pin set $P$, every deterministic time $t$, every bar anchor $u_0 \in \mathbb{Z}^d$, and every radius $A_0 \ge R_{\mathrm{flow}}$,
\begin{equation}\tag{B.11}\label{eq:3.11}
P_P\bigl(t \text{ is not regular for } u_0 \text{ at radius } A_0\bigr) \le \Delta(A_0) := C A_0^d p^{2d} + C e^{-c A_0^\xi},
\end{equation}
for fixed constants $c, C, \xi > 0$, where failure of the distant-component condition~(2) alone has probability at most $C e^{-c A_0^\xi}$.
\end{proposition}

\begin{proof}
Follow the downward grid induction of \cite[Section~4]{Ope26b} on a finite circular time grid $\mathcal{G}_{\mathrm{grid}} \subset \mathbb{R}/\beta\mathbb{Z}$ containing zero, the tested time, and all extra pin times, refined until every gap has length at most $p^{4d}$. Write $I(P)$ for the induction hypothesis that
\[
P_P(T' \subseteq B_P) \le p^{|T'|}
\]
for every nonempty sparse grid test $T'$ disjoint from $P$. The four steps below check each ingredient in dimension $d \ge 3$.

\emph{Step~1: Grid-to-time blocking without bipartite parity.} Pick a coset $\gamma$ and a deterministic time $t$, with preceding grid time $q$ so that $|(q, t]| \le p^{4d}$. Because the seam preserves slot counts, any site blocked at $t$ was either blocked at $q$ or touched by an incident inter-site mark in $(q, t]$. A set $A_1$ with $|A_1| = 2d$ is sparse since $M_{\mathrm{sp}} \ge 2d$. Under $I(P)$ and the factorial mark bound \cite[Lemma~2.3]{Ope26b},
\[
P_P(A_1 \subseteq O_t^\gamma) \le p^{2d} + C p^{4d} \le C p^{2d}.
\]
Now consider any nonempty sparse set $A_1$ of size $n$. Either at least $\lceil n/2 \rceil$ sites were blocked at $q$, an event of probability at most
\[
\binom{n}{\lceil n/2 \rceil} p^{\lceil n/2 \rceil} \le 2^n p^{\lceil n/2 \rceil},
\]
or at least $\lceil n/2 \rceil$ sites carry an incident mark in $(q, t]$. Since each inter-site mark meets at most two sites, the union of the stars of $A_1$ contains at least $j = \lceil n/4 \rceil$ distinct marks. Let $N$ count marks in that union. Factorial domination \cite[Lemma~2.3]{Ope26b}, together with $n/j \le 4$ and $j! \ge (j/e)^j$, gives
\[
P_P(N \ge j) \le \mathbb{E}_P\binom{N}{j} \le \frac{(C n p^{4d})^j}{j!} \le (C' p^{4d})^j.
\]
Because $4d \lceil n/4 \rceil \ge dn \ge n/2$, the two alternatives together give
\[
P_P(A_1 \subseteq O_t^\gamma) \le (C_0 \sqrt{p})^n
\]
without any parity assumption on $G_A$, exactly as in \cite[Lemma~4.1]{Ope26b}.

\emph{Step~2: Component tails and slice irregularity.} Apply the separated binary-tree witness argument of \cite[Lemma~5.2]{Ope26a} and \cite[Lemma~4.2]{Ope26b} on each coset $\mathbb{Z}^d$. The separated leaf set of every admissible tree obeys the sparsity growth bound $M_{\mathrm{sp}}(1 + h)^\alpha$ with $\alpha = 1/100$, as verified explicitly in Section~\ref{subsec:sparse-pins} (that verification only counts leaves and uses nothing from this section; within one coset and in bar coordinates it gives at most $(1+h)^{1/100}$ leaves in each ball of radius $h$, so every $M_{\mathrm{sp}} \ge 1$ is enough). Admissible depth-$j$ witnesses obey the recursive count $A_j \le (C_d h_j)^d A_{j-1}^2$, so $A_j \le C_b^{2^j}$ and
\[
P_P\bigl(w \in O_t^\gamma,\ \operatorname{rad}_w C_t^\gamma(w) \ge h\bigr)
\le C e^{-c h^{\gamma_0}}
\]
uniformly in $p \le p_0$. Here $h_j$ is the scale and $A_j$ the number of candidate trees at depth $j$, and $\gamma_0, p_0 > 0$ are constants. Summing over $O(A_0^d)$ bar centers in $B_{11 A_0}(u_0)$ and over $|w - u_0|_\infty > 10 A_0$ across the $|\mathcal{C}|$ cosets proves~\eqref{eq:3.11} under $I(P)$ with $\xi = \nu_0 \gamma_0 > 0$.

\emph{Step~3: Localization, diffusion, and sparse-source energy.} Set $A_0 := \lceil a \beta \rceil$. Choose $a$ large enough in the factorial localization proof of \cite[Lemma~4.4]{Ope26b} so that localizing each starting mass around its own bar coordinate $u_0$ and killing on exit from $B_{A_0}(u_0)$ loses expected mass at most $C e^{-c\beta}$ in one traversal; reducing $c$ absorbs the $O(A_0^d)$ starting-site sum. Then
\begin{equation}\tag{B.12}\label{eq:3.12}
\Delta(A_0) \le C \beta^d \beta^{-18d/10} + C e^{-c \beta^\xi} = O(\beta^{-4d/5}).
\end{equation}
Consider the event that at least $99/100$ of a period is regular for $u_0$ at radius $A_0$. Its complement has probability at most $100 \Delta(A_0)$. On this event, Proposition~\ref{prop:3.1} supplies at every regular time the Nash dissipation inequality
\[
\frac{d}{du} \|v(u)\|_2^2 \le -c \|v(u)\|_2^{2 + 4/d}.
\]
Integrating gives $\|v_{\mathrm{out}}\|_2 \le C \beta^{-d/4}$ after elapsed time at least $\beta/16$, and splitting at the midpoint produces the localized full-period entry bound $C \beta^{-d/2}$ \cite{Nas58}.

For the sparse-source pairing \cite[Proposition~3.5]{Ope26b}, the global flow exponent $k = d - 1 - 1/100$ from Lemma~\ref{lem:3.2} satisfies $d/2 < k < d$ and gives the two-flow overlap exponent
\begin{equation}\tag{B.13}\label{eq:3.13}
q_{\mathrm{ov}} := 2k - d = d - 2 - \frac{1}{50} \ge \frac{49}{50} > \frac{1}{100} = \alpha.
\end{equation}
Take any retained subset $I$ of regular anchors from the $m = |T|$ tested points, with nonnegative masses $\mu_i$, each of total mass at most one and supported in bar radius $A_0$, and any finitely supported test $Y$. The $O(A_0^\alpha)$ close-anchor count and the convergent dyadic-shell sum $\sum_{j \ge 0} (2^j A_0)^{\alpha - q_{\mathrm{ov}}}$ together imply
\[
\Bigl|\Bigl\langle \sum_{i \in I} \mu_i,\, Y \Bigr\rangle\Bigr|^2
\le C m A_0^\alpha D_t(Y).
\]

\emph{Step~4: Closing the induction.} Write $P = E \cup T$, and let $r(E, T)$ denote the probability, averaged under $P_P$ and a uniform start in $T$, of a positive return to $T$ before hitting $E$. Substituting the localization, diffusion, and sparse-source bounds into the hitting-energy identity \cite[Propositions~2.4 and~2.8, Lemmas~4.6--4.7, and~(4.18)]{Ope26b} gives
\begin{equation}\tag{B.14}\label{eq:3.14}
\begin{aligned}
r(E, T) &\le C \bigl(e^{-c\beta} + \Delta(A_0) + A_0^\alpha \beta^{-d/2} + A_0^\alpha \beta^{-1}\bigr) \\
&= O(\beta^{-99/100}) = o(\beta^{-9/10}) = o(p).
\end{aligned}
\end{equation}
Both $4d/5 \ge 12/5 > 9/10$ and $d/2 - \alpha \ge 3/2 - 1/100 > 9/10$ hold for every $d \ge 3$, which justifies the last line above. For $\beta \ge \beta_1$, one obtains $2 r(E, T) \le p$. The finite-graph simultaneous pin bound
\[
P_E(T \subseteq B_E) \le \bigl(2 r(E, T)\bigr)^{|T|}
\]
of \cite[Proposition~2.4]{Ope26b} closes the downward induction. Refining the grid to include all extra pin times removes $I(P)$ from~\eqref{eq:3.11}.
\end{proof}

Recall that $\lambda = \beta^{-d/2}$. The next proposition upgrades~\eqref{eq:3.10} to the diffusive snapshot bound for up to $2d$ arbitrary distinct slots at one time.

\begin{proposition}[Uniform diffusive snapshot sparsity]
\label{prop:3.5}
For all sufficiently large $\beta$, every allowed pin set $D$, and every set $T$ of distinct slot points at one deterministic time with $1 \le |T| \le 2d$, where distinct slots at the same site and across distinct cosets are allowed,
\begin{equation}\tag{B.15}\label{eq:3.15}
P_D(T \subset B_D) \le C \lambda^{|T|}.
\end{equation}
\end{proposition}

\begin{proof}
When $T$ meets $D$, the probability is zero. Otherwise set $m = |T| \le 2d$ and $P' = D \cup T$. By the finite-graph simultaneous pin and fresh-walk identities of \cite[Propositions~2.4 and~2.8]{Ope26b}, \cite[Proposition~3.1 and Lemma~4.4]{Ope26a}, and \cite[(2.3)]{Ope26c},
\[
P_D(T \subset B_D) \le (2 r_T)^m,
\]
where $r_T$ is the mean probability, under $P_{P'}$ and a uniform start in $T$, of a return to $T$ before $D$. It suffices to prove $r_T \le C\lambda$. If we drop the pins of $D$ outside $D_0$, this probability can only grow. Use the time of $T$ as the cut, let $U$ be the boundary-$D_0$-killed fresh one-period kernel, and set $Q = (U + U^*)/2$ and $\eta = 1_T$. Let $f$ be the hitting probability of $T$ before $D_0$, and write $g = f - \eta$ with energy $e_g = \langle g, (I - Q) g \rangle \ge 0$. As in \cite[(4.5)]{Ope26c},
\begin{equation}\tag{B.16}\label{eq:3.16}
m r_T \le \mathbb{E}_{P'}\bigl[\langle \eta, Q\eta \rangle + \langle (U + U^*)\eta, g \rangle - e_g\bigr].
\end{equation}

Choose $A_0 = \lceil a\beta \rceil$ as in the proof of Proposition~\ref{prop:3.4}. Let $H_j$ be the event that the nonregular time at radius $A_0$ about $\bar{x}_j$ is at most $\beta/100$. Since $4d/5 > d/2$, bounds~\eqref{eq:3.11} and~\eqref{eq:3.12} imply
\[
P_{P'}(H_j^c) + \sup_t P_{P'}\bigl(t\text{ is nonregular about }\bar{x}_j\bigr)
\le C \beta^{-4d/5} = o(\lambda).
\]
Localization to $B_{A_0}(\bar{x}_j)$ loses expected mass $O(e^{-c\beta})$. On $H_j$, the Nash bound gives localized $\ell^2$ norm at most $C\beta^{-d/4}$ after elapsed time at least $\beta/3$ and full-period entries at most $C\lambda$. Summing over the at most $m^2 \le 4d^2$ pairs yields
\[
\mathbb{E}_{P'}\langle \eta, Q\eta \rangle \le C\lambda.
\]

Turn to each cross pairing $\langle U_d 1_{\{j\}}, g \rangle$ with $U_d \in \{U, U^*\}$. Split the traversal at elapsed time $u \in I = [\beta/3, 2\beta/3]$. Let $\mu(u)$ be the propagated starting mass localized to $B_{A_0}(\bar{x}_j)$, and let $Y(u)$ be the adjoint suffix applied to $g$. On $H_j$ at a regular split slice $t(u)$, the localized mass obeys
\[
\|\mu(u)\|_1 \le 1, \qquad \|\mu(u)\|_2 \le C \beta^{-d/4}.
\]
In each coset $\gamma$, superpose the unit flows of Lemma~\ref{lem:3.2} as $F^\gamma = \sum_a \mu_\gamma(a) F_a$, and split each flow at bar distance $s = \sqrt{\beta} \le A_0$ into near ($h \le s$) and far ($h > s$) parts. By~\eqref{eq:3.7}, the near part is dominated pointwise by convolution with $\kappa_s(w) = C(1 + |w|_\infty)^{1 - d} 1_{|w|_\infty \le s + 1}$, which obeys
\[
\|\kappa_s\|_1 \le C \sum_{h=0}^s (1 + h)^{d - 1}(1 + h)^{1 - d} \le C \sqrt{\beta}.
\]
Young's inequality then gives
\[
\|F_{\mathrm{near}}^\gamma\|_2^2
\le C \|\kappa_s\|_1^2 \|\mu\|_2^2
\le C \beta \cdot \beta^{-d/2} = C \beta^{1 - d/2}.
\]

For the far part of each individual flow,~\eqref{eq:3.7} gives
\begin{equation}\tag{B.17}\label{eq:3.17}
\begin{aligned}
\sum_{\operatorname{dist}_{\mathrm{bar}}(e, \bar{y}_a) > s} |F_a(e)|^2
&\le C \sum_{s < h \le A_0} (1 + h)^{1 - d} + C \sum_{h > A_0} (1 + h)^{d - 1 - 2k} \\
&\le C \bigl(\beta^{1 - d/2} + A_0^{2 - d + 1/50}\bigr) \le C \beta^{1 - d/2}.
\end{aligned}
\end{equation}
The last step holds because $A_0 \asymp \beta$ and $(2 - d + 1/50) - (1 - d/2) = 1 - d/2 + 1/50 \le -24/50 < 0$ for every $d \ge 3$. Adding the coset bounds via~\eqref{eq:3.4} yields
\[
\bigl|\langle \mu(u), Y(u) \rangle\bigr|
\le C \beta^{(2 - d)/4} \sqrt{D_{t(u)}(Y(u))}.
\]
Averaging over $u \in I$, where $|I| = \beta/3$, and applying Cauchy--Schwarz together with \cite[Lemma~2.2]{Ope26c} produces the retained pairing bound
\begin{equation}\tag{B.18}\label{eq:3.18}
\frac{C \beta^{(2 - d)/4}}{|I|} \int_I \sqrt{D_{t(u)}(Y(u))}\, du \le C \beta^{(2 - d)/4 - 1/2} \sqrt{e_g} = C \beta^{-d/4} \sqrt{e_g}.
\end{equation}
Discarding localization loss, $H_j^c$, and nonregular slices changes the expectation by $o(\lambda)$. Summing over the $2m \le 4d$ pairings in~\eqref{eq:3.16} and completing the square
\[
C \beta^{-d/4}\sqrt{e_g} - e_g \le C' \beta^{-d/2} = C'\lambda
\]
gives $r_T \le C\lambda$, which proves~\eqref{eq:3.15}.
\end{proof}

\subsection{General-rate isolated strands, good exposures, and local propagation}
\label{sec:3.3}

Mesoscopic capacity scales for all $d \ge 3$ are fixed by
\begin{equation}\tag{B.19}\label{eq:3.19}
\begin{aligned}
D_* &:= \sqrt{\beta}, \qquad \delta := \frac{1}{100d}, \qquad L_{\mathrm{blk}} := \beta^\delta, \\
R &:= \beta^{3/2 + \delta/4}, \qquad R_* := \lceil \beta^{5/3} \rceil, \qquad \sigma := \frac{\delta}{8} = \frac{1}{800d}.
\end{aligned}
\end{equation}
From this point through Appendix~\ref{sec:6}, pick a time-zero post-seam slot $i = (x, a_0)$ whose site $x$ lies deep in the unpinned interior, in the sense that
\[
B_{50 \kappa_B R_*}(x) \subset \Lambda^\circ.
\]
This condition concerns only the boundary $D_0$. In the pin set $P = D_0 \cup F \cup \{i\}$, the pins of $F$ may lie anywhere. An error is called rapidly small if for every fixed $m \ge 1$ it is bounded in absolute value by $C_m \beta^{-m}$ uniformly in $\Lambda, x, P, z$.

Partition each half-period $[0, \beta/2]$ and $[\beta/2, \beta]$ into equal blocks of length between $L_{\mathrm{blk}}$ and $2 L_{\mathrm{blk}}$, and subdivide each block into bins of length between $1$ and $3$. Use the same partitions in reverse elapsed time. Assign the time-zero seam to the last forward block and bin, and to the first reverse block and bin.

\begin{lemma}[General-rate isolated-strand domination]
\label{lem:3.6}
Fix an allowed pin set $P$, a deterministic slot $v_0$, and an interval $[s, t]$ of positive length less than $\beta$ containing no seam in its interior; take the post-seam side at a starting seam and the pre-seam side at an ending seam, as in \cite[Lemma~4.3]{Ope26c}. Follow the picture strand $X$ starting from $v_0$ at time $s$ to time $t$, and let $\mathcal{I}$ be the event that $X$ is exposed and, throughout $[s, t]$ on both sides of every jump, no other exposed slot lies at the site of $X(u)$ or at any support neighbor $X(u) + v$ with $v \in A$. For every measurable path event $\mathcal{A}$ of paths remaining in $\Lambda^\circ$,
\begin{equation}\tag{B.20}\label{eq:3.20}
P_P\bigl(\mathcal{I} \cap \{X \in \mathcal{A}\}\bigr) \le 2 \mathbb{E}_b\bigl[1_{\{X \in \mathcal{A}\}}\bigr],
\end{equation}
where $X$ on the right is the base tagged walk jumping across each slot edge $e$ at rate $J_e/2$, so its site jump rate is $S J(v)$ in direction $v \in A$ with zero drift by symmetry $J(v) = J(-v)$. The same bound holds when traced backward from $t$ to $s$.
\end{lemma}

\begin{proof}
Repeat the recoloring-and-filling argument of \cite[Lemma~4.3]{Ope26c} with general rates. Conditioning on the distinguished exposed cycle being colored down costs a factor of $1/2$. Take a fixed jump trajectory $X$ with slot-edge jumps $e_1, \dots, e_j$ at times $s < \tau_1 < \dots < \tau_j < t$. Define
\[
\begin{aligned}
A_X := \bigl\{(e, u) : {}& u \in (s, t) \setminus \{\tau_1, \dots, \tau_j\}, \\
& e \text{ incident to } X(u) \text{ over } A\bigr\},
\end{aligned}
\]
consisting of all non-jump edge-time pairs $(e, u)$ incident to $X(u)$ across any support bond $v \in A$. Poisson disintegration gives the base path density
\[
q(X) = \Bigl(\prod_{k=1}^j \frac{1}{2} J_{e_k}\Bigr) \exp\bigl[-\mu(A_X)\bigr],
\]
where $\mu$ is the base Poisson intensity measure.

Every interaction bond incident to $X(u)$ joins $X(u)$ to a support neighbor $X(u) + v$ with $v \in A$, at physical supremum distance at most $r_A$. On $\mathcal{I}$, every slot other than $X(u)$ itself at the site of $X(u)$ or at any such support neighbor is unexposed and colored up. Recoloring the segment $X$ up turns all its jump marks into up-up exchanges. One may delete those marks and fill $A_X$ with independent Poisson marks of rate $J_e/2$.

Write $\zeta$ for the complementary clocks and seam completions, and let $N_X(\zeta)$ count admissible color histories for which $\mathcal{I}$ holds and the distinguished cycle is down. The resulting map on admissible color histories introduces only two prescribed endpoint flips, so each cycle meeting a flip has at most one valid coloring. Injectivity follows immediately, and
\[
\mathbb{E}_\zeta N_X(\zeta) \le \mathbb{E}_b\bigl[2^{n_P}\bigr] = Z_P.
\]
For every jump trajectory $X$, one obtains the density bound
\[
\frac{1}{Z_P}\, q(X)\, \mathbb{E}_\zeta N_X(\zeta) \le q(X).
\]
Integrating over jump lists in $\mathcal{A}$ and removing the down-color factor $1/2$ proves~\eqref{eq:3.20}.
\end{proof}

\begin{proposition}[Good exposures uniform over arbitrary deterministic \texorpdfstring{$P$}{P}]
\label{prop:3.7}
Under $P_P$ for any allowed pin set $P = D_0 \cup F \cup \{i\}$, with no bulk-pin exclusion on $F$ and under the exterior extension where sites outside $\Lambda$ carry zero obstacles, there exists a measurable event $\mathcal{G}$ of the exposed picture such that
\begin{equation}\tag{B.21}\label{eq:3.21}
P_P(\mathcal{G}^c) \le C \beta^{1 + 5d/3 + 2d/100 - d^2} + \text{rapidly small} = o(\lambda/\beta),
\end{equation}
and on $\mathcal{G}$, in both traversal directions, the following hold:
\begin{enumerate}
\item Count distinct strands of the same cycle separately at each block cut. Every exposed strand visiting or starting in $B_{40 \kappa_B^2 R_*}(x)$ makes at most $C_{\mathrm{step}} L_{\mathrm{blk}}$ inter-site steps in any block and at most $C \log \beta$ inter-site steps in any bin. The same bounds hold for segments traced forward or backward from intermediate visits.
\item At every block cut, every physical ball of radius $c_1 L_{\mathrm{blk}}$ centered in $B_{40 \kappa_B^2 R_*}(x)$ contains strictly fewer than $2d$ obstacle slots in total across all cosets. Fix a bar anchor $u_\gamma$ near $x$ for each coset $\gamma \in \mathcal{C}$ and set $R_*^{\mathrm{bar}} := \lceil 2 \kappa_B R_* \rceil$. At every time slice, both physical local regularity at radius $M_{\mathrm{phys}}$ on $B_{30 \kappa_B^2 R_*}(x)$ as in Lemma~\ref{lem:3.3} and coset local regularity at radius $M_*^{\mathrm{bar}}$ on $B_{11 R_*^{\mathrm{bar}}}(u_\gamma)$ for every $\gamma \in \mathcal{C}$ hold. Within every block, the set of slices that are fully regular for every $u_\gamma$ at radius $R_*^{\mathrm{bar}}$ has Lebesgue measure at least half the block length.
\item Call a strand in the interior region $B_{12 \kappa_B R_*}(x) \subset B_{50 \kappa_B R_*}(x) \subset \Lambda^\circ$ isolated in a block and direction if no other obstacle slot lies within physical distance $c_2 L_{\mathrm{blk}}$ of its starting site at the block cut. Every such isolated strand stays at physical distance strictly greater than $r_A + 1$ from all other obstacles throughout the block and has maximal physical site displacement at most $C L_{\mathrm{blk}}^{3/4}$ in the block.
\end{enumerate}
Constants are chosen in order $C_{\mathrm{step}}$, then $c_2 > 2 C_{\mathrm{step}} r_A + r_A + 2$, then $c_1 > (C_{\mathrm{step}} + 1) r_A + M_{\mathrm{phys}} + 2$. Because~\eqref{eq:3.21} holds uniformly over all deterministic $F$, its average over $F$ under the tilted exposure mixture $\nu$ of Section~\ref{sec:2} gives
\begin{equation}\tag{B.22}\label{eq:3.22}
\nu(\mathcal{G}^c) = o(\lambda/\beta).
\end{equation}
\end{proposition}

\begin{proof}
Adapt \cite[Proposition~4.4]{Ope26c} directly to all $d \ge 3$ and finite-range $J$.

For Property~(1), apply the chronological factorial bound
\[
P_P(\text{at least } j \text{ inter-site steps in length } u) \le \frac{(C u)^j}{j!}
\]
of \cite[Lemma~2.3]{Ope26b} separately forward and backward from every start or intermediate visit, and absorb a factor of two into $C_{\mathrm{step}}$. Because sites outside $\Lambda$ carry no marks, no interiority assumption is required. Summing over all $O(\beta R_*^d)$ sites, blocks, and bins in $B_{40 \kappa_B^2 R_*}(x)$ gives a rapidly small failure probability once $C_{\mathrm{step}}$ is large.

For Property~(2), consider the $O(\beta / L_{\mathrm{blk}}) \le O(\beta)$ block cuts and the $O(R_*^d)$ centers in $B_{40 \kappa_B^2 R_*}(x)$; under the exterior extension, no interiority requirement arises. Inside a physical ball of radius $c_1 L_{\mathrm{blk}}$, there are at most $(C L_{\mathrm{blk}}^d)^{2d} = C L_{\mathrm{blk}}^{2d^2}$ tuples of $2d$ distinct slots. By Proposition~\ref{prop:3.5} with $m = 2d$, the union bound over all cuts, centers, and tuples is at most
\[
\begin{aligned}
C \beta R_*^d L_{\mathrm{blk}}^{2d^2} \lambda^{2d}
&= C \beta^{1 + \frac{5d}{3} + 2d^2 \cdot \frac{1}{100d} - d^2} \\
&= C \beta^{1 + \frac{5d}{3} + \frac{2d}{100} - d^2}.
\end{aligned}
\]
Relative to $\lambda/\beta = \beta^{-d/2 - 1}$, the excess exponent is
\[
2 + \frac{164}{75} d - d^2.
\]
At $d = 3$ this equals $-0.44$, and its derivative $\frac{164}{75} - 2d$ is strictly negative for all $d \ge 3$. That proves the leading term in~\eqref{eq:3.21}.

Turn to the regularity consequences of Property~(2). By~\eqref{eq:3.3}, every bar center $w \in B_{11 R_*^{\mathrm{bar}}}(u_\gamma)$ corresponds to a physical site within distance
\[
22 \kappa_B^2 R_* + O(1) \le 30 \kappa_B^2 R_*
\]
of $x$ for large $\beta$. Suppose $2d$ blocked sites occurred in a physical ball of radius $M_{\mathrm{phys}}$ centered in $B_{30 \kappa_B^2 R_*}(x)$ during a block. Tracing each site back to the block cut moves it by at most $C_{\mathrm{step}} r_A L_{\mathrm{blk}}$ inside $B_{40 \kappa_B^2 R_*}(x)$, which would place $2d$ distinct obstacle slots inside a physical ball of radius $c_1 L_{\mathrm{blk}}$ at the block cut. Property~(2) forbids that configuration.

By~\eqref{eq:3.3} and~\eqref{eq:3.8}, physical local regularity at radius $M_{\mathrm{phys}}$ on $B_{30 \kappa_B^2 R_*}(x)$ implies coset local regularity at radius $M_*^{\mathrm{bar}}$ on $B_{11 R_*^{\mathrm{bar}}}(u_\gamma)$ in every coset $\gamma$. For the distant-component condition~(2) of regularity,~\eqref{eq:3.11} bounds the failure probability at any deterministic time by
\[
C e^{-c R_*^\xi},
\]
which is rapidly small. Markov's inequality and a union bound over blocks give full regularity on at least half of every block up to a rapidly small error.

For Property~(3), the choice $c_2 > 2 C_{\mathrm{step}} r_A + r_A + 2$ guarantees that an isolated strand starting in $B_{12 \kappa_B R_*}(x)$ remains separated by more than $r_A + 1$ from all other obstacles throughout the block. Backward tracing handles strands entering the region in the same manner. By Property~(1), the strand also stays well inside $B_{50 \kappa_B R_*}(x) \subset \Lambda^\circ$.

The base tagged walk in Lemma~\ref{lem:3.6} has bounded step size at most $r_A$ and zero drift by $J(v) = J(-v)$. Exponential martingales with parameter $\theta \asymp L_{\mathrm{blk}}^{-1/4}$ yield
\[
\mathbb{P}_b\Bigl(\max_{0 \le v \le 2 L_{\mathrm{blk}}} |X(v) - X(0)|_\infty > C L_{\mathrm{blk}}^{3/4}\Bigr)
\le C e^{-c \sqrt{L_{\mathrm{blk}}}}.
\]
Apply Lemma~\ref{lem:3.6} on each block; when a block endpoint meets the seam, apply it separately on the post-seam and pre-seam sides because seam permutations move no sites. A polynomial union bound over slots in $B_{12 \kappa_B R_*}(x)$, blocks, and directions completes the proof of~\eqref{eq:3.21}, and averaging over $F$ gives~\eqref{eq:3.22}.
\end{proof}

Three deterministic propagation estimates on $\mathcal{G}$ follow for the fresh walk killed only on the deterministic boundary $D_0$.

\begin{lemma}[Local heat-kernel bound on \texorpdfstring{$\mathcal{G}$}{G}]
\label{lem:3.8}
On $\mathcal{G}$, any $D_0$-killed fresh-walk interval kernel of elapsed length $u > 0$, also killed on exit from $B_{R_*}(x)$ in either direction and across periodic copies, has maximum entry at most
\begin{equation}\tag{B.23}\label{eq:3.23}
C (1 + u)^{-d/2}.
\end{equation}
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:3.7}(2), coset local regularity holds at every smooth slice of the interval. Write $\varphi(s) = \|v(s)\|_2^2$ for a nonnegative unit-mass input. Between instantaneous contractions, Proposition~\ref{prop:3.1} yields
\[
\varphi'(s) \le -c\, \varphi(s)^{1 + 2/d}.
\]
Integrating this inequality gives
\[
\|v(u)\|_2 \le C (1 + u)^{-d/4}.
\]
Splitting the kernel at its temporal midpoint $u/2$ and applying Cauchy--Schwarz to the forward and adjoint propagations proves~\eqref{eq:3.23}.
\end{proof}

\begin{lemma}[Displacement of the \texorpdfstring{$D_0$}{D0}-killed fresh walk on \texorpdfstring{$\mathcal{G}$}{G}]
\label{lem:3.9}
On $\mathcal{G}$, a $D_0$-killed fresh walk started from any slot over $B_{6R}(x)$ at any slice and run in either direction for elapsed time $u \le 2\beta$ stays within physical distance
\begin{equation}\tag{B.24}\label{eq:3.24}
C \bigl(1 + u / L_{\mathrm{blk}}\bigr) L_{\mathrm{blk}}^{3/4}
\end{equation}
of its starting site, apart from a rapidly small probability uniform over $\mathcal{G}$. For $u \le 2\beta$, this displacement is $O(\beta L_{\mathrm{blk}}^{-1/4}) = o(R)$, so adding killing on exit from $B_{R_*}(x)$ changes total mass by a rapidly small quantity.
\end{lemma}

\begin{proof}
Follow \cite[Lemma~4.6]{Ope26c} on one block piece of length at most $2 L_{\mathrm{blk}}$ starting over $u_0 \in B_{9R}(x)$, stopped on exiting $B_{r_A L_{\mathrm{blk}}}(u_0)$ with the exit step included. Every obstacle strand visiting $B_{r_A L_{\mathrm{blk}} + r_A}(u_0)$ traces back at most $C_{\mathrm{step}} r_A L_{\mathrm{blk}}$ in physical distance to a distinct obstacle slot at the block cut within $B_{c_1 L_{\mathrm{blk}}}(u_0)$. By Proposition~\ref{prop:3.7}(2),
\[
\#\bigl(\text{obstacle slots at the block cut in } B_{c_1 L_{\mathrm{blk}}}(u_0)\bigr) < 2d,
\]
so strictly fewer than $2d$ relevant strands can occur. Away from the support-neighborhoods of those fewer than $2d$ strands, the rate jumps of the fresh walk have zero site drift by $J(v) = J(-v)$, and everywhere they have bounded rates and step sizes at most $r_A$.

Since $d \ge 3$, Lemma~\ref{lem:3.8} bounds the expected occupation time near the relevant strands by
\[
C \int_0^{2 L_{\mathrm{blk}}} (1 + t)^{-d/2}\, dt \le C.
\]
By Proposition~\ref{prop:3.7}(1), the expected number of forced transports is at most
\[
C \log \beta \sum_{n \ge 0} (1 + n)^{-d/2} \le C \log \beta.
\]
Restarting at successive thresholds of size $2C \log \beta + 1$ gives tail probability
\[
C_a \exp\bigl(-c_a L_{\mathrm{blk}}^{3/4} / \log \beta\bigr)
\]
for the accumulated obstacle drift and forced steps.

Subtracting the integrated drift of the ordinary rate jumps after separating the already-bounded forced transports above leaves a zero-mean jump martingale with bounded increments at most $r_A$. Taking $\theta \asymp L_{\mathrm{blk}}^{-1/4}$ shows that its maximal displacement over $[0, 2 L_{\mathrm{blk}}]$ exceeds $a L_{\mathrm{blk}}^{3/4}$ with probability at most
\[
C_a \exp\bigl(-c_a \sqrt{L_{\mathrm{blk}}}\bigr).
\]
Concatenating across the at most $C(1 + u / L_{\mathrm{blk}})$ block pieces proves~\eqref{eq:3.24}.
\end{proof}

\begin{lemma}[Flow overlap in all \texorpdfstring{$d \ge 3$}{d >= 3}]
\label{lem:3.10}
At any fully regular slice on $\mathcal{G}$, let $F_a$ denote the unit flow from Lemma~\ref{lem:3.2}, taken in the coset of $a$ with the fixed coset anchor $u_\gamma$ and radius $R_*^{\mathrm{bar}}$, for available slots $a, a'$ over $B_{6R}(x)$. Then
\begin{equation}\tag{B.25}\label{eq:3.25}
\sum_{e \in E(H_t)} |F_a(e) F_{a'}(e)| \le \frac{C}{\bigl(1 + \operatorname{dist}(a, a')\bigr)^{d - 2}},
\end{equation}
where $\operatorname{dist}(a, a')$ is the physical supremum distance between the sites of $a$ and $a'$.
\end{lemma}

\begin{proof}
When $a$ and $a'$ lie in distinct cosets, the sum vanishes because coset edge sets are disjoint. Assume now that both belong to the same coset $\gamma$. By~\eqref{eq:3.3}, their physical separation $b = \operatorname{dist}(a, a')$ is comparable to their bar separation $\bar{b}$.

Consider first edges within bar distance $R_*^{\mathrm{bar}}$ of both sources, where Lemma~\ref{lem:3.2} supplies the envelope $C(1 + h)^{1 - d}$. In the ball of radius $\bar{b}/2$ about either source, one flow is at most $C(1 + \bar{b})^{1 - d}$ while the other sums to at most $C(1 + \bar{b})$, so both balls together contribute at most
\[
C (1 + \bar{b})^{1 - d} (1 + \bar{b}) = C (1 + \bar{b})^{2 - d}.
\]
Outside both balls, dyadic shells of radius $2^m(1 + \bar{b})$ for $m \ge 0$ contribute at most
\[
C \sum_{m \ge 0} \bigl(2^m (1 + \bar{b})\bigr)^{d + 2(1 - d)} \le C (1 + \bar{b})^{2 - d}
\]
because $d \ge 3$.

Turn to the remaining edges, where at least one bar distance exceeds $R_*^{\mathrm{bar}}$. Since $a, a'$ lie over $B_{6R}(x)$ and $R = o(R_*)$, both distances are at least $c R_*$. Using the global exponent $k = d - 1 - 1/100$, the remote sum is bounded by
\[
C \sum_{h \ge c R_*} h^{d - 1} h^{-2k} \le C R_*^{d - 2k} = C R_*^{2 - d + 1/50} \le C R^{2 - d}.
\]
The final inequality holds for every $d \ge 3$ because
\[
\begin{aligned}
\frac{5}{3}\left(d - 2 - \frac{1}{50}\right) - \left(\frac{3}{2} + \frac{\delta}{4}\right)(d - 2)
&= \frac{d - 2}{6} - \frac{1}{30} - \frac{d - 2}{400 d} \\
&\ge \frac{4}{30} - \frac{1}{1200} > 0.
\end{aligned}
\]
Since $b \le 12 R$, both near and remote sums are bounded by the right-hand side of~\eqref{eq:3.25}.
\end{proof}

\section{Damped Trial Potential, Undamped Profiles, and Capacity Comparison}
\label{sec:4}

Here we build the $z$-damped infinite-volume trial potential $h_*$ and derive uniform-in-$z$ profile bounds. We then factor a common scalar $z$ out of the residuals of $I - zU$ and $I - zU^*$ through undamped single-period evolutions, and record the damped nonreversible capacity comparison criterion.

\subsection{The \texorpdfstring{$z$}{z}-damped ideal potential and uniform-in-\texorpdfstring{$z$}{z} profile envelopes}
\label{sec:4.1}

On the full infinite slot lattice $\mathbb{Z}^d \times \{1, \dots, \ell\}$, let $\mathcal{L}$ be the free jump generator with rate $J(v)/2$ on each slot edge across bond $v \in A$, and set $T_s := \exp(s \mathcal{L})$ for $s \ge 0$. Write $\Pi_{\mathrm{seam}}$ for the orthogonal projection that averages the $\ell$ slots at each site. On slot-uniform vectors, $\mathcal{L}$ reduces to the site random-walk generator with jump rates
\[
\frac{\ell}{2} J(v) = S J(v), \qquad v \in A.
\]
Write $P_s$ for this site semigroup and $p_s(y)$ for its kernel from $0$ to $y \in \mathbb{Z}^d$. Take any vector $u$ with zero slot sum at every site, so $\Pi_{\mathrm{seam}} u = 0$. The off-diagonal terms then cancel at every neighbor site, and the generator acts diagonally:
\[
(\mathcal{L} u)(y, a) = -\Bigl(\frac{\ell}{2} \sum_{v \in A} J(v)\Bigr) u(y, a) = -S w_{\mathrm{site}}\, u(y, a).
\]
Consequently,
\begin{equation}\tag{C.1}\label{eq:4.1}
T_s = P_s \Pi_{\mathrm{seam}} + e^{-s S w_{\mathrm{site}}}(I - \Pi_{\mathrm{seam}}), \qquad U_0 := \Pi_{\mathrm{seam}} T_\beta = T_\beta \Pi_{\mathrm{seam}} = P_\beta \Pi_{\mathrm{seam}}.
\end{equation}

By~\eqref{eq:4.1}, the operator $U_0$ is self-adjoint, with matrix entries $(U_0^n)_{(y,b),(x,a)} = \ell^{-1} p_{n\beta}(y - x)$ for every integer $n \ge 1$. The Fourier symbol of the negative site generator is the one-magnon dispersion
\begin{equation}\tag{C.2}\label{eq:4.2}
\varepsilon_{S,J}(k) = S \sum_{v \in A} J(v)\bigl(1 - \cos(k \cdot v)\bigr), \qquad \widehat{p}_s(k) = e^{-s \varepsilon_{S,J}(k)}, \qquad k \in [-\pi, \pi]^d.
\end{equation}
Since $J(v) > 0$ on $A$ and $\langle A \rangle_{\mathbb{Z}} = \mathbb{Z}^d$, the condition $\varepsilon_{S,J}(k) = 0$ implies $k \cdot v \in 2\pi\mathbb{Z}$ for all $v \in A$, hence $k = 0$ in $[-\pi, \pi]^d$. Because $D_{S,J} = \tfrac{S}{2}\sum_{v \in A} J(v) v v^T \succ 0$, there exists $c > 0$ such that
\[
\varepsilon_{S,J}(k) \ge c |k|^2, \qquad k \in [-\pi, \pi]^d.
\]

Now let $z \in [0, 1]$ and set $\eta := 1_{\{i\}}$ with $i = (x, a_0)$. Define the $z$-damped infinite-volume ideal potential $v_z$, the normalizing constant $c_z$, and the uncut potential $g$ by
\begin{equation}\tag{C.3}\label{eq:4.3}
\begin{aligned}
v_z &:= \sum_{n = 1}^\infty z^n U_0^n \eta, \qquad v_z(y, b) = \frac{1}{\ell} \sum_{n = 1}^\infty z^n p_{n\beta}(y - x), \\
c_z &:= \frac{1}{1 + v_z(i)}, \qquad g := c_z (\eta + v_z).
\end{aligned}
\end{equation}
The vector $v_z$ is slot-uniform and the series converges absolutely for all $d \ge 3$ and $z \in [0, 1]$. Positivity of $\widehat{p}_t$ gives $p_t(y) \le p_t(0)$, so $0 \le v_z(y, b) \le v_z(i) = O(z \lambda)$. Directly from~\eqref{eq:4.3},
\begin{equation}\tag{C.4}\label{eq:4.4}
z U_0 g = c_z z U_0 (\eta + v_z) = c_z \sum_{n = 1}^\infty z^n U_0^n \eta = c_z v_z = g - c_z \eta.
\end{equation}
Choose a smooth spatial cutoff $\chi : \mathbb{R}^d \to [0, 1]$ equal to $1$ for $|y - x|_\infty \le R/2$ and $0$ for $|y - x|_\infty \ge R$, with first and second derivatives bounded by $C/R$ and $C/R^2$, viewed as a slot-uniform multiplier. Define the finite-support trial vector
\begin{equation}\tag{C.5}\label{eq:4.5}
h_* := \chi g.
\end{equation}
Then $0 \le h_* \le 1$ and $h_*(i) = 1$, while $h_*$ vanishes outside $B_R(x)$ and therefore on all boundary-killed slots of $D_0$.

Set $r_y := |y - x|_\infty$ and $a \ge 1$. Introduce the higher-dimensional ($d \ge 3$) envelopes
\begin{equation}\tag{C.6}\label{eq:4.6}
G(y) := \beta^{-1}(D_* + r_y)^{2 - d}, \qquad W(y) := \beta^{-1}(D_* + r_y)^{1 - d},
\end{equation}
\begin{equation}\tag{C.7}\label{eq:4.7}
P_a(y) := a^{-d}\bigl(1 + r_y / a\bigr)^{-2d - 10}, \qquad W_a(y) := a^{-1} P_a(y), \qquad b_* := \beta^{-1} R^{-d}.
\end{equation}

\begin{lemma}[Uniform-in-\texorpdfstring{$z$}{z} free-profile bounds in all \texorpdfstring{$d \ge 3$}{d >= 3}]
\label{lem:4.1}
Define the undamped forward and reverse single-period profiles from initial value $h_* = \chi g$ by
\begin{equation}\tag{C.8}\label{eq:4.8}
a_s := \chi T_s g \quad (0 \le s < \beta), \qquad a_\beta := \chi U_0 g,
\end{equation}
\begin{equation}\tag{C.9}\label{eq:4.9}
b_0 := \chi g, \qquad b_{0+} := \chi \Pi_{\mathrm{seam}} g, \qquad b_s := \chi T_s \Pi_{\mathrm{seam}} g \quad (0 < s \le \beta).
\end{equation}
Decompose each profile into its smooth part from $c_z v_z$ and its point part from $c_z \eta$. Uniformly over $z \in [0, 1]$, direction, elapsed time $s \in [0, \beta]$, site $y$, and slot, the absolute value, bounded-distance and within-site slot differences, and open-interval time derivative of the smooth part are bounded respectively by $C G(y)$, $C W(y)$, and $C W(y)/D_*$. For the point part with $a = \sqrt{1 + s}$, the corresponding bounds are $C P_a(y)$, $C W_a(y)$, and $C W_a(y)/a$, and its seam change is bounded by $C W_a(y)$. For any fixed $\alpha_0 > 0$, when $s \ge \alpha_0 \beta$ the point part also obeys the smooth bounds $C G(y)$, $C W(y)$, and $C W(y)/D_*$.
\end{lemma}

\begin{proof}
Set $m = 2d + 10$ and let $j \in \{0, 1, 2\}$. Apply Fourier inversion on $[-\pi, \pi]^d$ with $\varepsilon_{S,J}(k) \ge c|k|^2$ and integrate by parts $m$ times in a coordinate that attains $|y|_\infty$. Because the integrands are periodic on $[-\pi, \pi]^d$, no boundary terms appear, as in \cite[Lemma~5.1]{Ope26c}, and we obtain
\begin{equation}\tag{C.10}\label{eq:4.10}
|\nabla^j p_t(y)| \le C (1 + t)^{-(d + j)/2} \left(1 + \frac{|y|_\infty}{\sqrt{1 + t}}\right)^{-m}.
\end{equation}
Since $\varepsilon_{S,J}(k) = O(|k|^2)$, the time derivative $\partial_t p_t$ satisfies the same bound with $j = 2$.

Because $0 \le z^n \le 1$ for every $n \ge 1$, the smooth evolution is dominated by the $z = 1$ series:
\begin{equation}\tag{C.11}\label{eq:4.11}
\sum_{n = 1}^\infty (n\beta + s)^{-(d + j)/2} \left(1 + \frac{r_y}{\sqrt{n\beta + s}}\right)^{-m} \le \frac{C}{\beta} (D_* + r_y)^{2 - d - j}.
\end{equation}
To verify this bound, consider first $r_y \le D_*$. Drop the spatial weight and note that $(d + j)/2 \ge 3/2 > 1$:
\[
\sum_{n = 1}^\infty (n\beta + s)^{-(d + j)/2}
\le \beta^{-(d + j)/2} \sum_{n = 1}^\infty n^{-(d + j)/2}
\le C \beta^{-1} D_*^{2 - d - j}.
\]
When $r_y > D_*$, split the sum at $n\beta + s = r_y^2$. Terms with $n\beta + s \ge r_y^2$ contribute at most
\[
C \beta^{-1} \int_{r_y^2}^\infty t^{-(d + j)/2}\, dt
= C \beta^{-1} r_y^{2 - d - j}.
\]
Terms with $n\beta + s < r_y^2$ obey $(1 + r_y/\sqrt{t})^{-m} \le (t^{1/2}/r_y)^m$ and sum to at most
\[
C \beta^{-1} r_y^{-m} \int_0^{r_y^2} t^{(m - d - j)/2}\, dt = C\beta^{-1} r_y^{2 - d - j},
\]
because $m = 2d + 10 > d + j - 2$. At $j = 2$, the time derivative obeys
\[
\beta^{-1}(D_* + r_y)^{-d} \le \frac{W(y)}{D_*}.
\]
Turn to the point part. Evaluating~\eqref{eq:4.10} at $t = s$ produces the bounds $P_a$, $W_a$, and $W_a/a$. The site-supported slot deviation $e^{-s S w_{\mathrm{site}}}(I - \Pi_{\mathrm{seam}}) c_z \eta$ decays exponentially in $s$, obeys the same estimates, and vanishes in reverse time immediately after $b_{0+}$. Multiplying by $\chi$ preserves value and time-derivative bounds. On the support annulus of $\nabla \chi$, where $r_y \asymp R$, we have $a \le \sqrt{1 + \beta} \ll R$ and hence
\[
\frac{G(y)}{R} \le C W(y), \qquad \frac{P_a(y)}{R} \le C W_a(y).
\]
Finally, whenever $s \ge \alpha_0 \beta$, the comparability $a \asymp D_*$ and the exponent $m = 2d + 10 > d - 2$ give
\[
P_a(y) \le C G(y), \qquad W_a(y) \le C W(y), \qquad \frac{W_a(y)}{a} \le C \frac{W(y)}{D_*},
\]
which completes the proof.
\end{proof}

\subsection{Undamped single-period residuals, signed cancellation, and two-source identity}
\label{sec:4.2}

Fix a good exposure in $\mathcal{G}$ and let $U$ be the one-period forward fresh-hole kernel killed only on the deterministic boundary $D_0$. For either traversal direction with profile $\varphi_s \in \{a_s, b_s\}$, define the continuous and atomic comparison sources $s^+$ and $s^-$ on the hole slices as in \cite[(6.1)--(6.2)]{Ope26c}. The source $s^+$ belongs to $a_s$ and $s^-$ to $b_s$. Both are measures in the elapsed time, with a density on smooth intervals and atoms at jumps and at the seam. On the finite-volume hole spaces $H_s \subset V_\Lambda$, before zero extension outside $\Lambda^\circ$, these sources take the form
\[
L_s^{\mathrm{act}}(\varphi_s|_{H_s}) - (\partial_s \varphi_s)|_{H_s},
\qquad
K(\varphi_-|_{H_-}) - \varphi_+|_{H_+}
\]
on smooth intervals and on the outgoing slice of an instantaneous operation $K : \mathbb{R}^{H_-} \to \mathbb{R}^{H_+}$, respectively. For $s^-$, the corresponding transposed operators act at the matching physical slice $\beta - s$ in reverse elapsed time. Every source is supported in $B_{R + r_A + 1}(x) \subset \Lambda^\circ$. Because $U$ has no killing inside $B_{50 \kappa_B R_*}(x)$, boundary killing creates zero sources.

Introduce the full-lattice cutoff commutator
\[
\gamma_s := \mathcal{L}\varphi_s - \partial_s \varphi_s,
\]
which is supported on the annulus $R/3 \le r_y \le 2R$. By the symmetry $J(v) = J(-v)$, we pair $v$ and $-v$ on the slot-uniform parts to get
\[
\begin{aligned}
\bigl(\mathcal{L}(\chi f) - \chi \mathcal{L} f\bigr)(y)
&= \frac{S}{2} \sum_{v \in A} J(v) \Bigl[\bigl(\chi(y+v) + \chi(y-v) - 2\chi(y)\bigr) f(y) \\
&\qquad\qquad + \sum_{\varepsilon \in \{\pm 1\}} \bigl(\chi(y + \varepsilon v) - \chi(y)\bigr)\bigl(f(y + \varepsilon v) - f(y)\bigr)\Bigr].
\end{aligned}
\]
The slot deviation of the point part is supported at $x$, where $\chi \equiv 1$ on $B_{R/2}(x)$, so its commutator vanishes identically. Combine $|\nabla^2 \chi| \le C R^{-2}$, $|\nabla \chi| \le C R^{-1}$, and Lemma~\ref{lem:4.1} on $R/3 \le r_y \le 2R$:
\begin{equation}\tag{C.12}\label{eq:4.12}
|\gamma_s(y, b)| \le C \bigl(R^{-2} G(y) + R^{-1} W(y) + R^{-2} P_a(y) + R^{-1} W_a(y)\bigr) \le C \beta^{-1} R^{-d} = C b_*.
\end{equation}

All remaining sources arise from obstacles. Across a bond $v \in A$, a removed edge between a hole $j$ and an obstacle $k$ adds $\tfrac{1}{2} J(v)(\varphi_s(j) - \varphi_s(k))$ at hole $j$. A forced transport of an obstacle from $k$ to $j$ moves the hole from $j$ to $k$ and contributes $\varphi_s(j) - \varphi_s(k)$ at the arriving hole:
\[
\frac{1}{2} J(v)\bigl(\varphi_s(j) - \varphi_s(k)\bigr),
\qquad
\varphi_s(j) - \varphi_s(k).
\]
Seam sources occur only at obstacle sites. Assign each edge or transport source to its responsible obstacle strand, and partition each site's seam source among the obstacle strands at that site. A lone isolated strand at a site thus receives the entire seam source there. On $\mathcal{G}$, every contributing strand starts in $B_{4R}(x)$.

\begin{lemma}[General-rate signed conservation and block/bin source bounds]
\label{lem:4.2}
Fix a good exposure in $\mathcal{G}$ and a directed block $I = [u, v]$ of length between $L_{\mathrm{blk}}$ and $2 L_{\mathrm{blk}}$.
\begin{enumerate}
\item For any isolated obstacle strand $Z_s$ starting above $B_{4R}(x)$ on $I$ and for either profile part $\varphi_s$, the total signed mass of the obstacle sources assigned to $Z_s$, summed over slots and integrated over $I$ together with any seam assigned to $I$, equals
\begin{equation}\tag{C.13}\label{eq:4.13}
\varphi_v(Z_v) - \varphi_u(Z_u) + \int_u^v \gamma_s(Z_s)\, ds.
\end{equation}
\item Let a strand start above $y \in B_{4R}(x)$. Take $\mathcal{W} = W$ for the smooth part and for the point part on blocks in $[\beta/2, \beta]$, or $\mathcal{W} = W_a$ at the block start for the point part on blocks where $a = \sqrt{1 + s}$ is comparable throughout the block and $\inf a \ge L_{\mathrm{blk}}$. Then its assigned obstacle sources lie within physical distance $C L_{\mathrm{blk}}$ of $y$ and have total variation at most $C L_{\mathrm{blk}} \mathcal{W}(y)$; if the strand is isolated, their signed sum has absolute value at most
\begin{equation}\tag{C.14}\label{eq:4.14}
C L_{\mathrm{blk}}^{3/4} \mathcal{W}(y).
\end{equation}
\item Write $H_\beta := C(1 + \log \beta)^C$ for a generic polylogarithmic factor whose exponent $C$ may increase finitely many times from line to line. In any directed bin starting at elapsed time $s$, the obstacle sources assigned to a strand starting above $y \in B_{4R}(x)$ lie within physical distance $C \log \beta$ of $y$ and have total variation at most $H_\beta \bigl(W(y) + W_{\sqrt{1+s}}(y)\bigr)$, with each profile part bounded by its own weight.
\end{enumerate}
\end{lemma}

\begin{proof}
At every smooth time on $I$, Proposition~\ref{prop:3.7}(3) guarantees that every slot at any support neighbor $Z_s + v$ ($v \in A$) is a hole. Summing the removed-edge sources over all such neighbor slots gives
\[
\sum_{v \in A} \sum_{b = 1}^\ell \frac{J(v)}{2} \bigl(\varphi_s(Z_s + v, b) - \varphi_s(Z_s)\bigr) = (\mathcal{L} \varphi_s)(Z_s) = (\partial_s \varphi_s)(Z_s) + \gamma_s(Z_s).
\]
Each forced transport contributes the exact jump increment of $\varphi_s$ along $Z_s$. At a seam, conservation of counting sums on holes and on all slots at the isolated strand's site $x(Z)$ gives
\[
\sum_{j \in H_+ \text{ at } x(Z)} (K\varphi_- - \varphi_+)(j) = \varphi_+(Z_+) - \varphi_-(Z_-),
\]
as in \cite[Lemma~6.1]{Ope26c}. Integrating over smooth intervals and summing across jumps and seams telescopes to~\eqref{eq:4.13}.

For part~(2), Proposition~\ref{prop:3.7}(1) bounds the strand steps by $C_{\mathrm{step}} L_{\mathrm{blk}}$, so Lemma~\ref{lem:4.1} gives the total variation bound $C L_{\mathrm{blk}} \mathcal{W}(y)$. For an isolated strand, Proposition~\ref{prop:3.7}(3) restricts its endpoint displacement to $C L_{\mathrm{blk}}^{3/4}$. In the smooth case, spatial endpoint change, time variation, and the cutoff commutator together contribute at most
\[
C L_{\mathrm{blk}}^{3/4} W(y) + C L_{\mathrm{blk}} \frac{W(y)}{D_*} + C L_{\mathrm{blk}} b_*.
\]
On the cutoff annulus we have $\sqrt{\beta}/R \ll 1$, and therefore
\[
b_* = \beta^{-1} R^{-d} \le C \frac{W(y)}{D_*}, \qquad 1 + \frac{L_{\mathrm{blk}}}{D_*} \le C L_{\mathrm{blk}}^{3/4}.
\]
Substituting these two bounds into the previous display establishes~\eqref{eq:4.14} for the smooth case.

In the point case, Lemma~\ref{lem:4.1} bounds the time derivative directly by $C W_a/a$. On the cutoff annulus, the commutator bound obeys
\[
C\Bigl(\frac{W_a(y)}{R} + \frac{P_a(y)}{R^2}\Bigr) \le C \frac{W_a(y)}{a}.
\]
Whenever $\inf a \ge L_{\mathrm{blk}}$, the spatial displacement, seam, time-derivative, and commutator contributions sum to
\[
C\Bigl(L_{\mathrm{blk}}^{3/4} + 1 + \frac{L_{\mathrm{blk}}}{a}\Bigr) W_a(y) \le C L_{\mathrm{blk}}^{3/4} W_a(y),
\]
which completes the point-case proof. Part~(3) follows in the same way from Proposition~\ref{prop:3.7}(1) and Lemma~\ref{lem:4.1}, as in \cite[Lemma~6.3]{Ope26c}.
\end{proof}

Next we connect the undamped single-period sources $s^+, s^-$ directly to the $z$-damped one-period residuals, without dividing by $z$.

\begin{lemma}[Scalar-\texorpdfstring{$z$}{z} residual identity and two-source Duhamel expansion]
\label{lem:4.3}
For any $z \in [0, 1]$, define the forward and adjoint residuals of $h_*$ with respect to $A_z := I - z U$ by
\begin{equation}\tag{C.15}\label{eq:4.15}
\mu_+^{(z)} := z U h_* - h_* + c_z \eta, \qquad \mu_-^{(z)} := z U^* h_* - h_* + c_z \eta.
\end{equation}
Let $T_{t, s}$ and $T_{t, s}^{\mathrm{rev}}$ denote the undamped actual $D_0$-killed fresh-walk propagators between elapsed times $s$ and $t$, distinct from the free semigroup $T_s$. Set $\widetilde{\mu}_{+, z} := U h_* - a_\beta = \int T_{\beta, s} s^+(ds)$ and $\widetilde{\mu}_{-, z} := U^* h_* - b_\beta = \int T_{\beta, s}^{\mathrm{rev}} s^-(ds)$ for the undamped single-period source propagations; both still depend on $z$ through $h_*$. Then
\begin{equation}\tag{C.16}\label{eq:4.16}
\mu_+^{(z)} = z \widetilde{\mu}_{+, z}, \qquad \mu_-^{(z)} = z \widetilde{\mu}_{-, z},
\end{equation}
and, with $\bar{b}_s := b_{\beta - s}$ denoting the reverse profile evaluated at forward physical time $s$ on the outgoing slice,
\begin{equation}\tag{C.17}\label{eq:4.17}
\langle \mu_+^{(z)}, h_* \rangle = z \left(\int \langle s^+(ds), \bar{b}_s \rangle + \iint_{s \prec t} \langle T_{t, s} s^+(ds), s^-(dt) \rangle\right),
\end{equation}
where $s \prec t$ denotes strict chronological slice order, with no diagonal pairing of forward and reverse sources at the same instantaneous operation.
\end{lemma}

\begin{proof}
By~\eqref{eq:4.4}, \eqref{eq:4.5}, \eqref{eq:4.8}, and~\eqref{eq:4.9}, together with $\chi(x) = 1$,
\[
z a_\beta = z b_\beta = \chi (z U_0 g) = \chi (g - c_z \eta) = h_* - c_z \eta.
\]
Telescoping the undamped forward and reverse profiles from $a_0 = b_0 = h_*$ to $a_\beta$ and $b_\beta$ gives
\[
U h_* - a_\beta = \int T_{\beta, s} s^+(ds),
\qquad
U^* h_* - b_\beta = \int T_{\beta, s}^{\mathrm{rev}} s^-(ds).
\]
Multiplying both equations by $z$ establishes~\eqref{eq:4.16} for all $z \in [0, 1]$. At $z = 0$ one has $v_0 = 0$, $c_z|_{z=0} = 1$, and $h_* = \eta$, so both sides vanish identically.

To derive~\eqref{eq:4.17}, consider the chronological factorization $K_1, \dots, K_n$ between intermediate slices with $a_0 = h_*$ and forward-indexed reverse profile $b_n = h_*$. Introduce
\[
p_j := K_j a_{j-1} - a_j,
\qquad
q_j := K_j^* b_j - b_{j-1},
\qquad
P_{r,l} := K_r \cdots K_{l+1}.
\]
Reverse telescoping from $b_n = h_*$ gives
\[
P_{n,j}^* h_* = b_j + \sum_{k > j} P_{k-1, j}^* q_k.
\]
Observe that this identity uses only $b_n = h_*$ and never involves $b_0$ or $a_n$ on the right-hand side. Pairing it with $\sum_{j=1}^n P_{n,j} p_j = U h_* - a_\beta$ gives
\[
\langle \widetilde{\mu}_{+, z}, h_* \rangle
= \sum_{j = 1}^n \langle p_j, b_j \rangle + \sum_{1 \le j < k \le n} \langle P_{k-1,j} p_j, q_k \rangle.
\]
Combining this discrete expansion with smooth variation-of-constants as in \cite[Lemma~6.4]{Ope26c} and multiplying by $z$ proves~\eqref{eq:4.17}.
\end{proof}

\subsection{Nonreversible capacity comparison for \texorpdfstring{$I - zU$}{I - zU}}
\label{sec:4.3}

Fix an exposure and $z \in [0, 1]$. Because $U$ is doubly substochastic, $z U$ is a nonnegative doubly substochastic matrix on the time-zero cut holes with zero rows and columns on $D_0$, and it contracts $\ell^2$. Define $A_z := I - z U$ and the damped Dirichlet energy
\[
e_z(y) := \langle y, A_z y \rangle = \langle y, A_z^* y \rangle \ge 0.
\]
Let $f_z$ be the $z$-damped hitting probability of $i$ before $D_0$, constructed by finite-horizon approximation as the solution of
\[
f_z(i) = 1, \qquad f_z|_{D_0} = 0, \qquad f_z(j) = (z U^* f_z)(j) \quad (j \notin D_0 \cup \{i\}).
\]
Then $0 \le f_z \le 1$, and $(z U^* f_z)(i) = q_z(a)$ is the first positive $z$-damped return probability to $i$ from Section~\ref{sec:2}.

\begin{lemma}[Damped nonreversible capacity comparison]
\label{lem:4.4}
With $y := f_z - h_*$,
\begin{equation}\tag{C.18}\label{eq:4.18}
\begin{aligned}
A_z^* f_z &= (1 - q_z(a))\eta, \qquad e_z(y) = \langle y, \mu_-^{(z)} \rangle, \\
q_z(a) - (1 - c_z) &= \langle h_*, \mu_+^{(z)} \rangle + \langle y, \mu_+^{(z)} \rangle.
\end{aligned}
\end{equation}
Suppose on $\mathcal{G}$ there are measurable $X_z, \varepsilon_z \ge 0$ such that $|\langle \mu_d^{(z)}, w \rangle| \le X_z \sqrt{e_z(w)} + \varepsilon_z$ for both $d \in \{+, -\}$ and every real cut vector $w$ vanishing on $D_0$ with $\|w\|_\infty \le 2$. Then on $\mathcal{G}$,
\begin{equation}\tag{C.19}\label{eq:4.19}
|q_z(a) - (1 - c_z)| \le |\langle h_*, \mu_+^{(z)} \rangle| + 2 X_z^2 + 2 \varepsilon_z.
\end{equation}
For all sufficiently large $\beta$ and all $z \in [0, 1]$, averaging under the tilted exposure mixture $\nu$ therefore gives
\begin{equation}\tag{C.20}\label{eq:4.20}
\begin{aligned}
|r_z - (1 - c_z)| &\le \mathbb{E}_\nu\bigl[1_{\mathcal{G}} |\langle h_*, \mu_+^{(z)} \rangle|\bigr] + 2 \mathbb{E}_\nu\bigl[1_{\mathcal{G}} X_z^2\bigr] \\
&\quad + 2 \mathbb{E}_\nu\bigl[1_{\mathcal{G}} \varepsilon_z\bigr] + z\,\nu(\mathcal{G}^c).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Equations~\eqref{eq:4.18}--\eqref{eq:4.19} follow from \cite[Lemma~3.2]{Ope26c}, which adapts \cite[(2.6)]{GL14}, applied to the contraction matrix $z U$ and trial vector $h_*$. Since $0 \le f_z, h_* \le 1$, we have $\|y\|_\infty \le 1 \le 2$ and $y(i) = 0$. Write $A_z^* y$ explicitly:
\[
A_z^* y = \bigl(1 - q_z(a) - c_z\bigr)\eta + \mu_-^{(z)}.
\]
Pairing with $y$ annihilates the $\eta$ term and gives $e_z(y) = \langle y, \mu_-^{(z)} \rangle$. Next, compute the pairing of $A_z^* f_z$ against $h_*$:
\[
1 - q_z(a) = \langle A_z^* f_z, h_* \rangle = \langle f_z, A_z h_* \rangle = c_z - \langle f_z, \mu_+^{(z)} \rangle.
\]
Writing $f_z = h_* + y$ gives the third identity in~\eqref{eq:4.18}. On $\mathcal{G}$, the hypothesis for $d = -$ gives
\[
e_z(y) = \langle y, \mu_-^{(z)} \rangle \le X_z \sqrt{e_z(y)} + \varepsilon_z,
\]
which implies $\sqrt{e_z(y)} \le X_z + \sqrt{\varepsilon_z}$. Substituting this into the hypothesis for $d = +$ gives
\[
|\langle y, \mu_+^{(z)} \rangle|
\le X_z\bigl(X_z + \sqrt{\varepsilon_z}\bigr) + \varepsilon_z
\le 2 X_z^2 + 2 \varepsilon_z,
\]
and the stated comparison bound follows by the triangle inequality.

On $\mathcal{G}^c$, every positive return requires at least one full period, while $1 - c_z$ is controlled by $v_z(i)$:
\[
0 \le q_z(a) \le z,
\qquad
0 \le 1 - c_z = \frac{v_z(i)}{1 + v_z(i)} \le v_z(i) \le C z \lambda \le z
\]
once $C \lambda \le 1$. Thus $|q_z(a) - (1 - c_z)| \le z$ pointwise on $\mathcal{G}^c$. Taking expectations under $\nu$ proves~\eqref{eq:4.20}.
\end{proof}

\section{The Scalar Residual Estimate}\label{sec:5}

We now bound the first term on the right-hand side of \eqref{eq:4.20} through the two-source Duhamel identity \eqref{eq:4.17}, uniformly across all $d \ge 3$ and $z \in [0, 1]$.

\begin{proposition}[Uniform scalar estimate for $d \ge 3$]\label{prop:5.1}
For all sufficiently large $\beta$, uniformly over $\Lambda$, deep interior slots $i = (x, a_0)$ with $B_{50 \kappa_B R_*}(x) \subset \Lambda^\circ$, and $z \in [0, 1]$,
\begin{equation}\tag{D.1}\label{eq:5.1}
\mathbb{E}_\nu\bigl[1_{\mathcal{G}} |\langle \mu_+^{(z)}, h_* \rangle|\bigr]
\le C z \beta^{-(d+2)/2 - \delta/8}
= C z \frac{\lambda}{\beta} \beta^{-\delta/8}.
\end{equation}
\end{proposition}

By \eqref{eq:4.17}, we suppress the common factor $z$ throughout Sections~\ref{subsec:5.1} and~\ref{subsec:5.2}. We bound the undamped single-source and double-source pairings by $o(\lambda/\beta)$ with a power margin of at least $\beta^{-\delta/4}$ prior to logarithmic factors $H_\beta = C(1 + \log \beta)^C$. Restoring $z$ at the end completes the proof of Proposition~\ref{prop:5.1}.

\subsection{Single-source pairing}\label{subsec:5.1}

For forward elapsed time $s \in [0, \beta]$, set $a := \sqrt{1 + s}$ and $a' := \sqrt{1 + \beta - s}$. By Lemma~\ref{lem:4.1}, we have $|\bar{b}_s(y)| \le C(G(y) + P_{a'}(y))$. Start with the basic weight integral in all dimensions $d \ge 3$:
\begin{equation}\tag{D.2}\label{eq:5.2}
\begin{aligned}
\int_0^\beta \sum_{r_y \le 4R} \bigl(W(y) + W_a(y)\bigr)\bigl(G(y) + P_{a'}(y)\bigr)\, ds
&\le C \beta^{(1 - d)/2}(1 + \log \beta) \\
&\le C \beta^{-1}(1 + \log \beta).
\end{aligned}
\end{equation}
To prove \eqref{eq:5.2}, sum over radial shells in $\mathbb{Z}^d$:
\[
\sum_{r_y \le 4R} W(y) G(y)
\le C \beta^{-2} \left(D_*^{3 - d} + \int_0^{4R} \frac{r^{d - 1}}{(D_* + r)^{2d - 3}}\, dr\right)
\le C \beta^{-(d+1)/2}(1 + \log \beta).
\]
The radial integral is $O(\log \beta)$ at $d = 3$ and $O(D_*^{3 - d}) = O(\beta^{(3 - d)/2})$ for $d \ge 4$, so integrating over $s \in [0, \beta]$ contributes $C \beta^{(1 - d)/2}(1 + \log \beta)$.

For the cross terms, split the time interval at $\beta/2$. When $s \le \beta/2$, Lemma~\ref{lem:4.1} gives $P_{a'} \le C G$. Combining $\sup G = \beta^{-1} D_*^{2 - d} = \lambda \le \beta^{-3/2}$ with $\|W_a\|_1 \le C/a$ gives
\[
\sum_{r_y \le 4R} W_a(y) G(y) \le C \frac{\lambda}{a},
\qquad
\int_0^{\beta/2} \frac{\lambda}{\sqrt{1 + s}}\, ds \le C \lambda \sqrt{\beta} = C \beta^{(1 - d)/2}.
\]
When $s \ge \beta/2$, Lemma~\ref{lem:4.1} gives $W_a \le C W$. Combining $\sup W = \beta^{-1} D_*^{1 - d} = \beta^{-(d+1)/2} \le \beta^{-2}$ with $\|P_{a'}\|_1 \le C$ gives
\[
\sum_{r_y \le 4R} W(y) P_{a'}(y) \le C \beta^{-(d+1)/2},
\qquad
\int_{\beta/2}^\beta \beta^{-(d+1)/2}\, ds \le C \beta^{(1 - d)/2}.
\]
Together these estimates prove \eqref{eq:5.2}, with an extra saving $\beta^{-(d - 3)/2}$ whenever $d \ge 4$.

Consider first the blocks contained in $[\beta^{1/4}, \beta - \beta^{1/4}]$. On every such block we have
\[
a, a' \ge \beta^{1/8} \gg L_{\mathrm{blk}},
\]
so the weights $W, W_a, G, P_{a'}$ stay comparable throughout the block and over spatial distances $C L_{\mathrm{blk}}$. At the block's deterministic initial slice, Proposition~\ref{prop:3.5} bounds the probability of an obstacle at a prescribed slot by $C\lambda$. A union bound over the $O(L_{\mathrm{blk}}^d)$ slots within distance $c_2 L_{\mathrm{blk}}$ controls the non-isolation probability:
\begin{equation}\tag{D.3}\label{eq:5.3}
\nu\bigl(\text{prescribed slot is an obstacle and is not isolated}\bigr)
\le C L_{\mathrm{blk}}^d \lambda^2.
\end{equation}

For a nonisolated strand starting over $y$, Lemma~\ref{lem:4.2}(2) bounds its pairing against $\bar{b}_s$ by
\[
C L_{\mathrm{blk}}\bigl(W(y) + W_a(y)\bigr)\bigl(G(y) + P_{a'}(y)\bigr).
\]
For an isolated strand, subtract from $\bar{b}_s$ its constant value at the strand's initial site and time. The constant pairs against the signed source bound $C L_{\mathrm{blk}}^{3/4}(W + W_a)(y)$ of \eqref{eq:4.14}. Across the block, the variation of $\bar{b}_s$ is bounded using $W \le G/D_*$ and $W_{a'} = P_{a'}/a' \le \beta^{-1/8} P_{a'}$ by
\[
C L_{\mathrm{blk}}\bigl(W(y) + W_{a'}(y)\bigr)
\le C L_{\mathrm{blk}} \beta^{-1/8}\bigl(G(y) + P_{a'}(y)\bigr).
\]
Take expectations under $\nu$ and sum over blocks of length $\asymp L_{\mathrm{blk}}$. Applying \eqref{eq:5.2} bounds all interior blocks by
\begin{equation}\tag{D.4}\label{eq:5.4}
\begin{aligned}
H_\beta \beta^{-1} &\Bigl[L_{\mathrm{blk}}^d \lambda^2 + \lambda \bigl(L_{\mathrm{blk}}^{-1/4} + L_{\mathrm{blk}} \beta^{-1/8}\bigr)\Bigr] \\
&= H_\beta \frac{\lambda}{\beta} \Bigl[L_{\mathrm{blk}}^d \lambda + L_{\mathrm{blk}}^{-1/4} + L_{\mathrm{blk}} \beta^{-1/8}\Bigr].
\end{aligned}
\end{equation}
Check the three bracketed powers:
\[
L_{\mathrm{blk}}^d \lambda = \beta^{1/100 - d/2} \ll 1,
\qquad
L_{\mathrm{blk}}^{-1/4} = \beta^{-\delta/4},
\qquad
L_{\mathrm{blk}} \beta^{-1/8} = \beta^{1/(100d) - 1/8} \ll \beta^{-\delta/4}.
\]
The right-hand side of \eqref{eq:5.4} is therefore bounded by $C (\lambda/\beta) \beta^{-\delta/8}$.

The remaining blocks lie within $2\beta^{1/4}$ of $0$ or $\beta$. Apply the bin total variation bound of Lemma~\ref{lem:4.2}(3) without cancellation together with the one-point snapshot bound $C\lambda$. Their expected contribution is at most $H_\beta \lambda$ times the integral \eqref{eq:5.2} restricted to $[0, 2\beta^{1/4}] \cup [\beta - 2\beta^{1/4}, \beta]$, which gives
\begin{equation}\tag{D.5}\label{eq:5.5}
\begin{aligned}
H_\beta \lambda \left[\beta^{1/4} \beta^{-(d+1)/2} + \lambda \int_0^{2\beta^{1/4}} (1 + s)^{-1/2}\, ds\right]
&\le H_\beta \lambda \bigl(\beta^{-7/4} + \beta^{-11/8}\bigr) \\
&= H_\beta \frac{\lambda}{\beta}\bigl(\beta^{-3/4} + \beta^{-3/8}\bigr).
\end{aligned}
\end{equation}
Here we used $\beta^{-(d+1)/2} \le \beta^{-2}$ and $\lambda \le \beta^{-3/2}$; in dimensions $d \ge 4$ an extra factor $\beta^{-(d - 3)/2}$ is available.

On the cutoff annulus $R/3 \le r_y \le 2R$, there are $O(R^d)$ sites, $|\gamma_s| \le C b_* = C\beta^{-1} R^{-d}$ by \eqref{eq:4.12}, and $|\bar{b}_s| \le C \beta^{-1} R^{2 - d}$. The cutoff pairing therefore satisfies
\begin{equation}\tag{D.6}\label{eq:5.6}
\begin{aligned}
\left|\int_0^\beta \langle \gamma_s|_{H_s}, \bar{b}_s \rangle\, ds\right|
&\le C \beta R^d b_* \bigl(\beta^{-1} R^{2 - d}\bigr)
= C \beta^{-1} R^{2 - d} \\
&= C \frac{\lambda}{\beta} \beta^{3 - d - (d - 2)\delta/4}
\le C \frac{\lambda}{\beta} \beta^{-\delta/4},
\end{aligned}
\end{equation}
because $(3/2 + \delta/4)(d - 2) - d/2 = (d - 3) + (d - 2)\delta/4 \ge \delta/4$ for all $d \ge 3$.

\subsection{Box moments and dimension-3 reduction for the double pairing}\label{subsec:5.2}

To estimate the second integral in \eqref{eq:4.17}, we generalize the two-slice box moment method of \cite[Lemma~7.2]{Ope26c} to all dimensions $d \ge 3$.

\begin{lemma}[Box moment bounds for $d \ge 3$]\label{lem:5.2}
Partition $\mathbb{Z}^d$ into cubes $Q$ of side comparable to $F \ge 1$. For any deterministic slice with obstacle slots $\mathcal{O}$ and any deterministic finitely supported nonnegative site weight $w$, set $A_Q := \sum_{(y, b) \in \mathcal{O},\, y \in Q} w(y)$. Then under $\nu$,
\begin{equation}\tag{D.7}\label{eq:5.7}
\left(\mathbb{E}_\nu \sum_Q A_Q^2\right)^{1/2}
\le C \left[\sqrt{\lambda}\, \|w\|_2 + \lambda \left(\sum_Q \Bigl(\sum_{y \in Q} w(y)\Bigr)^2\right)^{1/2}\right].
\end{equation}
For two such sums at different deterministic slices, the expected sum of products over anchor pairs at physical distance at most $CF$ is bounded by a constant times the product of their respective right-hand sides in \eqref{eq:5.7}. Specialized to $w = W_a$ and $w = W$ restricted to $B_{4R}(x)$, the right-hand side of \eqref{eq:5.7} is bounded respectively by
\begin{equation}\tag{D.8}\label{eq:5.8}
\mathcal{J}(a) := C \bigl[\sqrt{\lambda}\, a^{-1 - d/2} + \lambda a^{-1}\bigr],
\qquad
B(F) := C \bigl[\sqrt{\lambda}\, \beta^{-1} D_*^{1 - d/2} + \lambda \beta^{-1} F\bigr],
\end{equation}
and summing $\mathcal{J}$ over the bins of either traversal gives
\begin{equation}\tag{D.9}\label{eq:5.9}
\sum_{\mathrm{bins}} \mathcal{J}\bigl(\sqrt{1 + s_{\mathrm{bin}}}\bigr) \le C \sqrt{\lambda}.
\end{equation}
\end{lemma}

\begin{proof}
Expand $\sum_Q A_Q^2$ and apply Proposition~\ref{prop:3.5}, which holds for $2 \le 2d$ and averages over the random pins into $\nu$. The one-point bound $C\lambda$ controls diagonal terms and the two-point bound $C\lambda^2$ controls distinct-slot pairs:
\[
\mathbb{E}_\nu \sum_Q A_Q^2
\le C \lambda \sum_y w(y)^2 + C \lambda^2 \sum_Q \Bigl(\sum_{y \in Q} w(y)\Bigr)^2.
\]
Taking square roots gives the first bound. The two-slice pairing bound follows by Cauchy--Schwarz across cubes together with the bounded number of relative cube offsets, as in \cite[Lemma~7.2]{Ope26c}.

Take $w = W_a$. Radial summation in $\mathbb{Z}^d$ gives
\[
\|W_a\|_2^2 \le C a^{-2d - 2} \cdot a^d = C a^{-d - 2},
\qquad
\|W_a\|_1 \le C a^{-d - 1} \cdot a^d = C a^{-1}.
\]
Bounding the squared box sum by $\|W_a\|_1^2$ produces $\mathcal{J}(a)$. Next sum over bins of length in $[1, 3]$. Because $1/2 + d/4 \ge 5/4 > 1$ and $(1 - d)/2 \le -d/4 - 1/4$ for all $d \ge 3$,
\[
\sum_{n = 0}^\infty (1 + n)^{-1/2 - d/4} \le C,
\qquad
\lambda \sum_{n = 0}^\beta (1 + n)^{-1/2}
\le C \lambda \sqrt{\beta}
= C \beta^{(1 - d)/2}
\le C \sqrt{\lambda}.
\]
Combining these two sums proves \eqref{eq:5.9}.

Now take $w = W$. Radial shells give the convergent $\ell^2$ estimate
\[
\|W\|_2^2
\le C \beta^{-2} \left(D_*^{2 - d} + \int_0^\infty r^{d - 1}(D_* + r)^{2 - 2d}\, dr\right)
= C \beta^{-2} D_*^{2 - d}.
\]
Using $W(y) \le \beta^{-1}(1 + r_y)^{1 - d}$, each of the $O(1)$ central cubes within $CF$ of $x$ has weight sum at most $C F / \beta$. In the $j$-th cube shell, where $r_y \asymp j F$ with $j \ge 1$, there are $O(j^{d - 1})$ cubes and each satisfies
\[
\sum_{y \in Q} W(y) \le C \beta^{-1} F^d (j F)^{1 - d} = C \frac{F}{\beta}\, j^{1 - d}.
\]
Squaring and summing over all cubes gives
\begin{equation}\tag{D.10}\label{eq:5.10}
\begin{aligned}
\sum_Q \Bigl(\sum_{y \in Q} W(y)\Bigr)^2
&\le C \frac{F^2}{\beta^2} \left(1 + \sum_{j = 1}^\infty j^{d - 1} j^{2 - 2d}\right) \\
&= C \frac{F^2}{\beta^2} \left(1 + \sum_{j = 1}^\infty j^{1 - d}\right)
\le C \beta^{-2} F^2,
\end{aligned}
\end{equation}
since $1 - d \le -2$ for all $d \ge 3$. Taking square roots gives $B(F)$ in \eqref{eq:5.8}.
\end{proof}

First dispose of double pairings that involve the cutoff background $\gamma_s$. Because $3d/2 > d/2 + 1$, two background sources cost at most
\[
C \beta^2 b_*^2 R^d = C R^{-d} \ll \frac{\lambda}{\beta}.
\]
For one background source paired with the obstacle collection, use $\sum_{r_y \le 4R} W(y) \le C \beta^{-1} R$ and $\sum_{\mathrm{bins}} \|W_a\|_1 \le C D_*$:
\[
C \beta b_*\, \mathbb{E}_\nu\Bigl[1_{\mathcal{G}} \int \|s_{\mathrm{obs}}^\pm\|_1\Bigr]
\le H_\beta R^{-d} \lambda (R + D_*)
\le H_\beta \frac{\lambda}{\beta}\, \beta R^{1 - d}.
\]
Since $\beta R^{1 - d} \le \beta R^{-2} \ll 1$, this contribution is negligible compared with $\lambda/\beta$.

Now consider pairs of obstacle sources, grouped by dyadic time separation $1 + t - s \asymp T \in \{1, 2, 4, \dots\}$ up to $C\beta$, with $O(T)$ partner bins for each first bin at scale $T$. Localize each intervening propagator to $B_{R_*}(x)$ and restrict anchor pairs (the anchor of a strand is its site at the start of the bin) to physical separation at most
\[
F = F(T) := C\bigl(1 + T / L_{\mathrm{blk}}\bigr) L_{\mathrm{blk}}^{3/4}.
\]
By Lemma~\ref{lem:3.9} and the polynomial total-variation bound on $\mathcal{G}$, the discarded tail incurs a rapidly small aggregate error. By Lemma~\ref{lem:3.8}, every entry of the localized propagator at scale $T$ is at most $C T^{-d/2} \le C T^{-3/2}$.

Set $\lambda_3 := \beta^{-3/2}$, and write the $d = 3$ expressions in \eqref{eq:5.8} as
\[
\mathcal{J}_3(a) := C\bigl[\sqrt{\lambda_3}\, a^{-5/2} + \lambda_3 a^{-1}\bigr],
\qquad
B_3(F) := C\bigl[\sqrt{\lambda_3}\,\beta^{-1} D_*^{-1/2} + \lambda_3 \beta^{-1} F\bigr].
\]
Because $a \ge 1$, $D_* \ge 1$, $d \ge 3$, and $\lambda \le \lambda_3$, we have termwise
\begin{equation}\tag{D.11}\label{eq:5.11}
\mathcal{J}(a) \le \sqrt{\frac{\lambda}{\lambda_3}}\, \mathcal{J}_3(a),
\qquad
B(F) \le \sqrt{\frac{\lambda}{\lambda_3}}\, B_3(F),
\qquad
\frac{\lambda}{\lambda_3} \beta^{-5/2} = \frac{\lambda}{\beta}.
\end{equation}
Every dyadic bound of \cite[(7.12)--(7.15)]{Ope26c} therefore gains at least the factor $\lambda/\lambda_3$ over dimension three:
\begin{enumerate}
\item \emph{Two smooth weights.} There are $O(\beta)$ first bins and $O(T)$ partners, so scale $T$ costs at most $H_\beta \beta T \cdot T^{-d/2} B(F)^2 \le H_\beta (\lambda/\lambda_3) \beta T^{-1/2} B_3(F)^2$. Since $F^2 \le C(L_{\mathrm{blk}}^{3/2} + T^2 L_{\mathrm{blk}}^{-1/2})$, dyadic summation over $T \le C\beta$ gives
\begin{equation}\tag{D.12}\label{eq:5.12}
\begin{aligned}
H_\beta \frac{\lambda}{\lambda_3}&\bigl(\beta^{-3} + \beta^{-4} L_{\mathrm{blk}}^{3/2} + \beta^{-5/2} L_{\mathrm{blk}}^{-1/2}\bigr) \\
&= H_\beta \frac{\lambda}{\beta}\bigl(\beta^{-1/2} + \beta^{-3/2} L_{\mathrm{blk}}^{3/2} + L_{\mathrm{blk}}^{-1/2}\bigr).
\end{aligned}
\end{equation}
\item \emph{One smooth and one point weight.} Summing the point weight over its bins via \eqref{eq:5.9} gives $C\sqrt{\lambda} = C \sqrt{\lambda/\lambda_3}\sqrt{\lambda_3}$. Each bin has $O(T)$ smooth partners, so scale $T$ contributes at most $H_\beta T^{-1/2} \sqrt{\lambda} B(F) \le H_\beta (\lambda/\lambda_3) T^{-1/2} \sqrt{\lambda_3} B_3(F)$. Summing dyadically over $T \le C\beta$ produces
\begin{equation}\tag{D.13}\label{eq:5.13}
H_\beta \frac{\lambda}{\lambda_3}\bigl(\beta^{-11/4} + \beta^{-13/4} L_{\mathrm{blk}}^{3/4} + \beta^{-11/4} L_{\mathrm{blk}}^{-1/4}\bigr)
\le H_\beta \frac{\lambda}{\beta} \beta^{-1/4}.
\end{equation}
\item \emph{Two point weights.} If $t - s \le \beta/2$, then $s + (\beta - t) \ge \beta/2$. At least one elapsed time is then at least $\beta/4$, so Lemma~\ref{lem:4.1} bounds its point weight by $C W$ and this regime reduces to \eqref{eq:5.13}. For $t - s > \beta/2$, the propagator entry bound is $C\beta^{-d/2} = C\lambda$. Applying Lemma~\ref{lem:5.2} with a single box together with \eqref{eq:5.9} gives
\begin{equation}\tag{D.14}\label{eq:5.14}
H_\beta \lambda \Bigl(\sum_{\mathrm{bins}} \mathcal{J}(a)\Bigr)^2
\le H_\beta \lambda^2
= H_\beta \frac{\lambda}{\beta} \beta^{1 - d/2}
\le H_\beta \frac{\lambda}{\beta} \beta^{-1/2}.
\end{equation}
\end{enumerate}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:5.1}]
Collect the single-source bounds \eqref{eq:5.4}, \eqref{eq:5.5}, and \eqref{eq:5.6}. Every power margin relative to $\lambda/\beta$ obeys
\[
\max\bigl\{L_{\mathrm{blk}}^d \lambda,\, L_{\mathrm{blk}}^{-1/4},\, L_{\mathrm{blk}} \beta^{-1/8},\, \beta^{-3/8},\, \beta^{-\delta/4}\bigr\}
\le \beta^{-\delta/4},
\]
and therefore the single-source expectation satisfies
\[
\mathbb{E}_\nu\Bigl[1_{\mathcal{G}} \Bigl|\int \langle s^+(ds), \bar{b}_s \rangle\Bigr|\Bigr]
\le H_\beta \frac{\lambda}{\beta} \beta^{-\delta/4}.
\]
Similarly, in the double-source bounds \eqref{eq:5.12}, \eqref{eq:5.13}, and \eqref{eq:5.14}, together with the background pairings $R^{-d}$ and $H_\beta (\lambda/\beta)\beta R^{1-d}$, every power margin obeys
\[
\max\bigl\{\beta^{-1/2},\, \beta^{-3/2} L_{\mathrm{blk}}^{3/2},\, L_{\mathrm{blk}}^{-1/2},\, \beta^{-1/4},\, \beta R^{1 - d}\bigr\}
\le \beta^{-\delta/4},
\]
so the double-source expectation satisfies
\[
\mathbb{E}_\nu\Bigl[1_{\mathcal{G}} \Bigl|\iint_{s \prec t} \langle T_{t, s} s^+(ds), s^-(dt) \rangle\Bigr|\Bigr]
\le H_\beta \frac{\lambda}{\beta} \beta^{-\delta/4}.
\]
Absorb the polylogarithmic factor $H_\beta$ into $\beta^{-\delta/8}$ for large $\beta$ and restore the overall factor $z$ from \eqref{eq:4.17}:
\[
\mathbb{E}_\nu\bigl[1_{\mathcal{G}} |\langle \mu_+^{(z)}, h_* \rangle|\bigr]
\le z H_\beta \frac{\lambda}{\beta} \beta^{-\delta/4}
\le C z \frac{\lambda}{\beta} \beta^{-\delta/8}
= C z \beta^{-(d + 2)/2 - \delta/8},
\]
which proves \eqref{eq:5.1}.
\end{proof}

\section{The Dual Energy Estimate and Pointwise Return Asymptotic}\label{sec:6}

We now prove the dual energy bound for $\mu_+^{(z)}$ and $\mu_-^{(z)}$ required by Lemma~\ref{lem:4.4}, and then deduce the uniform pointwise comparison for $d_{D_0, z}(i)$.

\subsection{Contraction transfer and weighted flow pairing}\label{subsec:6.1}

Because \eqref{eq:4.16} factors $z$ out as a scalar, we can propagate terminal test vectors by the \emph{undamped} suffix kernels. This preserves exact counting-mass conservation inside local balls in $\Lambda^\circ$, and we then transfer the undamped energy $e_1(y) := \langle y, (I - U) y \rangle$ back to $e_z(y) = \langle y, (I - z U) y \rangle$ at a universal factor of $2$.

\begin{lemma}[Contraction transfer and weighted flow pairing]\label{lem:6.1}
For every exposure, every $z \in [0, 1]$, and every real cut vector $y$ vanishing on $D_0$,
\begin{equation}\tag{E.1}\label{eq:6.1}
e_1(y) \le 2 e_z(y).
\end{equation}
In addition, at any fixed slice $t$, if $F$ is a finite-energy flow on the full available-slot graph $H_t$ with divergence $\varrho$ and $Y$ is any finitely supported real function on $H_t$, extended by zero on $D_0$ and outside $\Lambda$, then
\begin{equation}\tag{E.2}\label{eq:6.2}
|\langle \varrho, Y \rangle|
= \left|\sum_{e \in E(H_t)} F(e)\bigl(Y(e_-) - Y(e_+)\bigr)\right|
\le \sqrt{c_{\min}^{-1}\, \|F\|_2^2\, D_t(Y)}.
\end{equation}
\end{lemma}

\begin{proof}
Since $U$ is doubly substochastic, it contracts $\ell^2$. For every $z \in [0, 1]$, we therefore have
\[
|\langle y, U y \rangle| \le \|y\|_2^2, \qquad |1 - 2z| \le 1.
\]
Expand the difference $2 e_z(y) - e_1(y)$ directly:
\[
\begin{aligned}
2 e_z(y) - e_1(y)
&= 2\langle y, (I - zU)y \rangle - \langle y, (I - U)y \rangle \\
&= \|y\|_2^2 + (1 - 2z)\langle y, U y \rangle
\ge \bigl(1 - |1 - 2z|\bigr) \|y\|_2^2 \ge 0,
\end{aligned}
\]
which proves \eqref{eq:6.1}.

For \eqref{eq:6.2}, note that $Y$ has finite support and no interaction bond joins $\Lambda^\circ$ directly to $\mathbb{Z}^d \setminus \Lambda$. Summation by parts carries no boundary term and gives
\[
\langle \varrho, Y \rangle = \sum_{e \in E(H_t)} F(e)\bigl(Y(e_-) - Y(e_+)\bigr).
\]
By Cauchy--Schwarz on $E(H_t)$,
\[
|\langle \varrho, Y \rangle|^2
\le \|F\|_2^2 \sum_{e \in E(H_t)} \bigl(Y(e_-) - Y(e_+)\bigr)^2.
\]
Since $c_e \ge c_{\min}$ on every edge by \eqref{eq:3.2},
\[
\sum_{e \in E(H_t)} \bigl(Y(e_-) - Y(e_+)\bigr)^2
\le c_{\min}^{-1} \sum_{e \in E(H_t)} c_e \bigl(Y(e_-) - Y(e_+)\bigr)^2
= c_{\min}^{-1} D_t(Y).
\]
Taking square roots finishes the proof.
\end{proof}

\subsection{One-block flows, dyadic shell summation, and successor averaging}\label{subsec:6.2}

Fix one traversal direction, either $U_d = U$ or $U_d = U^*$, and work with the \emph{undamped} residuals $\widetilde{\mu}_{d, z}$ and undamped actual propagators $T_{t, s}$, extended periodically when $t > \beta$. Following \cite[Section~8.1]{Ope26c}, split the sources into two collections: the first consists of all cutoff sources, all smooth-profile obstacle sources, and all point-profile obstacle sources on $[\beta/2, \beta]$, while the second consists of early point-profile obstacle sources on $[0, \beta/2)$. Let $I_1, \dots, I_n$ be the directed blocks, with
\[
n \le C \frac{\beta}{L_{\mathrm{blk}}}.
\]
For each block $I_j$, let $A_j$ be the obstacle slots at its starting slice with sites $y_\alpha \in B_{4R}(x)$, and set
\[
\theta_\alpha := \begin{cases}
L_{\mathrm{blk}}^{-1/4}, & \text{if strand $\alpha$ is isolated in $I_j$}, \\
1, & \text{otherwise}.
\end{cases}
\]
Define the snapshot sums
\begin{equation}\tag{E.3}\label{eq:6.3}
Q_j := \sum_{\alpha \in A_j} W(y_\alpha)^2,
\qquad
C_j := \sum_{\alpha, \alpha' \in A_j} \frac{\theta_\alpha \theta_{\alpha'} W(y_\alpha) W(y_{\alpha'})}{\bigl(1 + |y_\alpha - y_{\alpha'}|_\infty\bigr)^{d - 2}}.
\end{equation}

\begin{lemma}[One-block flows and terminal cut bound for $d \ge 3$]\label{lem:6.2}
On $\mathcal{G}$, fix a block $I_j$ and propagate its first-collection sources undamped to a fully regular slice $t \in I_{j+1}$, where $I_{n+1} := \beta + I_1$ in a copied period. Their propagated signed mass differs in counting $\ell^1$ norm by a rapidly small amount from a localized mass $\varrho_j(t)$ supported in $B_{6R}(x)$ that is the divergence of a flow on $H_t$ of squared $\ell^2$ norm at most
\begin{equation}\tag{E.4}\label{eq:6.4}
F_j := C \bigl[L_{\mathrm{blk}}^{d + 3} Q_j + L_{\mathrm{blk}}^2 C_j + L_{\mathrm{blk}}^2 b_*^2 R^{d + 2}\bigr].
\end{equation}
Propagating the final block $I_n$ only to the terminal cut $\beta$ produces a mass differing in $\ell^1$ by a rapidly small amount from $m_{\mathrm{loc}}$ satisfying
\begin{equation}\tag{E.5}\label{eq:6.5}
\|m_{\mathrm{loc}}\|_2^2 \le K_n := C L_{\mathrm{blk}}^{d + 2} \bigl(Q_n + b_*^2 R^d\bigr).
\end{equation}
Averaging over the exposure mixture $\nu$ gives
\begin{equation}\tag{E.6}\label{eq:6.6}
\begin{aligned}
\mathbb{E}_\nu\Bigl[1_{\mathcal{G}} \sum_{j = 1}^n \frac{F_j}{L_{\mathrm{blk}}}\Bigr]
&\le C \Bigl[L_{\mathrm{blk}}^{d + 1} \beta^{-d}
+ \bigl(L_{\mathrm{blk}}^{-1/2} \lambda^2 + L_{\mathrm{blk}}^d \lambda^3\bigr) \beta^{-1} R
+ \beta^{-1} R^{2 - d}\Bigr],
\end{aligned}
\end{equation}
\begin{equation}\tag{E.7}\label{eq:6.7}
\mathbb{E}_\nu\bigl[1_{\mathcal{G}} K_n\bigr]
\le C L_{\mathrm{blk}}^{d + 2}\bigl(\beta^{-d - 1} + \beta^{-2} R^{-d}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:4.2}(2), every strand $\alpha \in A_j$ has its sources within physical distance $C L_{\mathrm{blk}}$ of $y_\alpha$ and total variation at most
\[
C L_{\mathrm{blk}} W(y_\alpha).
\]
Localize the undamped propagation over elapsed time at most $4 L_{\mathrm{blk}}$ to $B_{C L_{\mathrm{blk}}}(y_\alpha) \subset \Lambda^\circ$, and likewise around each cutoff injection site; by Lemma~\ref{lem:3.9}, this incurs a rapidly small $\ell^1$ error. Inside $\Lambda^\circ$, the undamped flow conserves counting mass up to first exit, with exit loss bounded by a rapidly small multiple of the initial variation as in \cite[p.~28]{Ope26c}. The localized net mass $q_\alpha$ of strand $\alpha$ thus matches its signed source sum up to a rapidly small fraction of $L_{\mathrm{blk}} W(y_\alpha)$, so \eqref{eq:4.14} gives
\[
|q_\alpha| \le C L_{\mathrm{blk}} \theta_\alpha W(y_\alpha).
\]

At the fully regular slice $t \in I_{j+1}$, choose an available representative slot $a_\alpha$ within bounded distance of $y_\alpha$ via Lemma~\ref{lem:3.3}(1). By Lemma~\ref{lem:3.3}(2), every slot carrying localized mass from strand $\alpha$ across all cosets connects to $a_\alpha$ by a simple slot path in $H_t$ of length and displacement at most $C L_{\mathrm{blk}}$. Routing this localized mass along those paths produces a local flow $F_\alpha^{\mathrm{loc}}$ whose divergence equals that mass minus $q_\alpha 1_{\{a_\alpha\}}$, with squared $\ell^2$ norm
\[
\|F_\alpha^{\mathrm{loc}}\|_2^2 \le C L_{\mathrm{blk}} \bigl(L_{\mathrm{blk}} W(y_\alpha)\bigr)^2 = C L_{\mathrm{blk}}^3 W(y_\alpha)^2.
\]
At most $C L_{\mathrm{blk}}^d$ starting slots within distance $C L_{\mathrm{blk}}$ of any edge can contribute to that edge, so Cauchy--Schwarz gives
\[
\Bigl\|\sum_{\alpha \in A_j} F_\alpha^{\mathrm{loc}}\Bigr\|_2^2 \le C L_{\mathrm{blk}}^{d + 3} Q_j.
\]

Next send each net mass $q_\alpha$ to infinity along the coset unit flow $F_{a_\alpha}$ of Lemma~\ref{lem:3.10}. By \eqref{eq:3.25}, the superposed net-mass flow satisfies
\[
\Bigl\|\sum_{\alpha \in A_j} q_\alpha F_{a_\alpha}\Bigr\|_2^2 \le C L_{\mathrm{blk}}^2 C_j.
\]
For the cutoff sources, each of the $O(R^d)$ annulus injection sites contributes total variation at most $C L_{\mathrm{blk}} b_*$. Route their localized descendants directly to infinity via Lemma~\ref{lem:3.10}. Near pairs contribute $O(R^d L_{\mathrm{blk}}^d)$ with constant overlap, while far pairs satisfy
\[
\sum_{|y|, |y'| \le C R} \bigl(1 + |y - y'|_\infty\bigr)^{2 - d}
\le C R^d \sum_{r \le C R} r^{d - 1} r^{2 - d}
\le C R^{d + 2}.
\]
Since $L_{\mathrm{blk}}^d \ll R^2$, we have $R^d L_{\mathrm{blk}}^d \le R^{d + 2}$, so the cutoff flow squared norm is at most
\[
C L_{\mathrm{blk}}^2 b_*^2 R^{d + 2}.
\]
Summing the three flows proves \eqref{eq:6.4}. At the terminal cut, each strand has localized $\ell^2$ norm at most $C L_{\mathrm{blk}} W(y_\alpha)$ and each cutoff site at most $C L_{\mathrm{blk}} b_*$. Because at most $C L_{\mathrm{blk}}^d$ localized supports overlap at any slot, Cauchy--Schwarz gives \eqref{eq:6.5}.

Turn to expectations under $\nu$. The shell sum $\sum_{|y - x|_\infty \le 4R} W(y)^2 \le C \beta^{-2} D_*^{2 - d}$ gives
\begin{equation}\tag{E.8}\label{eq:6.8}
\mathbb{E}_\nu[Q_j] \le C \lambda \beta^{-2} D_*^{2 - d} = C \beta^{-d - 1}.
\end{equation}
We next verify the anchor-ball convolution bound for all $d \ge 3$:
\begin{equation}\tag{E.9}\label{eq:6.9}
S_d := \sum_{|y - x|_\infty,\, |y' - x|_\infty \le 4R} \frac{W(y) W(y')}{\bigl(1 + |y - y'|_\infty\bigr)^{d - 2}}
\le C \beta^{-2} R.
\end{equation}
Enlarge $W(y)$ to $\beta^{-1}(1 + r_y)^{1 - d}$ and decompose $1 + r_y \in [a, 2a)$ and $1 + r_{y'} \in [b, 2b)$ into dyadic shells with $1 \le a \le b \le 8R$. For comparable or adjacent shells, where $b/4 < a \le b$, there are $O(b^d)$ sites $y$ in shell $a$. For each such $y$, the sum over shell $b$ obeys
\[
\sum_{1 + r_{y'} \in [b, 2b)} \bigl(1 + |y - y'|_\infty\bigr)^{2 - d}
\le C \sum_{r \le 4b} r
\le C b^2,
\]
and multiplying by $O(b^d)$ and $\beta^{-2} b^{2 - 2d}$ produces $C \beta^{-2} b^{4 - d}$. For separated shells with $a \le b/4$, we have $|y - y'|_\infty \ge b/2 - 1 \gtrsim b$, and the individual shell sums satisfy
\[
\sum_{1 + r_y \in [a, 2a)} W(y) \le C \beta^{-1} a,
\qquad
\sum_{1 + r_{y'} \in [b, 2b)} W(y') \le C \beta^{-1} b.
\]
Multiplying by $C b^{2 - d}$ produces $C \beta^{-2} a b^{3 - d}$, whose dyadic sum over $a \le b/4$ is again $C \beta^{-2} b^{4 - d}$. Summing $b^{4 - d}$ over dyadic $b \le 8R$ gives
\[
\sum_{\substack{1 \le b \le 8R \\ b \text{ dyadic}}} \beta^{-2} b^{4 - d}
\le C \beta^{-2} R,
\]
since the sum is $C \beta^{-2} R$ at $d = 3$, $C \beta^{-2} \log R \le C \beta^{-2} R$ at $d = 4$, and $C \beta^{-2} \le C \beta^{-2} R$ for $d \ge 5$. This proves \eqref{eq:6.9} across all $d \ge 3$.

We now compute $\mathbb{E}_\nu[L_{\mathrm{blk}}^2 C_j]$. Fix $C_\circ > 2 c_2$ and consider first close pairs with $|y_\alpha - y_{\alpha'}|_\infty \le C_\circ L_{\mathrm{blk}}$. For each occupied anchor $\alpha \in A_j$, at most $C L_{\mathrm{blk}}^d$ anchors $\alpha' \in A_j$ lie within distance $C_\circ L_{\mathrm{blk}}$ of $y_\alpha$, with $\alpha' = \alpha$ included. Since $L_{\mathrm{blk}} = o(D_*)$, each obeys
\[
W(y_{\alpha'}) \le C W(y_\alpha).
\]
Bound both $\theta$ factors and the inverse-distance factor by $1$ to get
\[
L_{\mathrm{blk}}^2 \sum_{\substack{\alpha, \alpha' \in A_j \\ |y_\alpha - y_{\alpha'}|_\infty \le C_\circ L_{\mathrm{blk}}}} \frac{\theta_\alpha \theta_{\alpha'} W(y_\alpha) W(y_{\alpha'})}{\bigl(1 + |y_\alpha - y_{\alpha'}|_\infty\bigr)^{d - 2}}
\le C L_{\mathrm{blk}}^{d + 2} Q_j.
\]
By \eqref{eq:6.8}, the close-pair expectation is at most
\[
C L_{\mathrm{blk}}^{d + 2} \beta^{-d - 1},
\]
which is absorbed into the local-flow contribution.

Now consider separated pairs with $|y_\alpha - y_{\alpha'}|_\infty > C_\circ L_{\mathrm{blk}}$. When both anchors are isolated, their two-point snapshot probability is at most $C\lambda^2$ and $\theta_\alpha \theta_{\alpha'} = L_{\mathrm{blk}}^{-1/2}$; their combined weight per ordered site pair is at most
\[
C L_{\mathrm{blk}}^{-1/2} \lambda^2.
\]
When at least one anchor is nonisolated, a third obstacle slot lies within $c_2 L_{\mathrm{blk}}$ of it; by the $C_\circ L_{\mathrm{blk}}$ separation, this third slot is distinct from the other anchor. Summing over $C L_{\mathrm{blk}}^d$ positions and applying Proposition~\ref{prop:3.5} with $m = 3 \le 2d$ gives probability at most $C L_{\mathrm{blk}}^d \lambda^3$. The separated-pair expectation is therefore bounded by
\[
C L_{\mathrm{blk}}^2 \bigl(L_{\mathrm{blk}}^{-1/2} \lambda^2 + L_{\mathrm{blk}}^d \lambda^3\bigr) S_d
\le C L_{\mathrm{blk}}^2 \bigl(L_{\mathrm{blk}}^{-1/2} \lambda^2 + L_{\mathrm{blk}}^d \lambda^3\bigr) \beta^{-2} R.
\]
Combine this bound with \eqref{eq:6.8}, \eqref{eq:6.9}, and $b_* = \beta^{-1} R^{-d}$. Summing over $n \le C\beta / L_{\mathrm{blk}}$ blocks scales $\mathbb{E}_\nu[1_{\mathcal{G}} F_j]$ by $\beta / L_{\mathrm{blk}}^2$, and both \eqref{eq:6.6} and \eqref{eq:6.7} follow.
\end{proof}

\subsection{Early point-profile sources and completion of the dual estimate}\label{subsec:6.3}

We now combine the block averaging of Section~\ref{subsec:6.2} with the early point-profile sources on $[0, \beta/2)$ and restore the overall factor $z$.

\begin{proposition}[Uniform dual energy estimate for $d \ge 3$]\label{prop:6.3}
For all sufficiently large $\beta$, uniformly in $\Lambda$, deep interior slots $i = (x, a_0)$ with $B_{50 \kappa_B R_*}(x) \subset \Lambda^\circ$, and $z \in [0, 1]$, there exist nonnegative measurable functions $X_{z, +}, X_{z, -}$ of the exposure and a deterministic rapidly small function $\rho(\beta)$ such that, on $\mathcal{G}$, for every real cut vector $y$ vanishing on $D_0$ with $\|y\|_\infty \le C_0$,
\begin{equation}\tag{E.10}\label{eq:6.10}
|\langle \mu_d^{(z)}, y \rangle| \le X_{z, d} \sqrt{e_z(y)} + C_0 z \rho(\beta),
\qquad d \in \{+, -\},
\end{equation}
with
\begin{equation}\tag{E.11}\label{eq:6.11}
\mathbb{E}_\nu\bigl[1_{\mathcal{G}} (X_{z, +}^2 + X_{z, -}^2)\bigr]
\le C z^2 \frac{\lambda}{\beta} \beta^{-\delta/4}.
\end{equation}
\end{proposition}

\begin{proof}
Work first with the undamped residual $\widetilde{\mu}_{d, z}$ and undamped energy $e_1(y)$. Let $m_j$ denote the terminal mass of the first-collection sources in block $I_j$. For $j < n$, split the pairing $\langle m_j, y \rangle$ at a regular slice $t \in I_{j+1}$ with undamped adjoint suffix $Y_j(t) = T_{\beta, t}^* y$. For the final block $I_n$, write the undamped identity
\begin{equation}\tag{E.12}\label{eq:6.12}
\langle m_n, y \rangle = \langle m_n, y - U_d^* y \rangle + \langle U_d m_n, y \rangle.
\end{equation}
Because $\|y - U_d^* y\|_2^2 \le 2 e_1(y)$, the localized bound \eqref{eq:6.5} controls the first term on the right-hand side by
\[
|\langle m_n, y - U_d^* y \rangle|
\le \|m_{\mathrm{loc}}\|_2 \|y - U_d^* y\|_2 + C_0 \rho(\beta)
\le \sqrt{2 K_n e_1(y)} + C_0 \rho(\beta).
\]
Split the second term at a regular slice $t \in I_{n+1} = \beta + I_1$ with $Y_n(t) = T_{2\beta, t}^* y$. Average each block over the fully regular subset of $I_{j+1}$, which has measure at least $L_{\mathrm{blk}}/2$ by Proposition~\ref{prop:3.7}(2), and apply \eqref{eq:6.2}. By \cite[Lemma~2.2]{Ope26c}, the total Dirichlet energy integral over the disjoint intervals $I_2, \dots, I_n, \beta + I_1$ is at most $2 e_1(y)$. Cauchy--Schwarz in time and across blocks therefore gives
\begin{equation}\tag{E.13}\label{eq:6.13}
\left|\sum_{j = 1}^n \langle m_j, y \rangle\right|
\le C \left(\sum_{j = 1}^n \frac{F_j}{L_{\mathrm{blk}}} + K_n\right)^{1/2} \sqrt{e_1(y)} + C_0 \rho(\beta).
\end{equation}

Next consider the second collection $\mu_d^{\mathrm{early}}$ of point-profile obstacle sources at elapsed times in $[0, \beta/2)$, and let $M$ be their total variation before propagation. By Lemma~\ref{lem:4.2}(3), Minkowski's inequality in $L^2(\nu)$, and \eqref{eq:5.8}--\eqref{eq:5.9},
\begin{equation}\tag{E.14}\label{eq:6.14}
\|1_{\mathcal{G}} M\|_{L^2(\nu)}
\le H_\beta \sum_{\mathrm{bins}} \mathcal{J}\bigl(\sqrt{1 + s_{\mathrm{bin}}}\bigr)
\le H_\beta \sqrt{\lambda},
\qquad \text{so } \mathbb{E}_\nu[1_{\mathcal{G}} M^2] \le H_\beta \lambda.
\end{equation}
Propagate $\mu_d^{\mathrm{early}}$ undamped to a fully regular slice $t$ in a block inside the last quarter $[3\beta/4, \beta]$, so every source travels for elapsed time at least $\beta/4$. Localizing to $B_{6R}(x)$ incurs a rapidly small error by Lemma~\ref{lem:3.9}, and Lemma~\ref{lem:3.8} bounds the maximum kernel entry by $C\beta^{-d/2} = C\lambda$. The localized signed mass $\varrho_t$ is therefore dominated pointwise by a nonnegative mass $\sigma_t$ satisfying
\[
|\varrho_t| \le \sigma_t, \qquad \|\sigma_t\|_1 \le M, \qquad \|\sigma_t\|_\infty \le C M \lambda.
\]
Superpose the unit flows of Lemma~\ref{lem:3.10} and split the separation sum at $D_* = \sqrt{\beta}$. For every slot $a$,
\begin{equation}\tag{E.15}\label{eq:6.15}
\begin{aligned}
\sum_{a'} \frac{\sigma_t(a')}{\bigl(1 + \operatorname{dist}(a, a')\bigr)^{d - 2}}
&\le C M \lambda \sum_{r \le D_*} (1 + r)^{d - 1}(1 + r)^{2 - d} + C M D_*^{2 - d} \\
&\le C M \bigl(\lambda D_*^2 + D_*^{2 - d}\bigr)
= C M D_*^{2 - d},
\end{aligned}
\end{equation}
because $\lambda D_*^2 = \beta^{-d/2} \cdot \beta = \beta^{1 - d/2} = D_*^{2 - d}$. Multiplying this estimate by $\sigma_t(a)$ and summing over $a$ bounds the squared $\ell^2$ norm of the superposed flow by
\[
C \|\sigma_t\|_1 M D_*^{2 - d} \le C M^2 D_*^{2 - d} = C M^2 \beta^{1 - d/2}.
\]
Average \eqref{eq:6.2} over the fully regular subset of the last quarter, which has total length at least $c\beta$. Dividing the squared coefficient by $\beta$ gives
\begin{equation}\tag{E.16}\label{eq:6.16}
|\langle \mu_d^{\mathrm{early}}, y \rangle|
\le C M \sqrt{\lambda}\, \sqrt{e_1(y)} + C_0 \rho(\beta).
\end{equation}

Combine \eqref{eq:6.13} and \eqref{eq:6.16}, restore the overall factor $z$ from \eqref{eq:4.16}, and apply the contraction transfer $e_1(y) \le 2 e_z(y)$ of Lemma~\ref{lem:6.1}. This establishes \eqref{eq:6.10} with
\begin{equation}\tag{E.17}\label{eq:6.17}
X_{z, d}^2 := C z^2 \left(\sum_{j = 1}^n \frac{F_j}{L_{\mathrm{blk}}} + K_n + M^2 \lambda\right).
\end{equation}
Evaluate $\mathbb{E}_\nu[1_{\mathcal{G}} X_{z, d}^2]$ through \eqref{eq:6.6}, \eqref{eq:6.7}, and \eqref{eq:6.14}, and compare each term against $z^2 (\lambda/\beta)$:
\begin{enumerate}
\item $L_{\mathrm{blk}}^{d + 1} \beta^{-d} = (\lambda/\beta) \beta^{(d + 1)/(100d) + 1 - d/2} \le (\lambda/\beta) \beta^{-1/2 + 4/300}$;
\item $L_{\mathrm{blk}}^{-1/2} \lambda^2 \beta^{-1} R = (\lambda/\beta) \beta^{(3 - d)/2 - \delta/4} \le (\lambda/\beta) \beta^{-\delta/4}$, with the sharpest exponent at $d = 3$;
\item $L_{\mathrm{blk}}^d \lambda^3 \beta^{-1} R = (\lambda/\beta) \beta^{3/2 - d + 1/100 + \delta/4} \le (\lambda/\beta) \beta^{-3/2 + 1/100 + \delta/4}$;
\item $\beta^{-1} R^{2 - d} = (\lambda/\beta) \beta^{3 - d - (d - 2)\delta/4} \le (\lambda/\beta) \beta^{-\delta/4}$;
\item $L_{\mathrm{blk}}^{d + 2}(\beta^{-d - 1} + \beta^{-2} R^{-d}) = (\lambda/\beta) L_{\mathrm{blk}}^{d + 2}(\beta^{-d/2} + \beta^{-1 - d - d\delta/4}) \ll (\lambda/\beta) \beta^{-\delta/4}$;
\item $H_\beta \lambda^2 = (\lambda/\beta) H_\beta \beta^{1 - d/2} \le (\lambda/\beta) H_\beta \beta^{-1/2}$.
\end{enumerate}
Every term is bounded by $C (\lambda/\beta) \beta^{-\delta/4}$ for all $d \ge 3$, which proves \eqref{eq:6.11}.
\end{proof}

\subsection{Completion of the uniform pointwise comparison}\label{subsec:6.4}

\begin{proof}[Proof of Theorem~\ref{thm:6.4}]
Apply Proposition~\ref{prop:6.3} with $C_0 = 2$ and set $X_z := \max(X_{z, +}, X_{z, -})$ and $\varepsilon_z := 2 z \rho(\beta)$. Insert Proposition~\ref{prop:5.1}, \eqref{eq:6.11}, and \eqref{eq:3.22} into the averaged capacity criterion \eqref{eq:4.20}:
\[
\begin{aligned}
|r_z - (1 - c_z)|
&\le C z \beta^{-(d + 2)/2 - \delta/8} + C z^2 \beta^{-(d + 2)/2 - \delta/4}
+ 4 z \rho(\beta) + z\,\nu(\mathcal{G}^c) \\
&\le C z \beta^{-(d + 2)/2 - \sigma}.
\end{aligned}
\]
Here we used $z^2 \le z$ together with the tail estimate from \eqref{eq:3.21}:
\[
\nu(\mathcal{G}^c) = O\bigl(\beta^{1 + 5d/3 + 2d/100 - d^2}\bigr) \ll \beta^{-(d + 2)/2 - \sigma}.
\]
This proves the first inequality of \eqref{eq:6.18}.

For the second inequality, recall from Section~\ref{sec:2} that
\[
d_{D_0, z}(i) = \frac{r_z}{1 + r_z},
\qquad
1 - c_z = \frac{v_z(i)}{1 + v_z(i)},
\qquad
\frac{1 - c_z}{1 + (1 - c_z)} = \frac{v_z(i)}{1 + 2 v_z(i)}.
\]
Since the map $u \mapsto u/(1 + u)$ is $1$-Lipschitz on $[0, \infty)$, the triangle inequality gives
\begin{equation}\tag{E.18}\label{eq:6.19}
\begin{aligned}
|d_{D_0, z}(i) - v_z(i)|
&\le \left|\frac{r_z}{1 + r_z} - \frac{1 - c_z}{1 + (1 - c_z)}\right|
+ \left|\frac{v_z(i)}{1 + 2 v_z(i)} - v_z(i)\right| \\
&\le |r_z - (1 - c_z)| + 2 v_z(i)^2.
\end{aligned}
\end{equation}
By \eqref{eq:4.3} and Lemma~\ref{lem:4.1}, we have $0 \le v_z(i) \le C z \lambda = C z \beta^{-d/2}$. Since $d - (d + 2)/2 = d/2 - 1 \ge 1/2 > \sigma$ for every $d \ge 3$,
\[
2 v_z(i)^2 \le C z^2 \beta^{-d} \le C z \beta^{-(d + 2)/2 - \sigma}.
\]
Inserting the first bound of \eqref{eq:6.18} into \eqref{eq:6.19} completes the proof.
\end{proof}

\section{The Spherical Magnetization Law}\label{sec:spherical-law}

We prove Theorem~\ref{thm:1.4}. Fix a finite, sufficiently large inverse temperature $\beta$, and let $L \to \infty$ along even integers. The spatial dimension is $d$, and the spin always has three components. Write
\[
  X_x = S_x^1, \qquad Y_x = S_x^2, \qquad Z_x = S_x^3, \qquad H_0 = -\beta H_L,
\]
together with
\begin{equation}\tag{F.1}\label{eq:9.1}
  V = L^d, \quad N = \ell V, \quad
  \langle O \rangle_b
  = \frac{\operatorname{Tr}\!\left(O e^{H_0 + b M_L^2}\right)}
         {\operatorname{Tr} e^{H_0 + b M_L^2}},
  \quad m = m_{S,J}(\beta) > 0.
\end{equation}
Here $H_0$ is an operator, not the hole set of Section~\ref{sec:2}, and $M_L^2$ is the second component of the total spin; positivity $m > 0$ follows from \eqref{eq:8.14} and the heat expansion. Any constant carrying a subscript $\beta$ may depend on this fixed inverse temperature. Our proof extends \cite[Sections~3--8]{Ope26d}: we derive the periodic spatial comparison for a general exchange $J$ and build the negative square perturbation without assuming that any finite induced bond graph is connected.

\subsection{Sparse pins on an arbitrary large torus}\label{subsec:sparse-pins}

Measure site distances with the wrapped supremum metric. In the basis aligned with the magnetic field, the field insertion on each spin-$1/2$ slot agrees up to a scalar with
\[
  \operatorname{diag}(1, w) = w I + q P_\uparrow, \qquad w = e^{-b} = 1 - q.
\]
Following \cite[Section~3.1]{Ope26d}, place one stationary auxiliary slot at every real slot, pin it at time $\beta/2$, and exchange the pair independently with probability $q$ just after the seam. A switch splices the pinned auxiliary line into the real cycle. Without a switch, the auxiliary line forms a separate pinned cycle of weight $1$, so summing over switches reproduces the field insertion exactly.

Place the cut at zero after the entire bundle, and permit a finite set of additional deterministic real pins. Write $E$ for that real pin set together with all auxiliary pins. Let $n_E$ be the number of cycles missing $E$, tilt the base picture law by $2^{n_E}$ to form $\mathbf{P}_E$, and write $\mathcal{B}_E$ for the union of those cycles. Every cycle in $\mathcal{B}_E$ lies entirely on real slots. Set
\[
  \alpha_0 = \frac{1}{100}, \qquad
  \nu_0 = \frac{1}{100d}, \qquad
  p_* = \beta^{-9/10}.
\]
Call a list of sites \emph{sparse} if every wrapped ball of radius $u$ holds at most $M_{\mathrm{sp}}(1+u)^{\alpha_0}$ members (counting repetitions), where the fixed constant $M_{\mathrm{sp}}$ will be chosen large below. For any fixed $M_{\mathrm{sp}}$, all sufficiently large $\beta$, $L \ge L_*(\beta)$, and $L^{-5/2} \le q < 1$, we claim that
\begin{equation}\tag{F.2}\label{eq:9.2}
  \begin{aligned}
    &\mathbf{P}_E(T \subseteq \mathcal{B}_E) \le p_*^{|T|} \\
    &\quad\text{for every sparse set of real slots at a common deterministic time.}
  \end{aligned}
\end{equation}

Take nonempty $T$ disjoint from $E$, put $P = E \cup T$, and expose the cycles missing $P$ under $\mathbf{P}_P$. Call all remaining slots \emph{holes}. The results \cite[Lemmas~2.1--2.2 and~(2.16)]{Ope26d} hold on arbitrary finite slot graphs with the prescribed instantaneous exchanges and supply three tools. First,
\[
  \mathbf{P}_E(T \subseteq \mathcal{B}_E) \le (2r_T)^{|T|},
\]
where $r_T$ is the mean probability, under $\mathbf{P}_P$ and a uniform start in $T$, of hitting $T$ again before $E$. Second, conditioned on the exposure, this next-pin probability comes from the fresh walk whose transitions use the original rates on hole pairs, forced transports opposite an exposed jump, uniform residual seam permutations, and independent unrevealed switches. The exposure law already incorporates the probability that all remaining cycles meet $P$.

Third, the factorial measure of $j$ distinct actual marks is at most $2^j$ times the product of their base intensity measures. These three facts come from the finite splicing, exposure, and exterior-power identities of \cite[Section~3]{Ope26a} and \cite[Propositions~2.4--2.7]{Ope26b}, paired with the switch operations of \cite{Ope26d}.

Dropping the real stops in $E$ only raises the return probability, while entering an auxiliary line hits its pin before any return to a real slot. Because every exposed real line avoids its switch, every switch met by a real hole is fresh, and each turn crosses one switch layer. In the column-forward convention, the resulting real transition kernel has the form
\[
  U = wK, \qquad Q = \frac{1}{2}(U + U^*), \qquad \eta = \mathbf{1}_T,
\]
with $K$ doubly stochastic. Define $f$ to equal $1$ on $T$ and, off $T$, the probability of ever hitting $T$ at a later cut. Put $g = f - \eta$; then
\[
  U^* f = f \quad \text{off } T, \qquad 0 \le g \le 1, \qquad g|_T = 0.
\]
Expand $|T| - \langle f, (I - Q)f \rangle$ to get
\begin{equation}\tag{F.3}\label{eq:9.3}
  \begin{aligned}
    |T| r_T &\le \mathbf{E}_P\big[
      \langle \eta, Q\eta \rangle
      + \langle (U + U^*)\eta, g \rangle
      - \mathcal{D}(g)
    \big], \\
    \mathcal{D}(g) &= \langle g, (I - Q)g \rangle \ge q \|g\|_2^2.
  \end{aligned}
\end{equation}

\textbf{Regular slices.} Take a circular time grid containing $0$ and all specified times, with mesh at most $p_*^{4d}$. Induct downwards in the finite set of real grid pins. When every grid point is pinned, the claim is immediate. Assume now that \eqref{eq:9.2} holds for every strict superset of $E$ on the grid, and in particular for $P$. Call a site \emph{blocked} if it has no real hole. At a grid time, pick one fixed slot over each of $n$ sparse distinct blocked sites to witness their joint blocking at probability cost
\[
  \mathbf{P}_P(\text{$n$ sparse distinct sites blocked at a grid time})
  \le p_*^n.
\]

At an intermediate time, compare with the preceding grid point. If at least half of the $n$ sites were already blocked there, the probability is at most $2^n p_*^{\lceil n/2 \rceil}$. Otherwise, at least $\lceil n/4 \rceil$ distinct marks hit their stars, because each mark has two endpoints. The union of those stars has intensity at most $Cn$ per unit time, so the factorial bound divided by $\lceil n/4 \rceil!$ gives at most $(C' p_*^{4d})^{\lceil n/4 \rceil}$. Together, the two cases give
\[
  \mathbf{P}_P(\text{$n$ sparse sites are blocked})
  \le 2^n p_*^{\lceil n/2 \rceil} + \bigl(C' p_*^{4d}\bigr)^{\lceil n/4 \rceil}
  \le \bigl(C\sqrt{p_*}\bigr)^n.
\]
For $2d$ prescribed sites, add the grid bound to the probability of any incident mark to sharpen this to
\[
  \mathbf{P}_P(\text{$2d$ prescribed sites are blocked}) \le C p_*^{2d}.
\]
Take $M_{\mathrm{sp}} \ge 2d$ throughout. A seam preserves site counts, and switches preserve the real hole set of an exposure.

Set $A_0 = \lceil C_{\mathrm{loc}} \beta \rceil$. Around each anchor, lift its physical ball of radius $\lfloor L/4 \rfloor$ to $\mathbb{Z}^d$ and declare every slot outside the lift available. In each coset of $B\mathbb{Z}^d$, pick an origin at bounded distance from the anchor and work in coset coordinates, with regularity radius
\[
  A_0' = \lceil C_J(1 + A_0) \rceil
\]
chosen via $\kappa_B$ to cover the entire intersection of the physical $A_0$-ball with that coset. Increase $L_*(\beta)$ so that all local tests and every bond leaving the localization ball remain inside the lift; cosets appear only inside this lift.

In these coordinates, join blocked sites within supremum distance $8$ and impose both regularity conditions of \cite[Definition~5.3]{Ope26a} in every coset: every ball of radius $M_*^{\mathrm{bar}}$ centered within $11A_0'$ of the origin satisfies
\[
  \#(\text{blocked sites in the ball}) < 2d,
\]
and at every blocked site of distance $u > 10A_0'$, the component radius around that site is at most $(1+u)^{\nu_0}$. Choose $M_*^{\mathrm{bar}}$ at least as large as needed in \cite[(5.13)]{Ope26a}.

Next verify the remote tail and track its action on lifted sites. Take $h_0 \ge 16$ and an integer $a > 100$ with
\[
  h_j = h_0 a^j, \qquad a^{\alpha_0} > 4.
\]
For a crossing from a prescribed site to distance $h_j$, start from the initial vertex and from the first vertex at distance at least $h_j/2$, and truncate both crossings when they first reach distance $h_{j-1}$. By the triangle inequality and the step bound $8$, both sub-crossings exist, and their ranges are separated by at least
\[
  \frac{h_j}{2} - 2(h_{j-1} + 8) \ge \frac{h_j}{4}.
\]
Iterating down to level $0$ gives $2^j$ distinct blocked leaves at the starting vertices. Any ball of radius less than $h_k/8$ intersects at most one descendant group at each split of scale at least $h_k$, hence
\[
  \#\bigl(\text{leaves in any ball of radius } < h_k/8\bigr) \le 2^{k-1}
  \qquad (1 \le k \le j).
\]
Comparing consecutive radii yields the growth bound $C(1+u)^{\alpha_0}$. Because all blocked leaves sit inside the physical lift, pairwise physical distances match wrapped distances. Leaves in any wrapped $u$-ball thus lie in a single bar ball of radius $C_J(1+u)$ around one of them, and we fix $M_{\mathrm{sp}}$ to absorb that factor. At each split of scale $h_k$, the second root has at most $C h_k^d$ choices. Since
\[
  \sum_{k \ge 1} 2^{-k} \log(C h_k^d) < \infty,
\]
at most $C_1^{2^j}$ candidate trees arise. Apply the sparse bound only to these separated trees, take $\beta$ large, and compare with the preceding scale to bound the crossing probability at distance $u$ by
\[
  C \exp\bigl(-c u^{\log_a 2}\bigr).
\]

A union bound over centers for the local test plus a sum over remote shells yields the first bound below for some $\xi > 0$. At regular times, \cite[Proposition~5.6]{Ope26a} applied in each coset gives the second bound, where $D_t$ is the sum of $(J_e/2)|v_i - v_j|^2$ over unordered real hole edges at time $t$:
\begin{equation}\tag{F.4}\label{eq:9.4}
  \begin{aligned}
    \mathbf{P}_P(\text{a fixed slice is irregular at a fixed anchor})
    &\le \Delta = C A_0^d p_*^{2d} + C e^{-c A_0^\xi}, \\
    \|v\|_2^{2 + 4/d}
    &\le C D_t(v) \|v\|_1^{4/d} \\
    &\quad \bigl(v \ge 0,\ \operatorname{supp} v \subseteq \text{the anchor's } A_0\text{-ball}\bigr).
  \end{aligned}
\end{equation}
Here the full weighted form dominates the sum of the selected forms times $\min_j J(a_j)$, as in \cite[(3.6)]{Ope26b}. Raising the sum of squared norms to $1 + 2/d$ costs at most a factor $|\mathcal{C}|^{2/d}$ against the sum of powers, and zero extension gives the exact energies of all selected edges incident to the support.

Localize a propagation by killing upon exit from the $A_0$-ball. In either direction, for unit initial mass, its squared norm $H$ obeys
\[
  H' = -2 D_t(v) \le -c H^{1 + 2/d}
\]
on regular smooth intervals and never increases elsewhere. Outside an event of probability at most $100\Delta$, irregular times have total measure at most $\beta/100$. Integrate across both halves of one turn and compose the forward and adjoint masses to get
\[
  \text{localized one-turn entry} \le C \beta^{-d/2}.
\]

On any piece of at most one turn starting from a tested point, the expected mass lost to exit is $O(e^{-c\beta})$. Any exit requires at least $\lfloor A_0/r_A \rfloor$ steps. Along a single traversal, actual transport marks have distinct physical times within their family, and independent fresh marks share this property. Count site paths, slot choices, and the two mark families; factorial domination bounds the expected number of ordered lists of length $j$ by
\[
  \frac{(C\beta)^j}{\Gamma(j+1)}.
\]
Picking a large fixed constant $C_{\mathrm{loc}}$ finishes this bound, which averages under the original pinned picture and independent fresh clocks.

\textbf{Tapered flows.} At a split slice, retain the regular anchors from the sparse list of $m_T = |T|$ tested points. For each retained anchor, let $\mu_i$ be a nonnegative mass at most $1$ supported on holes in its $A_0$-ball. On every source slot, take the flow of \cite[Proposition~6.2]{Ope26a} in its lifted coset. Its divergence is the unit source, and its envelope at physical distance $u$ is
\[
  C(1+u)^{-k_0}, \qquad k_0 = d - 1 - d\nu_0.
\]

Multiply this flow at edge midpoints by a Lipschitz taper that equals $1$ within physical radius $L/10$ of the anchor and $0$ beyond $L/5$, with Lipschitz constant $C/L$, and project to the torus. For large $L$, its support and all incident edges lie strictly inside the lift. Compare the taper on incident edges with its vertex value: the divergence error is $O(L^{-k_0 - 1})$ per vertex on the transition annulus, so per unit source its $\ell^2$ norm is
\[
  O\bigl(L^{d/2 - k_0 - 1}\bigr).
\]

The projected envelopes satisfy the same decay in wrapped distance. For two sources at separation $u$, the overlap sum obeys
\[
  \text{overlap sum at separation } u \le C(1+u)^{d - 2k_0}.
\]
For bounded $u$, this follows from square summability; for large $u$, sum either envelope against $C u^{-k_0}$ within $u/3$ of each source and sum dyadic shells of order $(2^j u)^{d - 2k_0}$ outside both balls. Within $4A_0$ of each center there are $O(A_0^{\alpha_0})$ anchors. Farther anchors have source separation at least half their center separation, and $2k_0 - d > \alpha_0$, so summing over sparse shells bounds the squared norm of the superposition by $C m_T A_0^{\alpha_0}$.

Summation by parts and the lower bound on rates now yield
\begin{equation}\tag{F.5}\label{eq:9.5}
  \left|\left\langle \sum_i \mu_i, Y \right\rangle\right|
  \le C (m_T A_0^{\alpha_0})^{1/2} D_t(Y)^{1/2}
      + C m_T L^{d/2 - k_0 - 1} \|Y\|_2.
\end{equation}
The first constant absorbs $c_{\min}^{-1/2}$, and projected flows need not share a common set of lifted cosets.

In the first term of \eqref{eq:9.3}, the localized row or column meets at most $C A_0^{\alpha_0}$ targets. For each cross term, split $U$ or $U^*$ at elapsed time $u \in [\beta/3, 2\beta/3]$ and apply \eqref{eq:9.5} to the localized initial masses retained at regular anchors, with $Y$ given by the adjoint suffix applied to $g$. Then $\|Y\|_\infty \le 1$ and $\|Y\|_2 \le \|g\|_2$. For $U_d = U$ or $U^*$, we also have
\[
  \|g\|_2^2 - \|U_d^* g\|_2^2 = 2\mathcal{D}(g) - \|g - U_d^* g\|_2^2,
\]
so the integrated energy of $Y$ is at most $\mathcal{D}(g)$. Discarding lost mass and irregular split anchors costs at most $C m_T (e^{-c\beta} + \Delta)$ in expectation. Average over $u$ to bound each retained pairing by
\[
  C\big[(m_T A_0^{\alpha_0}/\beta)^{1/2} + m_T L^{d/2 - k_0 - 1}/\sqrt{q}\big] \sqrt{\mathcal{D}(g)}.
\]
Absorb this term against $-\mathcal{D}(g)$ in \eqref{eq:9.3} and divide by $m_T$:
\begin{equation}\tag{F.6}\label{eq:9.6}
  r_T \le C\left[
    e^{-c\beta} + \Delta + A_0^{\alpha_0}\beta^{-d/2}
    + A_0^{\alpha_0}/\beta + m_T L^{d - 2 - 2k_0}/q
  \right].
\end{equation}

Check the size of each term in brackets above. The final term obeys
\[
  m_T L^{d - 2 - 2k_0}/q
  \le C L^{\alpha_0 + 5/2 - d + 2/100}
  \le C L^{-47/100},
\]
while every other term is $o(p_*)$ because $A_0^d p_*^{2d} = O(\beta^{-4d/5})$. Choose $\beta$ first and then $L_*(\beta)$ so that $2r_T \le p_*$; that closes the induction. Including any specified times in the grid proves \eqref{eq:9.2} for arbitrary finite extra pins, since only deterministic flow inequalities enter inside expectations.

\subsection{A transverse estimate at a vanishing field}

Partition the torus into rectangular cells whose side lengths lie in $[R_c/2, 4R_c]$, where $L \ge R_c \ge R_0(\beta)$. Fix real weights $f_x$ with $|f_x| \le 1$ that sum to zero inside every cell. The goal of this subsection is
\begin{equation}\tag{F.7}\label{eq:9.7}
  D_f = \sum_x f_x Z_x, \qquad
  q = R_c^{-5/2}, \quad
  w = 1 - q = e^{-b}, \qquad
  \frac{q}{V}\langle D_f^2 \rangle_b \le C_\beta R_c^{-1/40}.
\end{equation}
Keep only the auxiliary pins, or equivalently the independent soft pins on the real cut prior to tilting, and expose the cycles that miss them. Throughout this subsection $K$ is \emph{row-forward} on the cut holes $\mathcal H$, so $K_{ij}$ denotes the one-turn probability from $i$ to $j$ without killing. Since $R_c \le L$, we have $q \ge L^{-5/2}$, so \eqref{eq:9.2} applies. Set
\[
  D = I - wK,
\]
with standard empty conventions for inverses and sums over empty index sets.

\paragraph{Resolvent and cancellation.}
To keep the proof self-contained, we re-derive \cite[Lemma~4.2]{Ope26d} here. For a fixed exposure $\mathfrak a$, the weight of a candidate pin set $P' \subseteq \mathcal H$ with complement $Q' = \mathcal H \setminus P'$ is proportional to
\[
  q^{|P'|} w^{|Q'|} \det(I - K_{Q'Q'}).
\]
Every exposed cut slot remains unpinned, and all remaining cycles must intersect $P'$; by the transpose of \cite[Lemma~2.2]{Ope26d}, that hitting probability equals the determinant above. Summing over $P'$ by row multilinearity produces $\det D$, and restricting to pin sets with $i \in P'$ yields $q$ times the $i$th diagonal cofactor.

For distinct pinned slots $i$ and $j$, the polynomial identity \cite[(2.12)]{Ope26d} expresses the all-hit weight times the next-pin probability from $i$ to $j$ as
\[
  \det\begin{pmatrix}
    K_{ij} & K_{iQ'} \\
    -K_{Q'j} & I - K_{Q'Q'}
  \end{pmatrix},
\]
an identity valid even on zero-weight branches. Summing over the remaining pins replaces $Q'$ by $G = \mathcal H \setminus \{i,j\}$ and the lower block by $(-wK_{Gj}, D_{GG})$. Taking the Schur complement of $D_{GG}$ gives $\det D \, (D^{-1})_{ij}/w$. Therefore
\begin{equation}\tag{F.8}\label{eq:9.8}
\begin{aligned}
  \Pr(i\text{ pinned}\mid\mathfrak a) &= q(D^{-1})_{ii}, \\
  \Pr(i,j\text{ pinned, next pin from }i\text{ is }j\mid\mathfrak a)
    &= q^2(D^{-1})_{ij}/w, \\
  \mathbf E\operatorname{Tr}D^{-1} &\le N.
\end{aligned}
\end{equation}
For the trace bound, condition on the original loop picture and colors: each up cut slot is pinned independently with probability $q$ and no down slot is pinned, so the expected pin count is at most $qN$.

Write $f_i = f_{x_i}$ on slots. Rotate the field to the third axis and the test observable to the first, then split the field insertion symmetrically on both sides of the transverse square because the total field commutes with $H_L$. Each of two distinct transverse insertions carries off-diagonal amplitude $\sqrt{w}/2$, and a nonzero trace requires both flips to sit on the same cycle with the connecting down arc avoiding all other pins. Insert pins at both flip sites to recover the two oriented next-pin events:
\[
  \text{flip amplitude} = \frac{\sqrt{w}}{2}, \qquad
  \text{weight relative to pinned probability} = \frac{w}{4q^2},
\]
which accounts for both colorings when no other pin meets that cycle. Because the same-slot square equals $I/4$, a sum over ordered pairs via \eqref{eq:9.8} gives
\begin{equation}\tag{F.9}\label{eq:9.9}
  \langle D_f^2 \rangle_b
  = \frac{1}{4}\sum_i f_i^2
    + \frac{1}{2}\mathbf E\sum_{\substack{i,j\in\mathcal H \\ i\ne j}}
      f_i f_j (D^{-1})_{ij}.
\end{equation}
These slot sums match the physical square because the site spins preserve the symmetric subspace.

Set $u = qD^{-1}f_{\mathcal H}$ and $e_i = \sum_j K_{ij}(u_i - u_j)^2$. Stochasticity of $qD^{-1}$ forces $|u_i| \le 1$, and double stochasticity of $K$ yields the Dirichlet energy bound
\begin{equation}\tag{F.10}\label{eq:9.10}
  \frac{1}{2}\sum_i e_i
  = \langle u, (I - K)u \rangle
  = \frac{q}{w}\bigl(\langle u, f_{\mathcal H} \rangle - \|u\|_2^2\bigr)
  \le CqN.
\end{equation}

For any cell $C$, define $T_C = \sum_{x\in C} f_x Y_x$. By the single-layer argument of Section~\ref{sec:analyticity}, the exponential moment $\langle e^{\zeta T_C} \rangle_b$ has no zeros on $|\zeta| < b/2$, because every longitudinal slot field has positive real part. Spectral calculus bounds the real part of the analytic logarithm that vanishes at zero by
\[
  \operatorname{Re}\log\langle e^{\zeta T_C} \rangle_b \le |\zeta| S |C|.
\]
Apply the Borel--Carath\'eodory theorem on $|\zeta| < b/2$ and Cauchy's estimate on a smaller concentric disk to get
\[
  \operatorname{Var}_b(T_C) \le C|C|/b.
\]
Here $|C|$ is the size of the cell $C$, and the factor $C$ in front is a constant.
Translation invariance forces $\langle T_C \rangle_b = 0$. Given $\mathfrak a$, hole cycles are colored up while exposed cycles are fair, so the conditional expectation of $T_C$ equals half the hole sum below. Jensen's inequality then gives
\begin{equation}\tag{F.11}\label{eq:9.11}
  \mathbf E\left|\sum_{i\in\mathcal H:\ x_i\in C} f_i\right|
  \le C\sqrt{|C|/q}.
\end{equation}

\paragraph{Communication graph.}
Following \cite[Lemma~4.4]{Ope26d}, trace each cut hole under forced transports alone and fix one residual seam matching with resulting permutation $\phi$. Build an undirected graph $\Gamma$ on $\mathcal H$: join each start to every possible seam endpoint of its line, and join any two starts whose lines share a positive-duration contact across an allowed support bond.

Compute the transition lower bounds directly. Reaching a prescribed endpoint without a fresh jump has probability at least
\[
  \frac{e^{-\beta S w_{\mathrm{site}}}}{\ell}.
\]
For a fixed-position contact of duration $\tau \le 1$, one fresh jump to the other line during that interval, no other fresh jump, and arrival at $\phi(j)$ occur with probability at least
\[
  \frac{c_{\min}\tau e^{-\beta S w_{\mathrm{site}}}}{\ell}.
\]
Comparing values through $\phi(j)$ gives
\begin{equation}\tag{F.12}\label{eq:9.12}
\begin{aligned}
  |u_i - u_j|^2 &\le C_\beta e_i
    &&\text{for an endpoint from }i, \\
  |u_i - u_j|^2 &\le C_\beta\tau^{-1}(e_i + e_j)
    &&\text{for a contact}, \\
  \mathbf E\,\#\{\text{components of }\Gamma\} &\le qN.
\end{aligned}
\end{equation}
For the component bound, the fresh walk switches lines only at contacts and every seam option lies in $\Gamma$. Each connected component is therefore closed under $K$, so its stochastic block has eigenvalue $1$. Since every eigenvalue $\lambda'$ of $K$ obeys
\[
  \operatorname{Re}\bigl(1 - w\lambda'\bigr)^{-1} > 0, \qquad (1 - w)^{-1} = \frac{1}{q},
\]
each component contributes at least $1/q$ to the trace in \eqref{eq:9.8}.

\subsection{Control of the communication graph}

We now extend \cite[Lemmas~4.5--4.8]{Ope26d}. Two geometric tasks demand two distinct path types: comparing values of $u$ must follow allowed exchange bonds, whereas tracking where an edge exits a region uses spatial interpolation in standard lattice coordinates. Set
\[
  s = \lceil C_0\beta \rceil
\]
for a sufficiently large constant $C_0$. Partition each coordinate circle into intervals of integer length in $[s, 2s]$ to form coarse boxes on an index torus, with wrapped sup distances on both fine sites and coarse indices. Recall the radius $M_{\mathrm{phys}}$ from \eqref{eq:3.8}, which satisfies
\[
  M_{\mathrm{phys}} \ge r_A, \qquad 1 + 2r_A \ge 3,
\]
and covers the bounded detours of Lemma~\ref{lem:3.3} between surviving sites at distance at most three.

Recall why this detour bound holds. Deleting fewer than $2d$ sites leaves each chosen coset connected by \cite[Lemma~5.5]{Ope26a}. Every edge of the connected quotient by $B\mathbb Z^d$ has infinitely many translates, so it admits a surviving lift. Translate the first endpoint to the origin, fix the second along a subsequence, and pass to a pointwise limit of deletion sets of size under $2d$. Any finite path in the limiting complement survives far along the subsequence, which gives uniform confinement. Truncating deletions to the confinement ball proves the local statement, with deletions counted across \emph{all} cosets.

Choose parameters
\[
  0 < \tau_0 < \min(1, \beta/2), \qquad
  j_* = \lfloor s/(20r_A) \rfloor.
\]
Declare a coarse box \emph{bad} if any of the following holds:
\begin{enumerate}
\item Some $M_{\mathrm{phys}}$-ball centered within fine distance $10s$ of the box contains at least $2d$ sites having no cut hole.
\item A path of $j_*$ spatial steps starts in that neighborhood using distinct actual marks in increasing or decreasing time order within one period; slot compatibility is not required.
\item Among all marks incident to the $15s$-neighborhood enlarged by $r_A$, one falls within $\tau_0$ of a period endpoint, or two distinct marks are less than $\tau_0$ apart. We call this a \emph{time flag}.
\end{enumerate}
Connect bad boxes within coarse distance eight. For fixed large $\beta$ and all sufficiently small $\tau_0$, there exists $\xi_1 > 0$ such that
\begin{equation}\tag{F.13}\label{eq:9.13}
\begin{aligned}
  \Pr(\text{time flag at a specified box}) &\le C_\beta\tau_0, \\
  \Pr(\text{bad crossing from a specified box to distance }u)
    &\le C e^{-c u^{\xi_1}}.
\end{aligned}
\end{equation}

Integrate the one-mark and ordered two-mark factorial measures over the indicated intervals to obtain the time-flag bound. For the second test, every witnessing path stays within fine distance $11s$ of the box, and its probability is at most
\[
  \frac{Cs^d(C\beta)^{j_*}}{\Gamma(j_*+1)},
\]
which is exponentially small in $\beta$ for large $C_0$. For the crossing bound, run the binary tree construction of Section~\ref{subsec:sparse-pins} in wrapped coarse distance with $h_0$ large enough that distinct leaves have pairwise disjoint enlarged data neighborhoods.

Consider any subset of $m'$ leaves of the first type. Witnessing centers and $2d$ blocked sites per leaf can be picked in at most $(Cs^d)^{m'}$ ways. Inside any fine ball of radius $u$, all chosen sites come from a coarse ball of radius $C(1 + u/s)$ with at most $2d$ points per leaf, so the slot tests are distinct and sparse for a fixed $M_{\mathrm{sp}}$ chosen before $\beta$. By \eqref{eq:9.2}, these leaves contribute at most
\[
  \bigl(Cs^d p_*^{2d}\bigr)^{m'}, \qquad s^d p_*^{2d} = O\bigl(\beta^{-4d/5}\bigr).
\]

For any $m'$ leaves of the remaining two types, expand mark counts jointly over disjoint neighborhoods to obtain the product intensity bound
\[
  \left[\frac{Cs^d(C\beta)^{j_*}}{\Gamma(j_*+1)} + C_\beta\tau_0\right]^{m'}.
\]
Either the first type accounts for at least half of the leaves, or the other two types do. Sum over that subset and over the at most $C_1^{2^j}$ candidate trees to bound the crossing probability at level $j$ by
\[
  2^{2^j} C_1^{2^j} \left[
    \bigl(Cs^d p_*^{2d}\bigr)^{2^{j-1}}
    + \left(\frac{Cs^d(C\beta)^{j_*}}{\Gamma(j_*+1)} + C_\beta\tau_0\right)^{2^{j-1}}
  \right].
\]
Taking $\beta$ large and then $\tau_0$ small makes this exponentially small in $2^j$, which proves \eqref{eq:9.13}.

\paragraph{Paths with actual contacts.}
Every good box contains a cut hole; pick one representative per good box. Any two cut holes in a single good box, or the representatives of two nearest-neighbor good boxes, can be joined near those boxes with
\[
  \#(\text{contacts}) \le C_\beta, \qquad \text{each contact duration} \ge \tau_0.
\]
To build such a path, start with a coordinate route inside the one or two boxes and replace each blocked site by an unblocked coordinate neighbor, which exists by the first bad-box test. Consecutive survivors sit at distance at most three, so the bounded detour in the generating graph connects them inside the tested neighborhood once $s$ is large.

Lift this site path to slots via complete adjacency across every support bond. Distinct slots at a common site connect through a surviving support neighbor, available because the $2d$ selected neighbors cannot all be blocked. Because no time flag occurs in the neighborhood, every resulting cut adjacency persists for duration at least $\tau_0$.

\paragraph{Paths locating exits.}
Realize an endpoint edge of $\Gamma$ by its forced line and seam. Realize a contact edge by one forced line up to the contact, the contact bond itself, and the second line back to the cut, with reversed orientation if needed. Lift each spatial step by its support displacement and interpolate it inside the endpoint rectangle with ordinary coordinate steps. Whenever this interpolated path visits a good box, some actual endpoint of that step satisfies
\[
  \mathrm{dist}(\text{actual endpoint}, \text{visited box}) \le r_A.
\]

By the second test, a monotone mark segment through that endpoint takes fewer than $j_*$ steps on either side, so any contact lies within distance
\[
  2r_A j_* + 2r_A
\]
of the visit. The second segment then begins inside the tested neighborhood and also takes fewer than $j_*$ steps from the contact; when the visit lies on the contact bond itself, apply the test directly from both ends. Every point of the realization therefore lies within distance
\[
  3r_A j_* + O(r_A) < \frac{s}{2}
\]
of the visit (even in a lift), and both cut endpoints fall within one coarse unit of the visited box. Coordinate interpolation forces a coarse nearest-neighbor crossing even at a corner, while only the original contact bond enters \eqref{eq:9.12}.

\paragraph{Hulls and approximation.}
Take an integer $n \ge 1$ with $10^6 s n \le R_c$. The coarse circumference is at least $L/(2s)$.
Lift a cell $C$ and all coarse boxes meeting it to the covering grid, padded by $1000n$ coarse units. Copy the box data periodically onto that window, mark only its bad boxes as blocked, and leave the exterior unblocked. Call $C$ \emph{usable} if every blocked component has diameter at most $2n$. Any longer component yields a crossing truncated at distance $n$, which projects with distances preserved by the coarse circumference bound above. Because the padded window holds at most $C_\beta R_c^d$ boxes, \eqref{eq:9.13} gives
\[
  \Pr(C\text{ is not usable}) \le C_\beta R_c^d e^{-c n^{\xi_1}}.
\]

On the covering grid, thicken each blocked component by four and fill all finite complementary nearest-neighbor components. By \cite[Lemma~6.1 and~(6.1)--(6.3)]{Ope26a}, the maximal filled hulls are pairwise disjoint, stay inside the bounding boxes of the thickenings, and admit exterior representatives joined to every exterior boundary vertex by an unblocked path inside the unit enlargement of that bounding box. Every exterior boundary vertex $v$ obeys
\[
  \operatorname{dist}(v, \text{own component}) = 5, \qquad
  \operatorname{dist}(v, \text{every other component}) \ge 4.
\]

Define a map $\rho$ that sends every point of each maximal hull to its exterior representative and fixes all points outside the hulls, with $\rho$ applied once. Each coarse edge admits an unblocked route between its images inside the edge and the enlarged boxes of its incident hulls. For adjacent distinct hulls, the route runs from the first representative to the opposite endpoint, steps backwards across the edge, and continues to the second representative; a representative may itself lie inside another hull. On a usable cell, after loop erasure these routes stay strictly inside the padded window near $C$ and satisfy
\[
  \operatorname{diam}(\text{enlarged box}) \le 2n + 10, \qquad
  \text{route length} \le C n^d.
\]

Write $z_x$ for the coarse index of $x$ and $i(z)$ for the chosen cut representative of a good box $z$. On a usable cell $C$, set $U_C(x) = u_{i(\rho(z_x))}$. For internal nearest neighbors $x$ and $x'$,
\begin{equation}\tag{F.14}\label{eq:9.14}
  |U_C(x) - U_C(x')|^2
  \le C_\beta n^{2d}\tau_0^{-1}
      \sum_{i\in\mathcal H:\ \mathrm{dist}(x_i, x)\le C_\beta n} e_i.
\end{equation}
Replace each coarse edge of the unblocked route by the actual contact path built above, then telescope and apply Cauchy--Schwarz. That costs a factor equal to the route length, while each energy $e_i$ enters at most that many times.

For any cut hole $j$ over $x$, the same estimate
\[
  |u_j - U_C(x)|^2
  \le C_\beta n^{2d}\tau_0^{-1}
      \sum_{i\in\mathcal H:\ \mathrm{dist}(x_i, x)\le C_\beta n} e_i
\]
holds unless either a time flag occurs within $100n$ coarse units of $z_x$ or the component of $j$ in $\Gamma$ has size at most $C_\beta n^d$. Outside the maximal hulls, the good-box path gives this directly. Inside a maximal hull, the projected cut holes obey
\[
  \#(\text{cut holes projecting from a maximal hull}) \le C_\beta n^d.
\]
Unless the size exception occurs, a simple path from $j$ in $\Gamma$ exits this projected set in at most $C_\beta n^d$ edges. Lift each edge realization from its start inside the hull. At the first exit, the first exterior box is good by the clearance noted above, and the exit-location bound keeps the entire edge within fine distance $s/2$ of that crossing, so it cannot wind into another periodic copy.

Every edge up to that first exit, along with every actual contact along the way, stays within coarse distance
\[
  2n + 10 \le 12n
\]
of $z_x$. Extend each contact to its maximal fixed-position interval: its endpoints are either period endpoints or marks incident to those positions, so any duration below $\tau_0$ triggers an excluded time flag. At the exiting edge, the final cut box lies within one coarse unit of the exterior crossing, where clearance makes every box good. Join to its representative along a coordinate route of good boxes and follow the unblocked exterior route to the hull representative; the same length and multiplicity bound yields the claim.

Let $c_C$ be the cell average of $U_C$ on usable cells and zero otherwise. One-dimensional telescoping along each coordinate and successive coordinate averaging give the rectangular Poincar\'e inequality
\[
  \sum_{x \in C} |U_C(x) - c_C|^2
  \le C R_c^2 \sum_{\substack{x, x' \in C \\ x \sim x'}} |U_C(x) - U_C(x')|^2.
\]
Since the cells partition the torus, each energy in \eqref{eq:9.14} enters at most $C_\beta n^d$ fine neighborhoods. Combine \eqref{eq:9.10}, the time-flag union bound, the component count in \eqref{eq:9.12}, and the unusable-cell probability to get
\begin{equation}\tag{F.15}\label{eq:9.15}
\begin{aligned}
  \frac{1}{N}\mathbf E\sum_C\sum_{i\in\mathcal H:\ x_i\in C}
  |u_i - c_C|^2
  &\le C_\beta\left[R_c^2 n^{3d}\tau_0^{-1}q + n^d\tau_0 + n^d q
    + R_c^d e^{-c n^{\xi_1}}\right] \\
  &\le C_\beta R_c^{-1/20}.
\end{aligned}
\end{equation}

For the second inequality in \eqref{eq:9.15}, set
\[
  \tau_0 = R_c^{-1/8}, \qquad n = \lceil R_c^{1/(100d)} \rceil.
\]
The first three exponents equal $-0.345$, $-0.115$, and $-2.49$, while the last term decays faster than every inverse power; all earlier scale inequalities hold for large $R_c$ at fixed $\beta$. Substitute the cell constants into $\mathbf E\langle f_{\mathcal H}, u \rangle$. By \eqref{eq:9.15} and \eqref{eq:9.11}, the error and constant terms obey
\[
  \bigl|\mathbf E\langle f_{\mathcal H}, u \rangle\bigr|
  \le C_\beta N R_c^{-1/40} + CV(qR_c^d)^{-1/2}.
\]
Because $(qR_c^d)^{-1/2} \le R_c^{-1/4}$, we add the nonnegative diagonal terms into the resolvent sum of \eqref{eq:9.9} to prove \eqref{eq:9.7}.

\subsection{Removing the field and comparing averages}

Apply the analytic strip method of \cite[Lemmas~2.3--2.4 and~5.1]{Ope26d}. The function
\begin{equation}\tag{F.16}\label{eq:9.16}
  F(\zeta) = \frac{1}{bV}\log\langle e^{b\zeta D_f} \rangle_b, \qquad
  F(0) = 0, \qquad
  F''(0) = \frac{b}{V}\langle D_f^2 \rangle_b \le C_\beta R_c^{-1/40}
\end{equation}
is analytic on a fixed strip $|\operatorname{Im}\zeta| < a_0$. Because the total second spin component commutes with $H_0$, the field splits symmetrically around the test inside the trace. Writing $s^a$ for a spin-$1/2$ matrix, this puts the operator
\[
  e^{bs^2/2} e^{b\zeta f_i s^3} e^{bs^2/2}
\]
on each slot. For small $b$, this is the strict disk map \cite[(2.19)]{Ope26d}, so the trace against the permutation layer is zero-free.

A rotation by $\pi$ about the field axis makes the spectral law even. Thus $F$ is real and even on the real line, obeys $0 \le F(x) \le S|x|$, and satisfies $\operatorname{Re} F(x+iy) \le F(x)$ by the ordinary spectral measure. These verify all hypotheses of the strip curvature lemma \cite[Lemma~5.1, (5.2)]{Ope26d}, which gives
\[
  0 \le F''(x) \le e^{c|x|} F''(0)
\]
for a fixed constant $c$. Choose $\kappa$ with $c\kappa < 1/80$ and integrate twice to bound $F$ uniformly for $|x| \le \kappa\log R_c$.

In operator order, the zero-field density is at most $e^{2bSV}$ times the field density, so the same trace bound transfers to zero field up to that factor. Rotate to any fixed coordinate axis $a$ and apply exponential Markov to both signs. With $\theta = \kappa b\log R_c$ and $D_f^a = \sum_x f_x S_x^a$, we obtain
\begin{equation}\tag{F.17}\label{eq:9.17}
  \log\langle e^{\pm\theta D_f^a} \rangle_0 \le C_\beta bV, \qquad
  \Pr_0\bigl\{|D_f^a| > A_\beta V/\log R_c\bigr\} \le 2e^{-c' bV}
\end{equation}
whenever $\kappa A_\beta > C_\beta + c'$. Here $\Pr_0$ refers to the joint site measurement along the chosen axis $a$.

Fix a large terminal scale $R_{\mathrm{end}}$ and define the scale sequence
\[
  R_0' = L, \qquad R_{j+1}' = (R_j')^{9/10},
\]
and stop at the last scale at least $R_{\mathrm{end}}$. Starting from the entire torus, subdivide each parent interval into nearly equal integer intervals of the next length; because consecutive ratios are large, every side stays between half and four times its specified scale. Let $\mathcal P_{\mathrm{end}}$ be the final partition and write $\overline S_C^a = |C|^{-1}\sum_{x\in C} S_x^a$. Then
\begin{equation}\tag{F.18}\label{eq:9.18}
  \frac{1}{V}\sum_{C\in\mathcal P_{\mathrm{end}}} |C|\,
    \langle (\overline S_C^a)^2 \rangle_0
  \le \langle (M_L^a/V)^2 \rangle_0
    + \frac{C_\beta}{\log R_{\mathrm{end}}} + o_L(1).
\end{equation}

To prove \eqref{eq:9.18}, examine a refinement step from $R_c$ to $r = R_c^{9/10}$ and write $D(C)$ for the measured average on a child cell $C$. For each sign choice $\sigma_C \in \{\pm 1\}$ on the children, set $f_x = (\sigma_C - \overline\sigma_P)/2$ on $C$, where $\overline\sigma_P$ is the volume-weighted mean over its parent $P$. Maximizing the test over $\sigma$ recovers
\[
  \max_\sigma \sum_C |C|\,\frac{\sigma_C - \overline\sigma_P}{2} D(C)
  = \frac{1}{2}\sum_C |C|\,|D(C) - D(P)|.
\]
At most $\exp(CV/r^d)$ sign assignments occur. Since $9d/10 > 5/2$, a union bound applied to \eqref{eq:9.17} keeps the tail probability at most
\[
  2\exp\bigl(-c'' V R_c^{-5/2}\bigr).
\]

Every difference $|D(C) - D(P)|$ is at most $2S$, so its expected weighted mean square summed with weights $|C|/V$ satisfies
\[
  \mathbf{E}_0\left[
    \frac{1}{V}\sum_C |C|\,|D(C) - D(P)|^2
  \right]
  \le \frac{C_\beta}{\log R_c} + C\exp\bigl(-c'' V R_c^{-5/2}\bigr).
\]
Because every parent average is the volume-weighted mean of its children, the squared increments telescope across scales. The inverse logarithms sum geometrically to $O(1/\log R_{\mathrm{end}})$, and $V R_c^{-5/2} \ge L^{d-5/2}$ dominates the $O(\log\log L)$ refinement steps. This proves \eqref{eq:9.18} with the same deterministic partition for all three axes.
\subsection{Equilibrium states and replica products}\label{subsec:equilibrium}

On the infinite lattice, let $\mathcal S$ be the compact convex set of translation-invariant states on the norm closure of the local matrix algebras, endowed with the topology of local convergence. Write $\tau_x$ for lattice translation and $C_n = \{0, \ldots, n-1\}^d$. Set
\begin{align*}
  \mathsf S(\rho) &= -\operatorname{Tr}\rho\log\rho, \qquad
  s(\omega) = \lim_n |C_n|^{-1}\mathsf S(\omega_{C_n}), \\
  e(\omega) &= \frac{\beta}{2}\sum_{v\in A} J(v)\,\omega(\mathbf S_0 \cdot \mathbf S_v).
\end{align*}
For any local self-adjoint observable $a$, form the torus sum $A_L = \sum_x \tau_x a$. Our equilibrium analysis rests on the variational identities
\begin{equation}\tag{F.19}\label{eq:9.19}
\begin{aligned}
  P_a(t) &= \lim_{L\to\infty} V^{-1}\log\operatorname{Tr}\exp(H_0 + tA_L)
          = \max_{\omega\in\mathcal S}\bigl\{s(\omega) + e(\omega) + t\omega(a)\bigr\}, \\
  \mathcal E_\beta &= \bigl\{\omega\in\mathcal S : s(\omega) + e(\omega) = P_0\bigr\},
  \qquad P_0 = \beta p_{S,J}(\beta, 0), \\
  P_a'(0+) &= \max_{\omega\in\mathcal E_\beta} \omega(a).
\end{aligned}
\end{equation}

We recall the Lanford--Robinson variational principle in the form of \cite[Proposition~6.1]{Ope26d} for our interaction. Tiling by cubes of fixed side with vanishing relative remainder and subadditivity of entropy identify $s(\omega)$ with the infimum of the cube entropy densities. Mixing raises the weighted entropy by a nonnegative amount bounded above by the finite entropy of the mixing weights, so $s$ is upper semicontinuous and affine. Both finite-volume properties stem from Klein's inequality
\[
  \operatorname{Tr}\bigl(\rho(\log\rho - \log\sigma)\bigr) \ge 0,
  \qquad
  u\log(u/v) \ge u - v \quad (u, v > 0),
\]
applied to marginal products and mixtures, together with operator monotonicity of the logarithm on each weighted term dominated by the mixture. Diagonalizing $\rho$ and $\sigma$ separately and weighting by squared overlaps reduces the trace bound to the scalar inequality and its limits at zero. Comparing any state against the normalized Gibbs exponential yields the finite-volume Gibbs variational formula
\[
  \log\operatorname{Tr} e^H = \max_\rho \bigl\{\mathsf S(\rho) + \operatorname{Tr}(\rho H)\bigr\}.
\]
Evaluating this on the restriction of an invariant state proves the lower bound in \eqref{eq:9.19}, since boundary terms have norm $O(L^{d-1})$. For the upper bound, extract a locally convergent subsequence of periodic maximizing states along the upper limit. Local interaction densities converge, while tiling bounds the upper entropy density by the limiting density on each fixed cube and hence by its infimum. The limit therefore exists, and every zero-field periodic local limit lies in $\mathcal E_\beta$. When $t > 0$, a maximizer $\omega_t$ at $t$ sandwiches the difference quotient at zero:
\[
  \max_{\omega\in\mathcal E_\beta} \omega(a)
  \le \frac{P_a(t) - P_0}{t}
  \le \omega_t(a).
\]
Upper semicontinuity forces every cluster point of $\omega_t$ as $t \downarrow 0$ into $\mathcal E_\beta$, which proves the right-derivative formula.

\paragraph{KMS states and energy--entropy balance.}
Every translation-invariant KMS state in Theorem~\ref{thm:1.4} belongs to $\mathcal E_\beta$, as we verify directly from the energy--entropy balance inequality. Adopt the strip convention of \cite[(1.2)]{Ope26a}, with dynamics $\alpha_t$ generated on local observables by $i[H, \cdot]$; the commutator sums only bonds meeting the support. Given a local operator $A'$, put $a' = \omega((A')^* A')$ and $b' = \omega(A'(A')^*)$. Then
\begin{equation}\tag{F.20}\label{eq:9.20}
  \beta\,\omega\bigl((A')^*[H, A']\bigr) \ge a'\log(a'/b').
\end{equation}

To prove \eqref{eq:9.20}, first take the first operator to be the identity: extending the bounded strip function periodically produces a bounded entire function and proves time invariance of $\omega$. Let $F$ denote the KMS strip function for $((A')^*, A')$. By Cauchy--Schwarz, its boundary edges have moduli at most $a'$ and $b'$, so the three-lines theorem yields
\[
  |F(iy)| \le (a')^{1 - y/\beta} (b')^{y/\beta}
  \qquad (0 \le y \le \beta).
\]
Differentiating at $y = 0+$ bounds the right derivative of $\operatorname{Re} F(iy)$ from above by $-\beta^{-1} a'\log(a'/b')$. That derivative equals $-\omega((A')^*[H, A'])$, which is real by time invariance applied to $(A')^* A'$.

To justify the derivative, start from a support of size $m'$. Each nested commutator adds at most one site, so finite total bond weight per site bounds the sum of term norms at order $j$ by
\[
  \|A'\|\, C^j\, m'(m' + 1)\cdots(m' + j - 1).
\]
The local time series therefore converges on a complex disk around zero and agrees with $\alpha_t(A')$ for small real $t$ by Taylor's formula with the same norm bounds. Schwarz reflection of the difference across its vanishing real boundary identifies it with $F$ on the overlapping half-disk. Termwise finite-volume limits for small times and iteration of the real isometries also construct the local dynamics directly. Should either edge bound vanish, approximation in the three-lines estimate forces both to vanish, and \eqref{eq:9.20} holds with zero on the right.

Now restrict $\omega$ to a cube to get $\rho$, let $\gamma$ be the free Gibbs density for the internal Hamiltonian $H_C^{\mathrm{int}}$, and write their spectral decompositions as
\[
  \rho = \sum_i p_i |e_i\rangle\langle e_i|, \qquad
  \gamma = \sum_j q_j |f_j\rangle\langle f_j|.
\]
Insert $A' = |f_j\rangle\langle e_i|$ into \eqref{eq:9.20} and sum over $i, j$ with weights $q_j$. By the scalar relative-entropy bound, the right-hand side satisfies
\[
  \sum_{i,j} q_j p_i \log\frac{p_i}{\langle f_j, \rho f_j\rangle}
  = -\mathsf S(\rho) - \sum_j q_j\log\langle f_j, \rho f_j\rangle
  \ge \mathsf S(\gamma) - \mathsf S(\rho).
\]
On the left-hand side, disjoint bonds drop out, while internal terms yield $\beta\operatorname{Tr}((\gamma - \rho) H_C^{\mathrm{int}})$. Crossing bonds contribute at most twice $\beta$ times their norm because the map
\[
  X \longmapsto \sum_{i,j} q_j |e_i\rangle\langle f_j|\, X\, |f_j\rangle\langle e_i|
\]
is unital and positive. Rearranging gives the variational lower bound for $\rho$ against the free log partition function up to surface order; dividing by volume and invoking \eqref{eq:9.19} places $\omega$ in $\mathcal E_\beta$.

An ergodic state means an extreme point of $\mathcal S$. For any local self-adjoint $A'$, its spatial average over $C_n$ converges in mean square to $\omega(A')$. Following \cite[Lemma~6.2]{Ope26d}, rescale to $0 \le A' \le I$. Commuting translation unitaries in the state representation give convergence of the average on the cyclic vector by the coordinatewise mean ergodic theorem. Set
\[
  \overline A'_n = |C_n|^{-1}\sum_{x\in C_n} \tau_x A', \qquad
  \lambda(X) = \lim_n \omega(X \overline A'_n).
\]
The surface bound makes $\lambda$ translation-invariant. Since the square root of any local $X \ge 0$ asymptotically commutes with $\overline A'_n$, we get $0 \le \lambda \le \omega$. Extremality forces $\lambda = \omega(A')\,\omega$, and testing against dense local vectors identifies the limiting vector and completes mean-square convergence.

\paragraph{Ergodic KMS states exist.}
For every $\beta > 0$ there is an ergodic translation-invariant KMS state. Let $\mathcal K_\beta$ be the set of translation-invariant KMS states at inverse temperature $\beta$. It is convex, and it is compact, because bounded strip functions whose boundary values converge have a limit of the same kind. It is not empty, because it contains the local limits of the periodic Gibbs states. Let $\omega$ be an extreme point of $\mathcal K_\beta$. For a local $A'$ with $0 \le A' \le I$ take $\overline A'_n$ and $\lambda$ as above, so that $\lambda$ is translation-invariant and $0 \le \lambda \le \omega$. For local $X$ and $Y$, the strip functions of the pairs $(\overline A'_n X, Y)$ are bounded uniformly in $n$. Since $\overline A'_n$ asymptotically commutes with local operators, their boundary values converge to $\lambda(X\alpha_t(Y))$ and $\lambda(\alpha_t(Y)X)$. Hence $\lambda$ and $\omega - \lambda$ satisfy the KMS condition, and extremality in $\mathcal K_\beta$ gives $\lambda = \omega(A')\,\omega$. As above it follows that $\omega\bigl((\overline A'_n - \omega(A')I)^2\bigr) \to 0$. If now $\omega = \frac12(\omega_1 + \omega_2)$ with $\omega_1, \omega_2 \in \mathcal S$, then $\omega_j\bigl((\overline A'_n - \omega(A')I)^2\bigr) \to 0$ for $j = 1, 2$, while $\omega_j(\overline A'_n) = \omega_j(A')$. So $\omega_j(A') = \omega(A')$ for all such $A'$, that is, $\omega_1 = \omega_2 = \omega$. Thus $\omega$ is ergodic.

\paragraph{A finite trace inequality (Golden--Thompson).}
For Hermitian matrices $A'$ and $B'$, we recall a short proof of the Golden--Thompson inequality:
\begin{equation}\tag{F.21}\label{eq:9.21}
  \operatorname{Tr} e^{A' + B'} \le \operatorname{Tr}(e^{A'} e^{B'}).
\end{equation}
Let $A'_n$ and $B'_n$ be the sums over $n$ tensor copies, and pinch $X = e^{A'_n}$ onto the spectral projections $P_j$ of $B'_n$:
\[
  \mathcal P(X) = \sum_j P_j X P_j, \qquad
  X \le k_n \mathcal P(X).
\]
Here $k_n$ counts the distinct eigenvalues of $B'_n$, which grows at most polynomially in $n$ by level multiplicities, and the operator bound comes from Cauchy--Schwarz on $\sum_j X^{1/2} P_j v$. Integrating $(1+u)^{-1}I - (X+uI)^{-1}$ over $u > 0$ shows that the logarithm is operator monotone by inverse order. Taking logarithms, adding $B'_n$, and comparing eigenvalues in the trace exponential yields
\[
  \bigl(\operatorname{Tr} e^{A' + B'}\bigr)^n
  \le k_n \bigl(\operatorname{Tr} e^{A'} e^{B'}\bigr)^n,
\]
because $\mathcal P(X)$ commutes with $B'_n$ and leaves the trace against $e^{B'_n}$ unchanged. Extracting $n$th roots proves \eqref{eq:9.21}.

\paragraph{Replica products.}
Consider $j$ copies with unperturbed exponent $\sum_r H_0^{[r]}$. Entropy subadditivity and the replica pressure $jP_0$ force every translation-invariant equilibrium state of the $j$-copy system to have all marginals in $\mathcal E_\beta$, and product states from $\mathcal E_\beta$ attain $jP_0$. Let $P_\star$ project onto the symmetric site spaces. For finitely supported real slot coefficients $v$, set
\[
  D_v^a = \sum_i v_i s_i^a, \qquad
  B_v^a = P_\star D_v^a P_\star, \qquad
  c_x = \ell^{-1}\sum_{i:\ x_i = x} v_i.
\]
Because $P_\star s_i^a P_\star = S_{x_i}^a/\ell$ on physical space, $B_v^a$ carries the site coefficients $c_x$. In every equilibrium state of the copies,
\begin{equation}\tag{F.22}\label{eq:9.22}
  \omega\bigl((B_v^a)^{[r]}(B_{v'}^{a'})^{[r']}\bigr) = 0
  \qquad \left(r \ne r', \quad \sum_i v_i = \sum_i v'_i = 0\right).
\end{equation}

Write $O$ for this replica product and $c, c'$ for its two lists of site coefficients. Expanding the logarithm and applying \eqref{eq:9.19} shows that the restriction $\rho_L$ of $\omega$ to a cube has relative entropy $o(V)$ against the product $\gamma_L$ of periodic zero-field Gibbs densities.

After a common shift, enclose both supports inside a fixed cube of integer side $n_O$. Tile the torus by cells of integer side $R_c \ge n_O$, take $L$ through even multiples of $R_c$, and let $\mathcal T$ collect all translations placing the support cube inside a cell. Put
\begin{align*}
  \frac{|\mathcal T|}{V} &= \left(\frac{R_c - n_O + 1}{R_c}\right)^{\!d}, \\
  O' &= \frac{1}{C_O}\sum_{y\in\mathcal T} \tau_y O,
  \qquad C_O \ge \max\bigl(1, S\|c\|_1\|c'\|_1\bigr).
\end{align*}
In the joint measurement along the specified axis in each replica, conditioning on the second-replica outcomes turns $O'$ into a first-replica test with site coefficients $\sum_y c_{x-y} b_y / C_O$, where $|b_y| \le S\|c'\|_1$. Those coefficients have magnitude at most one and sum to zero in every cell. Independence under $\gamma_L$ and \eqref{eq:9.17} supply the first bound below, while the finite Gibbs inequality and \eqref{eq:9.21} bound $\operatorname{Tr}(\rho_L K)$ by the relative entropy plus $\log\operatorname{Tr}(\gamma_L e^K)$:
\begin{align*}
  \log\operatorname{Tr}\bigl(\gamma_L e^{\pm\theta O'}\bigr) &\le C_\beta b V, \\
  \frac{\theta |\mathcal T|}{C_O}\,|\omega(O)| &\le o(V) + C_\beta b V.
\end{align*}
Here $K = \pm\theta O'$ takes the sign of $\omega(O)$. Letting $L \to \infty$ at fixed $R_c$, then sending $R_c \to \infty$ with $\theta/b = \kappa\log R_c$, proves \eqref{eq:9.22}.

\subsection{Realizing negative squares with a collar}\label{subsec:collar}

Identity \eqref{eq:9.19} gives the maximal magnetization along $Y$ and the same bound along every unit axis, so every equilibrium magnetization vector has norm at most $m$. Our goal is to rule out any ergodic equilibrium state of strictly smaller norm; we follow the pressure-tangent method of \cite[Section~7]{Ope26d} while replacing its small-cube comparison. Write
\[
  m = \max_{\omega\in\mathcal E_\beta} \omega(Y_0), \qquad
  Y_C = \sum_{x\in C} Y_x,
\]
and define $X_C, Z_C$ analogously for any cube $C$. Denote the integer core side by $b_0 \ge 2$ to distinguish it from the basis matrix $B$ of Appendix~\ref{sec:3}. Given an integer $W$ large relative to $b_0$ and a $W$-independent constant $D_{b_0}$ chosen below, define
\begin{equation}\tag{F.23}\label{eq:9.23}
\begin{aligned}
  a_{b_0,W} &= -b_0^{-2d} Y_{C_{b_0}}^2
               - D_{b_0} W^{-2d}\bigl(X_{C_W}^2 + Z_{C_W}^2\bigr), \\
  s_{b_0,W}(x) &= \max_{\omega\in\mathcal E_\beta}
    \bigl\{\omega(a_{b_0,W}) + x\omega(Y_0)\bigr\}.
\end{aligned}
\end{equation}
A half-turn about the first axis makes $s_{b_0,W}$ even, and it is $S$-Lipschitz. Below we construct a harmonic extension of $s_{b_0,W}$ from $(0, \infty)$ to the right half-plane.

For nearest-neighbor exchange, the small graph in \cite[(7.4)]{Ope26d} is connected, whereas a general generating support can disconnect it. In $d = 3$, consider the unimodular triple
\[
  (1, -1, 0), \qquad (1, -2, 0), \qquad (1, 0, -1).
\]
Every vector in this symmetric support and its negative mixes positive and negative coordinates, so the origin in $C_{b_0}$ stays isolated for every $b_0$. Its indicator carries zero bond energy and strictly positive complete-graph energy. We bypass this obstruction by surrounding each core cube $C$ with a collar $C^+$ whose bond graph connects all core slots; see Figure~\ref{fig:collar}.

For each signed coordinate step, pick a word in $A$ realizing it, and let $r$ bound the sup norms of all partial sums of those finitely many words. Around any translate $C$ of $C_{b_0}$, build the lattice collar
\[
  C^+ = C + [-r, r]^d,
  \qquad
  b_+ = b_0 + 2r.
\]
Let $H_C$ be the weighted graph Laplacian on the slots of $C^+$ with weight $J(v)$ per slot pair over each bond contained in $C^+$. Write $L_C^{\mathrm{full}}$ for the complete-graph Laplacian on the core slots, extended by zero outside $C$.

Concatenating the chosen words along a coordinate route in $C$ links any two core sites inside $C^+$. Every core site lies on such a nontrivial path and all slot pairs over each bond connect, so all core slots fall into one connected component of $H_C$; other components need not meet $C$. It follows that
\begin{equation}\tag{F.24}\label{eq:9.24}
  \ker H_C \subseteq \ker L_C^{\mathrm{full}}, \qquad
  Q_C = c_{b_0} H_C - b_0^{-2d} L_C^{\mathrm{full}} \succeq 0, \qquad
  c_{b_0} = \frac{\ell b_0^{-d}}{\lambda_{\min}^{+}(H_C)}.
\end{equation}
Here $\lambda_{\min}^{+}$ is the smallest strictly positive eigenvalue. Restricting to the orthogonal complement of $\ker H_C$ and using $\|L_C^{\mathrm{full}}\| = \ell b_0^d$ confirms $Q_C \succeq 0$, with the same constant $c_{b_0}$ for every translate.

Now take $W \ge 2b_+$ and $n = (W - b_+ + 1)^d$. For each translate $F$ of $C_W$, set
\begin{equation}\tag{F.25}\label{eq:9.25}
\begin{aligned}
  R_F &= D_{b_0} W^{-2d} L_F^{\mathrm{full}}
         - \frac{c_{b_0}}{n}\sum_{C:\ C^+\subseteq F} H_C, \\
  D_{b_0} &= 1 + 2^{d+1} c_{b_0} b_+^d w_{\mathrm{site}}.
\end{aligned}
\end{equation}
Each slot enters at most $b_+^d$ collars, and its weighted degree in any collar is at most $\ell w_{\mathrm{site}}$. By the squared-difference bound on each edge,
\[
  \left\|\sum_{C:\ C^+\subseteq F} H_C\right\| \le 2 b_+^d \ell w_{\mathrm{site}},
  \qquad
  n \ge (W/2)^d.
\]
Since the positive term acts as $D_{b_0}\ell W^{-d}I$ on the zero-sum subspace, we deduce $R_F \succeq 0$. Both \eqref{eq:9.24} and \eqref{eq:9.25} vanish on constant vectors. Spectrally decompose each into sums of $vv^T$ with real zero-sum vectors $v$, chosen as translates of fixed lists. Attach generators $iD_v^2$ to the terms of $Q_C$ and $D_v^1, D_v^3$ to those of $R_F$, and collect the whole family as $G_\mu$; in the third-component basis, every $G_\mu$ is real.

On a torus with $L > 2\max(W, r_A)$, define the static perturbation $T_L$ on physical space as the compression of
\[
  -c_{b_0}\sum_C\sum_{i,j} E_C(i,j)\sum_{a=1}^3 s_i^a s_j^a,
\]
where $E_C$ is the weighted adjacency of $H_C$ and slot pairs are ordered. Counting collar origins coordinatewise shows that a bond of displacement $v$ lies in $\prod_{a=1}^d (b_+ - |v_a|)_+$ collars. On the unordered site product, its coefficient in $H_{0,t} = H_0 + tT_L$ reads
\begin{equation}\tag{F.26}\label{eq:9.26}
  J(v)\left[\beta - 2t c_{b_0}\prod_{a=1}^d (b_+ - |v_a|)_+\right] \ge 0
  \qquad \left(0 < t < \frac{\beta}{2c_{b_0} b_+^d}\right).
\end{equation}
Thus $H_{0,t}$ stays ferromagnetic. With $A_L = \sum_x \tau_x a_{b_0,W}$, there exists a real constant $C_{b_0,W}$ independent of $L$ such that
\begin{equation}\tag{F.27}\label{eq:9.27}
  T_L + \sum_\mu P_\star G_\mu^2 P_\star = A_L + C_{b_0,W} V I.
\end{equation}

Check \eqref{eq:9.27} on any pair of distinct slots $i$ and $j$. Summing the imaginary generators of one collar and the real generators of one large cube $F$ containing $i, j$ produces the off-diagonal coefficients
\begin{align*}
  -(Q_C)_{ij} &= c_{b_0} E_C(i,j) - b_0^{-2d}\mathbf 1_{\{i,j\text{ over }C\}}, \\
  (R_F)_{ij} &= -D_{b_0} W^{-2d} + \frac{c_{b_0}}{n}\sum_{C^+\subseteq F} E_C(i,j).
\end{align*}
Along the second axis, the first term of $-(Q_C)_{ij}$ cancels the ordered static coefficient directly. Along either real axis, every collar sits inside exactly $n$ large cubes $F$ on this torus, so summing $(R_F)_{ij}$ over $F$ cancels the static coefficient as well. What remains matches every distinct-slot term in \eqref{eq:9.23} as well as distinct slots at the same site.

Because $(s_i^a)^2 = I/4$ and each list has $V$ translates, the diagonal discrepancy is a scalar multiple of $VI$. That establishes \eqref{eq:9.27}, with the square taken on full slot space \emph{before} compression.

\subsection{From the replica pressure to a single radius}

Hold $b_0, W$ fixed, abbreviate $s = s_{b_0,W}$, and write $\mathbb{H} = \{\zeta \in \mathbb{C} : \operatorname{Re}\zeta > 0\}$. Let $\lambda_{u,\mu}$ be independent centered real Gaussians of variance $2t/k$. Fix one ordering of the generators $G_\mu$ and set
\begin{equation}\tag{F.28}\label{eq:9.28}
\begin{aligned}
U_u(\zeta) &= \left(\prod_\mu e^{\lambda_{u,\mu} G_\mu}\right)
  \exp\!\left(\frac{t\zeta}{k}\sum_i s_i^2\right),\\
Z(\zeta) &= \frac{e^{-t C_{b_0,W} V}}{\operatorname{Tr} e^{H_0}}
  \operatorname{Tr}_{\mathrm{phys}}
  \prod_{u=1}^k \left[e^{H_{0,t}/k} P_\star U_u(\zeta) P_\star\right].
\end{aligned}
\end{equation}
For every Gaussian sample, $Z$ is entire and zero-free on $\mathbb{H}$. In the third-axis basis, each pulse factors over slots into matrices in $\mathrm{SL}_2(\mathbb{R})$, and overlapping pulses regroup slot by slot in the chosen order. Passed to the second-axis basis, they act as disk automorphisms, while the rightmost field factor maps the closed unit disk strictly inside itself by \cite[Lemma~2.4]{Ope26d}.

Because the lifted static exponential commutes with $P_\star$, cyclicity and $P_\star^2 = P_\star$ turn the physical trace into a slot trace where one lifted static exponential times $P_\star$ alternates with each $U_u$. Those projected static layers are admissible permutation layers by \eqref{eq:9.26}, so \cite[Lemma~2.3]{Ope26d} rules out zeros in $\mathbb{H}$. Since all pulse generators are real and only $s^2$ in the field is imaginary,
\[
  \overline{Z(\zeta)} = Z(-\bar{\zeta}).
\]

Now couple $j$ replicas at fixed $L, t$ by driving them with the same Gaussians. Locally uniformly in $\boldsymbol{\zeta} = (\zeta_1, \dots, \zeta_j) \in \mathbb{C}^j$,
\begin{equation}\tag{F.29}\label{eq:9.29}
\begin{aligned}
\lim_{k\to\infty} \mathbf{E}\prod_{a=1}^j Z(\zeta_a)
  &= \mathcal{R}^{(j)}_{L,t}(\boldsymbol{\zeta})\\
  &= \frac{\operatorname{Tr}\exp\!\left\{
     \sum_{a=1}^j (H_0 + t A_L + t\zeta_a M_L^2)^{[a]}
     + t C_L^{(j)}\right\}}{(\operatorname{Tr} e^{H_0})^j},\\
C_L^{(j)} &= 2\sum_\mu \sum_{a < a'}
  (P_\star G_\mu P_\star)^{[a]} (P_\star G_\mu P_\star)^{[a']}.
\end{aligned}
\end{equation}
Averaging one shared pulse via scalar Gaussian moments and absolute convergence of the exponential series produces
\[
  \mathbf{E}\exp\!\left(\lambda_{u,\mu}\sum_{a=1}^j G_\mu^{[a]}\right)
  = \exp\!\left(\frac{t}{k}\left(\sum_{a=1}^j G_\mu^{[a]}\right)^{\!2}\right),
\]
and independence keeps the chosen factor order. Compressing the full layer yields $P_\star G_\mu^2 P_\star$ inside each copy and compresses each factor separately in every cross term. The scalar prefactor removes the identity term from \eqref{eq:9.27}. At fixed finite parameters, each averaged slice therefore takes the form
\[
  I + \frac{\mathcal{A}}{k} + O(k^{-2})
\]
uniformly on compact sets, where $\mathcal{A}$ is the exponent in \eqref{eq:9.29}. Independence across slices and the matrix exponential limit establish \eqref{eq:9.29}.

The cross operator $C_L^{(j)}$ is self-adjoint, with a minus sign on every cross product of two imaginary generators from distinct copies. Because it is a sum of translates of finitely supported operators obeying \eqref{eq:9.22}, its density vanishes in every equilibrium state of the unperturbed $j$-copy system. Applying \eqref{eq:9.19} to pass first to $L \to \infty$ and then to the pressure tangent as $t \downarrow 0$ yields, for real $\mathbf{x} = (x_1, \dots, x_j)$,
\begin{equation}\tag{F.30}\label{eq:9.30}
\lim_{t\downarrow 0}\lim_{L\to\infty}
\frac{1}{tV}\log\mathcal{R}^{(j)}_{L,t}(\mathbf{x})
= \sum_{a=1}^j s(x_a).
\end{equation}
Each marginal contributes at most $s(x_a)$, and a product of maximizing marginals attains the sum.

At complex arguments, the trace modulus obeys the real-part majorization
\[
  \bigl|\operatorname{Tr} e^{A' + iB'}\bigr| \le \operatorname{Tr} e^{A'}
\]
for Hermitian $A', B'$. Unitarily triangularize $A' + iB'$; its diagonal entries have real parts equal to the diagonal of $A'$ in that basis. Bound the exponential sum in modulus by the sum of exponentials of their real parts, and apply scalar Jensen's inequality to the spectral measure of $A'$ in each basis vector. On real compact sets, eigenvalue comparison makes the scaled logarithms in \eqref{eq:9.30} $S$-Lipschitz per coordinate, so finite nets give uniform convergence. Next we construct a harmonic function $v_{b_0,W}$ on $\mathbb{H}$ with
\begin{equation}\tag{F.31}\label{eq:9.31}
v_{b_0,W}(x) = s(x) \quad (x > 0), \qquad
v_{b_0,W}(\zeta) \le s(\operatorname{Re}\zeta).
\end{equation}
Let us spell out the order of limits in the selection step of \cite[Lemma~7.2]{Ope26d}. Take a compact rectangle $K \subset \mathbb{H}$, points $x_1 = 1, \dots, x_p \in K \cap (0,\infty)$, and a tolerance $\varepsilon > 0$. Write $T = tV$ and $U = \prod_{a=1}^p |Z(x_a)|^2$. For arbitrarily large $T$ we can ensure
\[
\begin{aligned}
\mathbf{E}|Z(\zeta)|^2 &\le \exp\!\big(T(2s(\operatorname{Re}\zeta) + \varepsilon)\big)
  \qquad (\zeta \in K),\\
\left|T^{-1}\log\mathbf{E} U - 2\sum_{a=1}^p s(x_a)\right| &\le \varepsilon,\\
\left|T^{-1}\log\mathbf{E} U^2 - 4\sum_{a=1}^p s(x_a)\right| &\le \varepsilon.
\end{aligned}
\]
To obtain these three inequalities, evaluate \eqref{eq:9.29} at $(\zeta, -\bar{\zeta})$ for the first and at the real pairs $(x_a, -x_a)$ repeated once and twice for the other two, then combine the complex trace bound with evenness and \eqref{eq:9.30}. Pick the finite approximants by choosing $t$ small first, then even $L$ large enough that $T$ exceeds any prescribed threshold, and finally $k$ large. Because the limiting traces at fixed $t, L$ on real lists are strictly positive, the logarithmic errors match, and repeating these choices on a slightly enlarged compact neighborhood extends all three bounds there. Put
\[
  h_Z(\zeta) = \frac{1}{T}\log|Z(\zeta)|.
\]
Given $\eta > 0$, cover $K$ by finitely many disks whose doubled disks stay in the enlarged neighborhood and on each of which $s(\operatorname{Re}\zeta)$ oscillates by at most $\eta/4$. By the submean property, the supremum of $|Z|^2$ on a disk is at most a fixed constant times its integral over the doubled disk.

From the first moment bound and Markov's inequality on each disk, together with Cauchy--Schwarz on $\{U \ge \mathbf{E}U/2\}$, we obtain
\begin{align*}
  \Pr\Bigl\{\sup_{\zeta\in K}\bigl(h_Z(\zeta) - s(\operatorname{Re}\zeta)\bigr) > \eta\Bigr\}
  &\le C_K \exp\!\bigl(-(3\eta/2 - \varepsilon)T\bigr), \\
  \Pr\{U \ge \mathbf{E}U/2\}
  &\ge \frac{(\mathbf{E}U)^2}{4\mathbf{E}U^2}
  \ge \frac{1}{4} e^{-3\varepsilon T}.
\end{align*}
When $4\varepsilon < 3\eta/2$ and $T$ is sufficiently large, at least one realization satisfies both the uniform upper bound on $K$ and $U \ge \mathbf{E}U/2$. For that sample, subtracting the remaining upper bounds gives
\[
  h_Z(x_a) \ge s(x_a) - (p-1)\eta - \frac{\varepsilon}{2} - \frac{\log 2}{2T}
  \qquad (1 \le a \le p).
\]
Exhaust $\mathbb{H}$ by an increasing sequence of rectangles containing the first $p$ points of a fixed dense sequence in $(0,\infty)$ starting at $x_1 = 1$, with
\[
  \eta = p^{-2}, \qquad \varepsilon < \frac{\eta}{4}, \qquad T \to \infty.
\]
The selected harmonic functions are locally bounded above and bounded below at $1$. Applying Harnack's inequality to their difference from a common upper bound on each larger rectangle yields local lower bounds. Interior compactness and a diagonal extraction then produce a harmonic limit $v_{b_0,W}$ on $\mathbb{H}$, and continuity along the dense set verifies \eqref{eq:9.31}.

Choose an extreme equilibrium state $\omega_+$ attaining $m$ along $Y$; one exists since the maximizers form a compact face. Suppose another ergodic equilibrium state $\omega_-$ has strictly smaller magnetization norm $m' < m$. Rotating $\omega_-$ into the $Y$-axis gives
\[
  \omega_+(\mathbf{S}_0) = (0, m, 0), \qquad
  \omega_-(\mathbf{S}_0) = (0, m', 0), \qquad
  0 \le m' < m.
\]
For each fixed $b_0$, use mean-square convergence at fixed $D_{b_0}$ to pick $W = W(b_0) \ge 2b_+$ so that both states satisfy
\[
  D_{b_0} W^{-2d}\,\omega\bigl(X_{C_W}^2 + Z_{C_W}^2\bigr) \le \frac{1}{b_0}.
\]
With $s_{b_0} = s_{b_0, W(b_0)}$, letting $b_0 \to \infty$ in \eqref{eq:9.23} yields
\begin{equation}\tag{F.32}\label{eq:9.32}
\begin{aligned}
\liminf_{b_0\to\infty} s_{b_0}(x)
  &\ge \max\{xm - m^2,\, xm' - (m')^2\}, \qquad x > 0,\\
s_{b_0}(x)
  &\le \max_{|y|\le m}(xy - y^2) = xm - m^2, \qquad x > 2S.
\end{aligned}
\end{equation}
Nonnegativity of variance in the core and nonpositivity of the transverse term yield the upper bound.

Since $s_{b_0}(x) \le Sx$ for all $x > 0$, the functions $S\operatorname{Re}\zeta - v_{b_0,W(b_0)}(\zeta)$ are nonnegative harmonic on $\mathbb{H}$ and bounded at a fixed $x > 2S$ by \eqref{eq:9.32}. Harnack compactness extracts a subsequential harmonic limit equal to $xm - m^2$ on $x > 2S$. Real analyticity on $(0,\infty)$ extends that formula to every $x > 0$. On the other hand,
\[
  xm' - (m')^2 > xm - m^2
  \qquad (0 < x < m + m'),
\]
which contradicts the first line of \eqref{eq:9.32} and establishes \eqref{eq:1.21}.

\subsection{The total-spin limit}\label{subsec:total-spin}

Take any nonempty finite rectangle $C$. Every extreme point of the compact face $\mathcal{E}_\beta$ is translation-ergodic and therefore has magnetization norm $m$ by \eqref{eq:1.21}. Nonnegativity of variance then implies
\[
  \sum_{a=1}^3 \omega\bigl((\overline{S}_C^a)^2\bigr) \ge m^2
  \qquad (\omega \in \mathcal{E}_\beta),
\]
first on the extreme points and then on all of $\mathcal{E}_\beta$ by continuity, affinity, and the closed convex hull property. Pick a subsequence realizing the lower limit of the zero-field periodic total spin square, and pass to a local limit; by \eqref{eq:9.19}, that limit lies in $\mathcal{E}_\beta$. At fixed $R_{\mathrm{end}}$, every terminal cell in \eqref{eq:9.18} has side lengths in the finite range
\[
  \left[\frac{R_{\mathrm{end}}}{2},\; 4 R_{\mathrm{end}}^{10/9}\right],
\]
so only finitely many shapes appear. Translation invariance and local convergence bound the lower limit of the three weighted terminal cell squares together below by $m^2$. Summing \eqref{eq:9.18} over the three axes and letting $R_{\mathrm{end}} \to \infty$ yields
\begin{equation}\tag{F.33}\label{eq:9.33}
\liminf_{L\to\infty}\frac{1}{V^2}\sum_{a=1}^3
\langle (M_L^a)^2 \rangle_0 \ge m^2.
\end{equation}

Global spin rotations commute with the zero-field Hamiltonian. In the spin-irreducible decomposition, the zero-field Gibbs operator acts as the identity on each spin factor tensored with a positive operator on the multiplicity space. Let $J_L \in [0, SV]$ denote the random total-spin label under the resulting trace weights. Conditioned on $J_L = j$, every unit-axis component is uniform on $\{-j, -j+1, \dots, j\}$. Given $\varepsilon > 0$, choose a fixed $h > 0$ so that
\[
  \sum_{a=1}^3 \langle (M_L^a)^2 \rangle_0 = \mathbf{E}\bigl[J_L(J_L+1)\bigr],
  \qquad
  p(\beta, h) - p(\beta, 0) \le h(m + \varepsilon/4).
\]
From $[H_L, M_L^3] = 0$, the exponential Markov inequality, and the pressure limit we deduce
\begin{equation}\tag{F.34}\label{eq:9.34}
\begin{aligned}
\limsup_{L\to\infty}\frac{1}{V}\log\Pr_0\{M_L^3/V > m + \varepsilon/2\}
  &\le -\frac{\beta h\varepsilon}{4},\\
\Pr_0\{J_L/V > m + \varepsilon\}
  &\le C_\varepsilon e^{-c_\varepsilon V}.
\end{aligned}
\end{equation}
On $\{J_L/V > m + \varepsilon\}$, at least $\varepsilon V/2 - 1$ out of at most $2SV + 1$ equally spaced levels exceed $m + \varepsilon/2$, so
\[
  \Pr_0\bigl(M_L^3/V > m + \varepsilon/2 \;\big|\; J_L/V > m + \varepsilon\bigr)
  \ge \frac{\varepsilon V/2 - 1}{2SV + 1},
\]
and the second bound follows from the first. Every subsequential limit law of $J_L/V$ therefore concentrates on $[0, m]$. By \eqref{eq:9.33} and $J_L/V^2 \le S/V$, its second moment is at least $m^2$, which forces it to be the point mass at $m$. Since $m > 0$, averaging over the equally spaced levels forms a convergent Riemann sum for every fixed power. For every unit vector $\mathbf{u} \in S^2$ and every integer $k \ge 0$,
\begin{equation}\tag{F.35}\label{eq:9.35}
\frac{J_L}{V} \longrightarrow m \quad \text{in probability},
\qquad
\lim_{L\to\infty} \left\langle (\mathbf{u}\cdot\mathbf{M}_L/V)^k \right\rangle_0
= \frac{1}{2}\int_{-1}^1 (my)^k\,dy.
\end{equation}
Projecting the uniform probability measure on $S^2$ onto any unit axis gives the uniform distribution on $[-1, 1]$. That establishes \eqref{eq:1.20} and completes the proof of Theorem~\ref{thm:1.4}.

Finally, we prove the statement on infinite volume after Theorem~\ref{thm:1.4}. Let $\omega$ be a translation-invariant KMS state at zero field. By Section~\ref{subsec:equilibrium} it lies in $\mathcal E_\beta$. Write $\omega = \int \omega'\,d\mu(\omega')$ with ergodic states $\omega'$. Since $s + e$ is affine and upper semicontinuous and has the maximum $P_0$ on $\mathcal S$, almost every $\omega'$ lies in $\mathcal E_\beta$, and then $\|\omega'(\mathbf S_0)\|_2 = m$. For such $\omega'$, the averages of $S_x^a$ over $x \in C_n$ converge in mean square to $\omega'(S_0^a)$, so the mean of $\omega'(\mathbf S_0 \cdot \mathbf S_x)$ over $x \in C_n$ tends to $\sum_a \omega'(S_0^a)^2 = m^2$. Bounded convergence gives the same limit for $\omega$.

\bigskip
\section*{Acknowledgments}

This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\begingroup\raggedright

\endgroup

\end{document}